\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{18 December 2026}
\newcommand{\R}{\mathbb R}
\newcommand{\Hg}{\operatorname{Hg}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\GHC}{\mathrm{GHC}}
\newcommand{\GL}{\mathrm{GL}}
\hypersetup{pdftitle={Cycle classes and pole orders on mixed products of K3 surfaces, abelian varieties and quintics},pdfauthor={Santiago Pineda Montoya}}
\title[Cycle classes and poles on mixed products]{Cycle classes and pole orders on mixed products of K3 surfaces, abelian varieties and quintics}
\thanks{Preprints and code at \href{https://doi.org/10.5281/zenodo.25394765}{doi:10.5281/zenodo.25394765}.}
\newcommand{\HX}[1]{\href{https://hexagonmath.org/#1v1}{Hexagon #1v1}}
\newcommand{\AX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\RS}[1]{\href{https://rstation.ai/problems/hodge_conjecture/papers/#1}{rStation #1}}
\begin{document}
\begin{abstract}
We study the cycle tests that remain after a reduction to short products. Over finite fields, using Li's specialization and the abelian case of full Tate, we reduce arbitrary mixtures of K3 surfaces of geometric Picard number at least sixteen, elliptic curves and abelian surfaces to intersections on a forest of pairs with equal stable spectra. We also give a single intersection test per finite-height K3 surface when arbitrary abelian auxiliaries are required. Over number fields we apply Goel's theorem on pairs of regular systems to products of rational Dwork quintics and their mirrors. Over cyclic towers of totally real fields the resulting pole formula covers every codimension for at most three moving factors and both ends through codimension five for arbitrary length. We describe the separate cycle and support assertions for mixed products with abelian and hyper-K\"ahler factors. The proofs specify the recent preprints used as inputs. We give length bounds with contractions and compute the exact generation degree for families of Kummer surfaces.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $X_1,\ldots,X_s$ be smooth projective varieties. A bound on the lengths of products to be checked leaves a geometric question even when all the invariant spaces are known. For example a power of a K3 surface may require a determinant class, and a product of two different surfaces may require a correspondence between their transcendental spaces. We ask which of these classes can be constructed, how many tests remain, and when the same calculation gives the order of a pole.

\subsection{Conventions}
Varieties are geometrically connected unless otherwise indicated. Use $\CH^r$ for codimension-$r$ cycles modulo rational equivalence and rational coefficients unless a lattice is specified. Write $\HC(X)$ for surjectivity onto rational Hodge classes in every codimension. Write $\GHC(X)$ for $M^cH^j(X)=N^cH^j(X)$ in every degree and coniveau, where $M^c$ denotes the largest rational Hodge substructure with both indices at least $c$, and $N^c$ consists of classes supported in codimension at least $c$. For a rational Hodge structure $V$, the Hodge group $\Hg(V)$ is the smallest $\Q$-algebraic subgroup of $\GL(V)$ whose real points contain the image of the circle $\mathbb S^1\subset\mathbb S=\Res_{\C/\R}\mathbb G_m$; it is connected, and reductive when $V$ is polarizable. The circle acts on $V^{p,q}$ through $z\mapsto z^{p-q}$, and we call $p-q$ the circle exponent of $V^{p,q}$.

For $\ell$ invertible in $k$, fixed Tate classes belong to $H^{2r}_{\mathrm{\acute et}}(X_{\bar k},\Q_\ell(r))^{G_k}$. Potential classes are fixed after finite extension. We say that the rational Tate assertion holds over all finite extensions if cycles defined over each such field span its fixed space after extending coefficients. In the finite field case we specify the numerical and crystalline conclusions in Section~\ref{fin:section}. Over number fields strong Tate refers here to the pole order at $1+r$ of the sufficiently incomplete weight-$2r$ product, that is, the Euler product over the places outside a finite set containing the bad places, the places above $\ell$ and the infinite places, the dimension of the fixed space and the rank of cycle classes modulo homological equivalence. These three numbers are to be equal. Our analytic conclusions are for the indicated fields.

\subsection{Main results}
Throughout, results depending on a preprint are understood with that result as an input. The statements below collect the principal applications. We give the exact auxiliary hypotheses in the indicated theorems.

\begin{introtheorem}[Finite fields]\label{intro:finite}
Assume the abelian case of full Tate in \cite[Theorem 3.1]{Milne}. Take a list of K3 surfaces over a finite field with geometric Picard number $\rho\ge16$, together with elliptic curves and abelian surfaces. Retain the K3 surfaces with $\rho=16$ whose stable normalized root field (Section~\ref{fin:onesub}) contains no imaginary quadratic field. Group them by equality of their normalized transcendental spectra after a common finite extension. On each group choose a spanning tree.
 
Full Tate on all products of powers of the list is equivalent to one test on each tree edge. On the product of the two surfaces there must exist, after finite extension, a rational codimension-two cycle whose projection to the two transcendental parts has nonzero self-intersection. The test is automatic for two copies of the same surface. In particular pairwise distinct spectra among the retained surfaces suffice, with arbitrary repetitions. The conclusion also gives rational crystalline surjectivity.
\hyperref[pf:fin:small]{Proof in Corollary~\ref*{fin:small}.}
\end{introtheorem}

Li's two results play different roles. The first gives a test in middle codimension on $X^{10}$ and, in particular at odd finite height, on $X^6$ \cite{Li10}. The second proves surjectivity in all powers for $\rho=16$ \cite{Li16}. We use its specialization of Clifford correspondences in exterior degree one. Together with Milne's theorem it gives transfer to arbitrary abelian auxiliaries for $\rho\ge18$ and for $\rho=16$ with the indicated imaginary quadratic subfield. Corollary~\ref{fin:ns} gives a criterion using only the divisor form, and Corollary~\ref{fin:extra} allows further abelian factors, including threefolds with imaginary quadratic multiplication. For arbitrary finite height Theorem~\ref{fin:one} gives a necessary and sufficient single intersection test per surface for transfer to all abelian auxiliaries. For a specified list Theorem~\ref{fin:lattice} counts tests by the rank of the mixed relation quotient $\Lambda/\Lambda_0$.

For $t\in\Q\setminus\{0,1\}$ write $D_t$ for the smooth threefold
$\sum_{i=0}^4 x_i^5=5t\prod_{i=0}^4 x_i$ in $\PP^4$, and $W_t$ for the split toric mirror of \cite{Espejos}, a crepant resolution of the quotient of $D_t$ by the diagonal group $(\Z/5)^3$, with the model over $\Q$ chosen there. The word \emph{moving} refers to these nonzero parameters, also when the same parameter is used more than once.

\begin{introtheorem}[Pole orders]\label{intro:strong}
Use \cite[Theorem~6.1]{Goel3}, the joint arithmetic monodromy theorem \cite[Theorem A]{Espejos} and the geometric splittings of \cite{III,VII}. Over a tower of cyclic extensions of a totally real number field take a product of $m$ moving threefolds, each $D_t$ or $W_t$. In codimension $r$ the strong Tate equalities hold whenever
\[
             m\le3 \qquad\text{or}\qquad \min(r,3m-r)\le5 .
\]
The pole order is the coefficient in \eqref{example:formula}. One may also adjoin arbitrary powers of the Fermat quintic threefold and its split mirror, using the CM input \cite{CM}, provided that one now requires $m\le2$ or $\min(r,\dim X-r)\le5$ on the enlarged product $X$.
\hyperref[pf:st:short]{Proof in Theorem~\ref*{st:short}} and \hyperref[sec:examples]{Section~\ref*{sec:examples}.}
\end{introtheorem}

For an auxiliary $Z$ as in Theorem~\ref{st:short}, the odd cohomology of $Z$ determines the threshold. A single moving factor may also be combined with arbitrary powers of one non-CM elliptic curve from the totally real field and with $Z$ as in Corollary~\ref{example:ell}. The first additional term on four moving mirrors is in middle codimension. Its regular exterior-square pieces and the residual analytic problem are described after Theorem~\ref{st:short}.

\begin{introtheorem}[Mixed cycles and supports]\label{intro:mix}
Use the CM, Weil-class, geometric and comparison inputs specified in Section~\ref{sec:mixed}. The rational Hodge and Tate assertions hold in all codimensions on all products of the list of Theorem~\ref{mix:theorem}. This includes abelian varieties of dimension at most three, CM factors, full real multiplication in arbitrary dimension, generalized Kummer varieties, and K3 surfaces and cubic fourfolds with transcendental rank at most five or rank six and rational Witt index two. Tate is asserted for number field models over every finite extension.

One may add moving threefolds for Tate under the indicated arithmetic monodromy theorem, and for Hodge under the full joint symplectic Hodge group condition. For the subfamily in Theorem~\ref{betti:mirror}, generalized Hodge is then equivalent to requiring, for every repeated moving parameter $t$,
\[
 \ker\left(\bigwedge\nolimits^2 H^3(W_t,\Q)\to\Q(-3)\right)
             \ \subseteq\ N^1H^6(W_t^2,\Q).
\]
\hyperref[pf:mix:theorem]{Proof of the cycle statements in Section~\ref*{sec:mixed}.}
\hyperref[pf:betti:mirror]{Proof of the support criterion in Section~\ref*{sec:support}.}
\end{introtheorem}

Here the support assertion uses the full symplectic Hodge group. Proposition~\ref{betti:projector} shows how a dyadic compatibility input can be restricted to a single projector. For additional orthogonal K3 factors of relative rank $d\ge7$, Corollaries~\ref{mix:det} and \ref{mix:tree} reduce the residual tests to a spanning tree of pairs and at most one determinant class per isomorphism type. For example, with scalar endomorphisms and mutually nonisomorphic transcendental structures one can take each multiplicity strictly below the corresponding $d$. Proposition~\ref{example:integral} treats the integral defect separately.

\begin{introtheorem}[Uniform length with contractions]\label{intro:length}
Let $b$ be the total Betti number of a nonempty finite list of varieties, summed over the list, and put $n=b+1$. Each assertion for arbitrary products of powers follows from its restriction to products of the indicated maximum length, counting repetitions.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Assertion & Sufficient length\\
\midrule
Hodge or generalized Hodge over $\C$ & $\exp(O(n\log(n+1)))$\\
Rational Tate in characteristic zero & $\exp(O(n\log(n+1)))$\\
Rational Tate in characteristic $p>0$ & $\exp(O(n^{3/2}\sqrt{\log(n+1)}))$\\
\bottomrule
\end{tabular}
\end{center}
For Tate work over a finitely generated field, at a fixed invertible prime, with either fixed or potential classes. In characteristic zero impose semisimplicity or the condition of Corollary~\ref{bound:socle}. The generalized Hodge test includes all coniveau steps.
\hyperref[pf:bound:geo]{Explicit constants and proof in Theorem~\ref*{bound:geo}} and \hyperref[pf:lv:levels]{Theorem~\ref*{lv:levels}.}
\end{introtheorem}

The input length in Theorem~\ref{intro:length} allows extra copies in intermediate correspondences. The disjoint-block theorem of \cite{IX} also treats a specified product with an auxiliary which may occur only once. The full stabilizer calculation of Appendix~\ref{app:group} complements the recognition results of \cite{XI}. Appendix~\ref{sec:graphs} measures generation within a prescribed list and gives examples where the number of necessary positions tends to infinity.

\section{Proof strategy and dependencies}\label{sec:strategy}
For finite fields we use the endomorphism ring of the numerical transcendental motive. A single nonzero self-intersection gives an invertible adjoint composite. For number fields there are two separate calculations. The first uses algebraic retractions to abelian sources and the determination of the joint derived action. The second uses regular compatible systems to compute analytic orders. We only need the latter in the sectors where such a computation is possible.

\begin{figure}[H]\centering
\begin{tikzpicture}
\node[outside] (a) at (0,0) {Li \cite{Li16}\\Clifford maps};
\node[outside] (b) at (5,0) {CM cycles \cite{CM}\\Milne \cite{Milne}};
\node[outside] (c) at (10,0) {K3 endomorphisms\\\cite{IIKHS}};
\node[inside] (d) at (0,-1.85) {Specialization\\Corollary~\ref{fin:lifts}};
\node[inside] (e) at (5,-1.85) {Retraction\\Theorem~\ref{fin:one}};
\node[inside] (f) at (10,-1.85) {Equal spectra\\Theorem~\ref{fin:pair}};
\node[result] (g) at (5,-3.7) {Mixed cycles and poles\\Theorem~\ref{intro:finite}};
\foreach \x/\y in {a/d,b/e,c/e,c/f,d/g,e/g,f/g} \draw[arr] (\x)--(\y);
\end{tikzpicture}\figlegend
\caption{Finite fields. The retraction and the pair tests use the division algebra on the transcendental motive. The tree conditions are necessary only in groups with more than one representative.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}
\node[outside] (a) at (0,0) {Regular systems\\Goel \cite{Goel3}};
\node[outside] (b) at (5,0) {Monodromy and curves\\\cite{Espejos,III,VII}};
\node[outside] (c) at (10,0) {CM and Weil classes\\\cite{CM,Mar}};
\node[inside] (d) at (0,-1.85) {At most two inputs\\Proposition~\ref{st:regular}};
\node[inside] (e) at (5,-1.85) {Cycles on products\\Theorem~\ref{mix:theorem}};
\node[assume] (f) at (10,-1.85) {Full mirror Hodge group\\Proposition~\ref{betti:projector}};
\node[result] (g) at (0,-3.7) {Pole orders\\Theorem~\ref{intro:strong}};
\node[result] (h) at (5,-3.7) {Rational classes\\Theorem~\ref{intro:mix}};
\node[result] (i) at (10,-3.7) {Support criterion\\Theorem~\ref{betti:mirror}};
\foreach \x/\y in {a/d,b/d,b/e,c/e,d/g,e/g,e/h,f/h,f/i,e/i} \draw[arr] (\x)--(\y);
\end{tikzpicture}\figlegend
\caption{Selected dependencies over number fields and over $\C$. The full mirror Hodge group is used on the Betti side. The pole calculation for the moving factors uses the arithmetic group.}
\end{figure}

\subsection*{Use of the report on abelian varieties}
Theorem~3.1 of \cite{Milne} supplies the full finite-field statement for abelian varieties of every dimension through the CM Hodge input. Section~3.3 gives the generalized Tate consequence. In characteristic zero we use \cite{CM} on the \emph{joint} CM product, which also carries any cross-relations among the determinants. The report gives no general analytic continuation theorem over number fields. For that step we use \cite{GoelA,GoelH,Goel3} with their field and representation hypotheses. The proof of the short-product bounds in the appendices is independent of the CM and automorphy inputs.
\section{Mixed products over finite fields}\label{fin:section}

Let $k=\mathbb F_q$ have characteristic $p$, let $\ell\ne p$ and write $F$ for geometric Frobenius. All extensions in this section are finite. Use rational cycles and geometric cohomology. We use the abelian case of full Tate as reported in \cite[Theorem 3.1]{Milne}, including its input on CM abelian varieties. We indicate where that input enters. For an individual K3 surface of geometric Picard number $16$, Li's proof \cite[Theorems 1.1 and 1.2]{Li16} only needs Tate's isogeny theorem on the abelian side. In the nonneat case the two alternating classes on the cube supply the missing generators. To mix this surface with arbitrary abelian varieties we use the degree-one case of the correspondence constructed in the same paper.

\subsection{Cycles, poles and crystalline classes}
For a smooth projective $Z/k$ let $\mathrm{Num}^r(Z)_{\mathbb Q}$ denote rational codimension-$r$ cycles modulo numerical equivalence over $k$. Write $\zeta(Z,T)$ in the variable $T=q^{-s}$ and take pole orders to be positive at poles. In this section \emph{full Tate} means
\begin{equation}\label{fin:full}
 \operatorname{ord}^{\rm pole}_{T=q^{-r}}\zeta(Z,T)
 =\dim_{\mathbb Q} \mathrm{Num}^r(Z)_{\mathbb Q}
 =\dim_{\mathbb Q_\ell} H^{2r}(Z,\mathbb Q_\ell(r))^{F=1}
\end{equation}
with cycle surjectivity, for every $r$, every $\ell\ne p$ and after every extension, using the new field size there.

\begin{lemma}\label{fin:transfer}
Suppose Frobenius is semisimple in all degrees at one prime $\ell\ne p$. If cycles span the fixed spaces in all codimensions at that prime over every extension, then full Tate holds. Over each such field $k'$, the rational crystalline cycle map with $\mathbb Q_p$-coefficients also surjects onto
\[
 H^{2r}_{\rm cris}(Z_{k'}/W(k'))[1/p]^{\varphi=p^r},
\]
where $\varphi$ is the semilinear crystalline Frobenius.
\end{lemma}
\begin{proof}\label{proof:finite1}
Rename $k'$ as $k$ and put $q=|k|$, $d=\dim Z$. For $0\le i\le 2d$ write
\[
 P_i(Z,T)=\det\bigl(1-FT\mid H^i(Z_{\bar k},\Q_\ell)\bigr)=\prod_{j=1}^{b_i}(1-\alpha_{ij}T),
 \qquad b_i=\dim H^i(Z_{\bar k},\Q_\ell).
\]

\emph{Step 1: the pole.} By the Grothendieck--Lefschetz trace formula and \cite[Theorem~1.6]{DeligneWeilI},
\[
 \zeta(Z,T)=\prod_{i=0}^{2d}P_i(Z,T)^{(-1)^{i+1}},\qquad P_i(Z,T)\in\Z[T],\qquad |\iota(\alpha_{ij})|=q^{i/2}
\]
for every embedding $\iota:\overline\Q\hookrightarrow\C$, and $P_i(Z,T)$ does not depend on $\ell$. The factor $1-\alpha_{ij}T$ vanishes at $T=q^{-r}$ if and only if $\alpha_{ij}=q^r$, which forces $q^{i/2}=q^r$, that is $i=2r$. Since $P_{2r}$ occurs with exponent $(-1)^{2r+1}=-1$,
\begin{equation*}
 \operatorname{ord}^{\rm pole}_{T=q^{-r}}\zeta(Z,T)=s_r,\qquad s_r:=\#\{\,j:\alpha_{2r,j}=q^r\,\}.
\end{equation*}

\emph{Step 2: the fixed space.} Geometric Frobenius on $H^{2r}(Z_{\bar k},\Q_\ell(r))$ has the eigenvalues $\alpha_{2r,j}q^{-r}$. As $F$ is semisimple, the eigenspace $E_1$ for the eigenvalue $1$ has dimension equal to the algebraic multiplicity:
\[
 \dim_{\Q_\ell}H^{2r}(Z_{\bar k},\Q_\ell(r))^{F=1}=s_r .
\]

\emph{Step 3: cycles modulo numerical equivalence.} Poincar\'e duality gives a perfect pairing
\[
 \langle\ ,\ \rangle:\ H^{2r}(Z_{\bar k},\Q_\ell(r))\times H^{2d-2r}(Z_{\bar k},\Q_\ell(d-r))\longrightarrow\Q_\ell,
 \qquad \langle Fx,Fy\rangle=\langle x,y\rangle .
\]
If $Fx=\lambda x$ and $Fy=\mu y$, then $\langle x,y\rangle=\lambda\mu\langle x,y\rangle$, so $\langle x,y\rangle=0$ unless $\lambda\mu=1$. By semisimplicity both spaces are sums of eigenspaces $E_\lambda$, $E'_\mu$, and the pairing is the orthogonal sum of the pairings $E_\lambda\times E'_{\lambda^{-1}}$. Hence
\[
 \langle\ ,\ \rangle:\ E_1\times E'_1\longrightarrow\Q_\ell\quad\text{is perfect, and}\quad s_{d-r}=\dim E'_1=\dim E_1=s_r .
\]
By hypothesis there are rational cycles $A_1,\ldots,A_{s_r}$ of codimension $r$ and $B_1,\ldots,B_{s_r}$ of codimension $d-r$ whose classes are bases of $E_1$ and $E'_1$. Put
\[
 M=\bigl(\deg(A_i\cdot B_j)\bigr)_{i,j}=\bigl(\langle\mathrm{cl}(A_i),\mathrm{cl}(B_j)\rangle\bigr)_{i,j}\in\GL_{s_r}(\Q).
\]
If $\sum_i c_i A_i$, with $c\in\Q^{s_r}$, is numerically trivial, then $c^tM=0$ and $c=0$. Thus $\dim_\Q\mathrm{Num}^r(Z)_\Q\ge s_r$. Conversely, for any rational cycle $C$ over $k$ its class in $E_1$ has a unique expression $\sum_i c_i\,\mathrm{cl}(A_i)$ over $\Q_\ell$. Pairing with the $B_j$ gives
\[
 c^t=\bigl(\deg(C\cdot B_j)\bigr)_{j=1}^{s_r}M^{-1}\in\Q^{s_r}.
\]
Hence these same $A_i$ span modulo homological equivalence already over $\Q$. Homological triviality implies numerical triviality, so
\[
 \dim_\Q\mathrm{Num}^r(Z)_\Q\le\dim_\Q\bigl(\mathcal Z^r(Z)_\Q/\!\sim_{\rm hom}\bigr)\le\dim_{\Q_\ell} E_1=s_r .
\]
All three numbers equal $s_r$, which is \eqref{fin:full} at $\ell$. The surjection $\mathcal Z^r(Z)_\Q/\!\sim_{\rm hom}\ \to\ \mathrm{Num}^r(Z)_\Q$ between spaces of equal finite dimension is an isomorphism, so homological and numerical equivalence agree for rational cycles.

\emph{Step 4: the other primes.} Let $\ell'\ne p$. The classes of $A_1,\ldots,A_{s_r}$ in $H^{2r}(Z_{\bar k},\Q_{\ell'}(r))^{F=1}$ are independent, since their pairings with the classes of the $B_j$ form the same matrix $M$. By Step~1 the eigenvalue $q^r$ has algebraic multiplicity $s_r$ in $P_{2r}(Z,T)$, which does not depend on $\ell'$, so this fixed space has dimension at most $s_r$. Hence the classes span it.

\emph{Step 5: crystalline classes.} Let $q=p^a$, $K_0=W(k)[1/p]$, $D=H^{2r}_{\rm cris}(Z/W(k))[1/p]$ and let $\varphi$ be the $\sigma$-semilinear Frobenius on $D$. Then $\varphi^a$ is $K_0$-linear and, by \cite[Theorem~1]{KM},
\[
 \det(1-\varphi^aT\mid D)=P_{2r}(Z,T),\qquad\text{so}\qquad D':=\ker(\varphi^a-q^r)\ \text{has}\ \dim_{K_0}D'\le s_r .
\]
If $\varphi x=p^rx$ then $\varphi^ax=p^{ar}x=q^rx$, so $D^{\varphi=p^r}\subseteq D'$. On $D'$ the map $\psi=p^{-r}\varphi$ is bijective, $\sigma$-semilinear and satisfies $\psi^a=q^{-r}\varphi^a=\mathrm{id}$. By Galois descent for the cyclic extension $K_0/\Q_p$ of degree $a$,
\[
 D'=K_0\otimes_{\Q_p}D'^{\,\psi=1},\qquad D^{\varphi=p^r}=D'^{\,\psi=1},\qquad
 \dim_{\Q_p}D^{\varphi=p^r}=\dim_{K_0}D'\le s_r .
\]
The crystalline cycle class map is compatible with intersection products and the trace map \cite{GilletMessing}, so $\langle\mathrm{cl}_{\rm cris}(A_i),\mathrm{cl}_{\rm cris}(B_j)\rangle=\deg(A_i\cdot B_j)$ and the matrix $M$ shows that the $s_r$ classes $\mathrm{cl}_{\rm cris}(A_i)\in D^{\varphi=p^r}$ are independent. Hence they span $D^{\varphi=p^r}$ over $\Q_p$.
\end{proof}

\subsection{One intersection number per K3 surface}\label{fin:onesub}
The height of a K3 surface over a field of characteristic $p$ is the height $h\in\{1,\ldots,10,\infty\}$ of its formal Brauer group \cite{ArtinMazur}. Finite height means that the surface is not supersingular. Then the slopes of $H^2_{\rm cris}$ are $1-1/h$, $1$ and $1+1/h$, with multiplicities $h$, $22-2h$ and $h$, and the geometric N\'eron--Severi classes have slope $1$.

\emph{Spectra and root fields.} Let $X$ be a K3 surface over $\F_q$. Its normalized transcendental spectrum is the multiset of eigenvalues of geometric Frobenius on $V_X\subset H^2(X_{\bar k},\Q_\ell(1))$ defined below. Over $\F_{q^n}$ each eigenvalue $\beta$ is replaced by $\beta^n$. Choose $n_0$ such that ratios of distinct eigenvalues are nontorsion and the group generated by the eigenvalues is torsion free. For $n_0\mid n$ the field $\Q(\beta^n)$ does not depend on $n$; it is the stable normalized root field. Two surfaces have equal stable spectra if their spectra coincide over a common such extension.

For a K3 surface $X$ put $V_X=\operatorname{NS}(X_{\bar k})_{\mathbb Q_\ell}^{\perp}\subset H^2(X,\mathbb Q_\ell(1))$. The projector $\pi_X$ onto $V_X$ uses a degree-one rational zero-cycle and the inverse divisor intersection matrix. For an abelian variety $A$ of dimension $g>0$, the projector $\pi_1^A$ onto $H^1(A)$ is a polynomial in multiplication-by-two pullback \cite{DeningerMurre}. A projected cycle $z$ on $X\times A^2$ below means the image of a rational codimension-two cycle by $\pi_X\otimes\pi_1^A\otimes\pi_1^A$. For an ample divisor $L$ on $A$, write $L_j$ for its pullback from copy $j$. We seek a single cycle satisfying
\begin{equation}\label{fin:square}
             \deg(z^2 L_1^{g-1} L_2^{g-1})\ne0 .
\end{equation}
All operations on projected cycles may be interpreted modulo homological equivalence. A Galois-stable subspace $M$ of the cohomology of $Y$ is a realized retract of a subspace $M'$ of the cohomology of $Y'$ if there are algebraic correspondences $i$ from $Y$ to $Y'$ and $r$ from $Y'$ to $Y$, defined over the ground field, with $i(M)\subseteq M'$ and $r\circ i$ the identity on $M$. A realized isomorphism is a realized retract with $i(M)=M'$. By the abelian input we mean \cite[Theorem 3.1]{Milne}.

\begin{theorem}\label{fin:one}
Assume the abelian input of \cite[Theorem 3.1]{Milne}. Fix a finite list of K3 surfaces. For each finite-height member $X$ choose, after extension, a Kuga--Satake variety $A_X$ with the Frobenius embedding of \cite[(3.7)]{IIKHS}. The following are equivalent.
\begin{enumerate}
\item Full Tate holds for every product of powers of the list with arbitrary abelian varieties over every extension.
\item For each finite-height $X$, condition \eqref{fin:square} holds over some extension with $A=A_X$.
\item For each finite-height $X$, condition \eqref{fin:square} holds over some extension with some abelian variety $A$.
\end{enumerate}
In the first condition it suffices to assume surjectivity at one prime on the indicated projected codimension-two spaces for the products $X\times A_X^2$ over a common field of definition of the embeddings. The crystalline conclusion of Lemma~\ref{fin:transfer} holds for all the products in the theorem.
\end{theorem}
\begin{proof}\label{proof:finite2}
Throughout, $g=\dim A$, $H^1=H^1(A_{\bar k},\Q_\ell)$, and the bilinear forms are
\[
 (v,v')=\deg(v\cup v')\ \ \text{on }V_X,\qquad
 \langle a,b\rangle_L=\deg(a\cup b\cup L^{g-1})\ \ \text{on }H^1 .
\]
The first is symmetric and nondegenerate on $V_X$, the orthogonal complement of the nondegenerate space $\NS(X_{\bar k})_{\Q_\ell}$. The second is alternating and nondegenerate by hard Lefschetz. For $z=v\otimes a\otimes b$ and $z'=v'\otimes a'\otimes b'$ in $\mathcal T:=V_X\otimes H^1\otimes H^1(1)$, the Koszul rule gives $z\cdot z'=(-1)^{\deg b\,\deg a'}(vv')\otimes(aa')\otimes(bb')=-(vv')\otimes(aa')\otimes(bb')$, so the form of \eqref{fin:square} is
\begin{equation*}
 \beta(z,z'):=\deg\bigl(z\cdot z'\cdot L_1^{g-1}L_2^{g-1}\bigr)=-(v,v')\,\langle a,a'\rangle_L\,\langle b,b'\rangle_L .
\end{equation*}
It is symmetric (one symmetric and two alternating factors) and nondegenerate on $\mathcal T$.

\emph{Step 0: semisimplicity.} $F$ is semisimple on $H^*(X_{\bar k})$ \cite{Deligne-K3} and on $H^*(A_{\bar k})$ \cite{TateEnd}. If $F_1,F_2$ are semisimple operators in characteristic zero, $F_1\otimes F_2$ is diagonal in a product of eigenbases. So $F$ is semisimple on every product.

\emph{Step 1: $(1)\Rightarrow(2)$.} Over a field of definition of $A_X$ and of the embedding of \cite[(3.7)]{IIKHS},
\[
 \iota:V_X\hookrightarrow\End(H^1(A_X)),\qquad \iota(Fv)=F\,\iota(v)\,F^{-1}.
\]
Using $(\ ,\ )$ and $\langle\ ,\ \rangle_L$ one has $V_X^\vee\cong V_X$ and $\End(H^1)=H^1\otimes(H^1)^\vee\cong H^1\otimes H^1(1)$, hence
\[
 0\ne\iota\in\Hom(V_X,H^1\otimes H^1(1))\cong V_X\otimes H^1\otimes H^1(1)=\mathcal T,\qquad F\iota=\iota .
\]
So $\mathcal T^{F=1}\ne0$. For eigenvectors $Fz=\lambda z$, $Fz'=\mu z'$ we have $\beta(z,z')=\lambda\mu\,\beta(z,z')$; with Step~0 this makes $\beta$ nondegenerate on $\mathcal T^{F=1}$. By (1) at one prime, $\mathcal T^{F=1}$ is the $\Q_\ell$-span of the classes $\mathrm{cl}(z)$ of projected rational cycles. If $\beta(z,z)=0$ for every rational projected $z$, then $2\beta(z,z')=\beta(z+z',z+z')-\beta(z,z)-\beta(z',z')=0$ for all of them, hence $\beta=0$ on $\mathcal T^{F=1}$, a contradiction. So some rational projected $z$ satisfies \eqref{fin:square}. Only surjectivity at one prime onto $\mathcal T^{F=1}$ was used.

\emph{Step 2: $(2)\Rightarrow(3)$} is trivial.

\emph{Step 3: the composite $u^\dagger u$.} Let $z$ satisfy \eqref{fin:square} and write $\mathrm{cl}(z)=\sum_iv_i\otimes w_i$ with $v_i\in V_X$ and $w_i\in\mathcal H:=H^1\otimes H^1(1)$. On $\mathcal H$ put $\langle a\otimes b,a'\otimes b'\rangle_{\mathcal H}=-\langle a,a'\rangle_L\langle b,b'\rangle_L$. The correspondence $z$ and its transpose combined with $L_1^{g-1}L_2^{g-1}$ induce
\[
 u:V_X\to\mathcal H,\quad u(v)=\sum_i(v,v_i)\,w_i,\qquad
 u^\dagger:\mathcal H\to V_X,\quad u^\dagger(w)=\sum_i\langle w,w_i\rangle_{\mathcal H}\,v_i ,
\]
and $(u^\dagger w,v)=\langle w,uv\rangle_{\mathcal H}$. Both are algebraic. Since $v\mapsto(v,v_i)v_j$ has trace $(v_j,v_i)$,
\[
 \operatorname{tr}(u^\dagger u)=\sum_{i,j}(v_j,v_i)\,\langle w_i,w_j\rangle_{\mathcal H}=\beta(z,z)\ne0 .
\]
The endomorphism $\gamma=u^\dagger u$ is induced by the algebraic cycle $\Gamma=\pi_X\circ{}^tz\circ(L_1^{g-1}L_2^{g-1})\circ z\circ\pi_X$ on $X\times X$, which acts only on $V_X\subset H^2$. By the Lefschetz formula $\deg(\Gamma\cdot\Delta_X)=\sum_i(-1)^i\operatorname{tr}(\Gamma_*\mid H^i)$,
\[
 \deg(\Gamma\cdot\Delta_X)=\operatorname{tr}(\gamma)=\beta(z,z)\ne0,
\]
so $\Gamma$ is not numerically trivial.

\emph{Step 4: a numerical inverse.} By \cite[Corollary 2.2, Proposition 2.7, Theorem 2.8]{IIKHS} the algebra $\End(t^2_{\rm num}(X))=\pi_X\circ\CH^2(X\times X)_{\Q,{\rm num}}\circ\pi_X$ is a division algebra with unit $\pi_X$. Hence there is an algebraic cycle $\delta=\pi_X\circ\delta\circ\pi_X$ with
\[
 \delta\circ\Gamma\ \sim_{\rm num}\ \pi_X .
\]

\emph{Step 5: from numerical to homological equivalence.} The Hodge standard conjecture holds for $X\times X$ \cite{IIKHS}, and the Lefschetz standard conjecture holds for products of surfaces \cite{Kleiman,Lieberman}. Together they give $\sim_{\rm hom}=\sim_{\rm num}$ for algebraic cycles on $X\times X$ \cite[\S5]{Kleiman}. Therefore $\delta\circ\Gamma=\pi_X$ in $H^4((X\times X)_{\bar k},\Q_\ell(2))$, that is
\[
 \delta_*\circ\gamma=\mathrm{id}_{V_X},\qquad r:=\delta_*\circ u^\dagger:\ \mathcal H\to V_X,\qquad r\circ u=\mathrm{id}_{V_X},
\]
at every prime $\ell\ne p$. Thus $V_X$ is a realized retract of $\mathcal H=H^1(A)\otimes H^1(A)(1)$.

\emph{Step 6: $(3)\Rightarrow(1)$.} Pass to a finite extension $k'$ over which $\NS(X_{i,\bar k})$ is generated by divisors defined over $k'$, a zero-cycle of degree one exists on each $X_i$, and the maps of Step~5 are defined. By the Tate conjecture for divisors \cite{NygaardOgus,Charles,MadapusiPera,KimMP,IIK}, with algebraic projectors,
\[
 H^*(X_{i,\bar k},\Q_\ell)=\Q_\ell\ \oplus\ \NS(X_{i,\bar k})_{\Q_\ell}(-1)\ \oplus\ V_{X_i}(-1)\ \oplus\ \Q_\ell(-2),
\]
and $V_{X_i}=0$ for supersingular members, where $\rho=22$ \cite{Artin}. Let $P=\prod_iX_i^{b_i}\times A'$ with $A'$ abelian. By K\"unneth, $H^*(P_{\bar k})$ is a direct sum of summands
\[
 S=\bigotimes_i V_{X_i}(-1)^{\otimes n_i}\otimes(\text{Tate lines spanned by algebraic classes})\otimes H^{e}(A'_{\bar k}),
\]
whose projectors are algebraic, using \cite{DeningerMurre} on $A'$. Here we separate the divisor space into individual lines by a basis and its intersection-dual basis. For each finite-height $X_i$ let $A_i$ be the abelian variety supplied by (3). On a transcendental position Step~5, untwisted, gives a split map of degree zero
\[
 V_{X_i}(-1)\ \xrightarrow{u_i}\ H^1(A_i)\otimes H^1(A_i)
 \ \xrightarrow{r_i}\ V_{X_i}(-1).
\]
On each algebraic position of degree $2b$ with $b=0,1,2$, choose a generator $D$ and a dual class $\check D$ of degree $4-2b$, both algebraic with $\deg(D\cdot\check D)=1$. On a fixed abelian surface $S_0$ choose analogous classes $T_b,\check T_b$ using the fundamental class, an ample divisor and a point class, normalized over $\Q$. Then $\check D\times T_b$ and $\check T_b\times D$ give the inclusion and retraction for this line. All the data may be defined over one common finite extension $k'/k$.

If there are $a_S$ algebraic positions, tensor these maps with the ones above and the identity on the abelian summand. For $S$ in degree $j$ this yields algebraic correspondences of degree zero
\[
 S\xrightarrow{\ \mathcal U_S\ }H^j(B_S)\xrightarrow{\ \mathcal R_S\ }S,
 \qquad B_S=\prod_{i:n_i>0}A_i^{2n_i}\times S_0^{a_S}\times A',
 \qquad \mathcal R_S\mathcal U_S=\mathrm{id}_S .
\]
For any $k''\supseteq k'$ finite over $k$, these maps commute with $F'=F^{[k'':k]}$. If $\xi\in S(c)^{F'=1}$, then $\mathcal U_S\xi$ is a Tate class on an abelian variety, algebraic by \cite[Theorem 3.1]{Milne}, and
\[
 \xi=\mathcal R_S(\mathcal U_S\xi)\ \ \text{is algebraic.}
\]
For a class fixed over a field $k\subseteq k_1\subseteq k''$, write it as a $\Q_\ell$-combination of classes of cycles $C_m$ over $k''$; with $f:P_{k''}\to P_{k_1}$, the class equals $[k'':k_1]^{-1}\sum_mc_m\,\mathrm{cl}(f_*C_m)$. By Step~0 and Lemma~\ref{fin:transfer}, full Tate and the crystalline statement follow.
\end{proof}

\begin{remark}\label{fin:supports}
The same products satisfy the generalized Tate assertion in $\ell$-adic cohomology, using \cite[\S3.3]{Milne}. That assertion says: if $U\subseteq H^j(P_{\bar k},\Q_\ell)$ is $F$-stable and
\[
 \lambda\,q^{-c}\ \text{is an algebraic integer for every eigenvalue }\lambda\text{ of }F\text{ on }U,
\]
then $U\subseteq N^cH^j(P_{\bar k},\Q_\ell)$. Over the common extension $k'/k$ of Step~6, assemble the maps into a split inclusion of $H^j(P_{\bar k})$ in $\bigoplus_S H^j(B_S)$, with projection to each $S$ before inclusion. Write $\mathcal U,\mathcal R$ for the two maps and $N=[k':k]$. They preserve degrees and commute with $F^N$. The eigenvalues on $\mathcal U(U)$ are the $\lambda^N$ from $U$, and $\lambda^N(q^N)^{-c}$ is integral. Applying \cite[\S3.3]{Milne} to the projection of this subspace in each summand gives
\[
 \mathcal U(U)\subseteq\bigoplus_S N^c H^j(B_{S,\bar k},\Q_\ell).
\]
A degree-zero correspondence maps $N^c$ into $N^c$. Move its cycle to meet the inverse image of the support properly and project the intersection, as in \eqref{lv:move} with $u=0$. That proof is valid over any algebraically closed field. Hence
\[
 U=\mathcal R(\mathcal U(U))\subseteq\mathcal R(N^cH^j)\subseteq N^cH^j(P_{\bar k},\Q_\ell).
\]
The support is defined over $\bar k$, and the union of its finitely many Galois conjugates is defined over $k$.
\end{remark}

\begin{corollary}\label{fin:lifts}
The mixed conclusions of Theorem~\ref{fin:one} and Remark~\ref{fin:supports} hold with no further tests for the following K3 surfaces, in arbitrary combination.
\begin{enumerate}
\item Surfaces with geometric Picard number $\rho\ge18$.
\item Surfaces with $\rho=16$ whose stable normalized root field contains an imaginary quadratic field. This includes every nonneat surface with $\rho=16$, in the sense of \cite{Li16}.
\item More generally, finite-height surfaces with a Picard-rank-preserving projective lift to characteristic zero as in \cite[\S4]{Li16} whose standard Kuga--Satake correspondence is algebraic.
\end{enumerate}
\end{corollary}
\begin{proof}\label{proof:finite3}
For a supersingular surface $\rho=22$ \cite{Artin} and $V_X=0$, so the algebraic positions of Step~6 already suffice. We henceforth assume finite height. We treat case (3) first and then reduce the remaining cases to it.

\emph{Case (3).} Let $\tilde X$ be a Picard-rank-preserving projective lift with algebraic Kuga--Satake correspondence. Exterior degree one in \cite[Lemmas 4.2 and 4.4 and proof of Theorem 4.1]{Li16}, that is the realized abelian summand of \cite[Proposition 7.3]{Li16}, gives over a finite residue extension an abelian variety $A_0$ and algebraic correspondences
\[
 i:X\vdash A_0^2,\qquad r:A_0^2\vdash X,\qquad i(V_X)\subseteq H^1(A_0)\otimes H^1(A_0)(1),\qquad r\circ i=\mathrm{id}_{V_X}.
\]
This is the realized retraction of Step~5 in the proof of Theorem~\ref{fin:one}, and Step~6 of that proof applies verbatim.

\emph{A CM lift with a prescribed field.} Let $X$ have finite height, and pass to a field where distinct normalized transcendental roots have nontorsion ratios. Let $\mathcal A=\End(t^2_{\rm num}(X))$ and let $E$ be the field generated by one normalized root. By \cite[Theorem 2.8]{IIKHS}, $E$ is the center of $\mathcal A$, it is CM, and the involution $*$ of $\mathcal A$ restricts to complex conjugation on $E$. By \cite[Corollary 3.6]{IIKHS},
\[
 \mathcal A\otimes_\Q\R\ \cong\ \prod_{\sigma}M_n(\C),\qquad x^*=\bar x^{\,t}\ \text{on each factor},
\]
the product running over the pairs of complex embeddings $\sigma$ of $E$. Let $\mathcal A^+=\{x\in\mathcal A:x^*=x\}$, a $\Q$-subspace with $\mathcal A^+\otimes\R=\prod_\sigma\mathrm{Herm}_n$. The discriminant of the characteristic polynomial is a nonzero polynomial function on $\mathrm{Herm}_n$, so the set of $x$ with $n$ distinct eigenvalues in every factor is open and dense, and it contains some $x\in\mathcal A^+$ because $\mathcal A^+$ is dense in $\mathcal A^+\otimes\R$. The reduced characteristic polynomial $\chi_x\in E[T]$ then has $n$ distinct roots, so
\[
 [E[x]:E]=n,\qquad E[x]\subseteq\mathcal A\ \text{commutative, hence a field (}\mathcal A\text{ is a division algebra)},
\]
a maximal subfield stable under $*$. Since $x$ is self-adjoint for a positive involution, $\Q[x]$ is totally real, and $E[x]=E\cdot\Q[x]$ is CM. By \cite[Theorem 3.10]{IIKHS} there is a Picard-rank-preserving CM lift on which $E[x]$ acts, with $*$ as adjoint involution.

\emph{Case (1).} For finite height and $\rho\ge18$ any Picard-rank-preserving projective lift works, and such lifts exist \cite{NygaardOgus,LieblichMaulik}. Its transcendental space $T$ has $\dim T=22-\rho\le4$ and signature $(2,20-\rho)$. Diagonalize $T\cong\langle a_1,\ldots,a_n\rangle$ with $n\le4$ and, if $n=4$, $a_4<0$. In a hyperbolic plane $U=\langle e,f\rangle$, with $e^2=f^2=0$ and $e\cdot f=1$, one has $(e+\tfrac a2f)^2=a$ for every $a\in\Q^\times$. Let $\epsilon$ generate $\langle-b\rangle$, so $\epsilon^2=-b$. The map
\[
 t_k\longmapsto e_k+\tfrac{a_k}{2}f_k\quad(k\le\min(n,3)),\qquad t_4\longmapsto c^{-1}\epsilon,\quad b:=-a_4c^2\in\Z_{>0},
\]
into $U^{\oplus3}\perp\langle-b\rangle$ preserves squares, and the images are pairwise orthogonal, so it is an isometric embedding.

\emph{Case (2).} For $\rho=16$, $\dim T=6$ with signature $(2,4)$. The CM lift above, with an imaginary quadratic field inside $E[x]$ acting with conjugate adjoint, embeds $T$ into $U^{\oplus3}\perp\langle-b\rangle$ by \cite[Lemma 5.2]{Li16}.

\emph{Conclusion.} Rationally $\langle-b\rangle\cong\langle-16b\rangle$ and $16b=2(n+1)$ with $n=8b-1\ge7$. So in cases (1) and (2) the transcendental space embeds into $U^{\oplus3}\perp\langle-2(n+1)\rangle$, and \cite[Theorem 5.11(i)]{FlK} makes the Kuga--Satake correspondence of the lift algebraic. Case (3) then applies. The nonneat assertion is \cite[Theorem 1.2]{Li16}.
\end{proof}

\begin{corollary}\label{fin:ns}
For $\rho=16$ the unrestricted abelian conclusion of Corollary~\ref{fin:lifts} also follows from the following test on the geometric divisor intersection form $D$. In the Witt group of $\Q$, require the anisotropic part of
\[
     \left(U^{\oplus3}\perp E_8(-1)^{\oplus2}\right)_{\Q}\perp(-D_{\Q})
\]
to have dimension two. Here $E_8(-1)$ is the negative definite root lattice. This test does not require knowledge of the endomorphisms of a lift.
\end{corollary}
\begin{proof}\label{proof:finite4}
Let $\tilde X$ be a Picard-rank-preserving projective lift; it exists by \cite{IIK} or by the construction in the preceding proof. Specialization $\mathrm{sp}:\NS(\tilde X_{\bar K})\to\NS(X_{\bar k})$ is an injective isometry of lattices of the same rank, hence an isometry after $\otimes\Q$:
\[
 \NS(\tilde X_{\bar K})_\Q\cong(\NS(X_{\bar k})_\Q,D).
\]
On the complex lift $H^2(\tilde X,\Q)\cong\Lambda_\Q:=(U^{\oplus3}\perp E_8(-1)^{\oplus2})_\Q$ and $H^2=\NS_\Q\perp T_\Q$. Since $\NS_\Q\perp(-\NS_\Q)$ is hyperbolic, in the Witt group $W(\Q)$
\[
 [\Lambda_\Q\perp(-D_\Q)]=[\NS_\Q]+[T_\Q]-[\NS_\Q]=[T_\Q].
\]
Here $\dim T_\Q=22-16=6$ and $T_\Q$ has signature $(2,4)$, so its Witt index satisfies $i_\Q(T_\Q)\le2$ and its anisotropic part has dimension $6-2i_\Q(T_\Q)\ge2$. The test says this dimension is $2$, that is $i_\Q(T_\Q)=2$ and
\[
 T_\Q\cong U^{\oplus2}\perp\langle-c_1,-c_2\rangle,\qquad c_1,c_2\in\Q_{>0}.
\]
The map that is the identity on $U^{\oplus2}$ and sends the two last basis vectors to $e_3-\tfrac{c_1}2f_3$ and to $c^{-1}\epsilon$, with $\epsilon^2=-b$ and $b=c_2c^2\in\Z_{>0}$, is an isometric embedding $T_\Q\hookrightarrow U^{\oplus3}\perp\langle-b\rangle$. Conclude with \cite[Theorem 5.11(i)]{FlK} and case (3) of Corollary~\ref{fin:lifts}. The test involves only $D$, not the lift.
\end{proof}

\subsection{The remaining sextic spectra and pair tests}

Normalize a Frobenius eigenvalue $\lambda$ in degree $j$ by $\lambda q^{-j/2}$, taking either square root. We use additive notation in
\[
 \mathcal W=(\overline{\mathbb Q}^{\,*}/\mu_\infty)\otimes_{\mathbb Z}\mathbb Q.
\]
For a variety $Y$ let $W(Y)$ denote the span of these normalized classes in all degrees. For a K3 surface it is the span from $V_Y$ alone. A common field extension multiplies all classes by the same positive integer. The span is a representation of the Galois group of a finite normal splitting field, enlarged as necessary. Its dimension, and that of any sum of such spans, is the rank of the matrix of valuations at all primes above $p$. Indeed, the normalized numbers are units away from $p$ and have all complex absolute values one. Clearing denominators and applying Kronecker's theorem gives injectivity of the valuation map on their rational span, as in \cite[Theorem 2.2]{Li10}.

\begin{lemma}\label{fin:ind}
Let $X_i$ be finite-height K3 surfaces. Work after raising Frobenius to a common power killing torsion in the group generated by the normalized roots. Suppose that on each $V_{X_i}$ there are $m_i\ge3$ reciprocal pairs of simple roots. Assume the Galois action on these roots contains all independent inversions of the pairs, and the induced permutation group on the pairs has no nontrivial normal $2$-subgroup. Then the following hold.
\begin{enumerate}
\item $W(X_i)$ is absolutely irreducible of dimension $m_i$. The classes of one root per reciprocal pair are a basis.
\item After retaining just one surface for each distinct normalized transcendental spectrum, the sum of the $W(X_i)$ inside $\mathcal W$ is direct.
\end{enumerate}
Every K3 surface of geometric Picard number $16$ whose stable normalized root field contains no imaginary quadratic field meets these hypotheses.
\end{lemma}
\begin{proof}\label{proof:finite5}
Fix one surface $X=X_i$ with $m=m_i$ pairs, and choose one root $\alpha_j$ in the $j$-th reciprocal pair, $1\le j\le m$. For $\sigma\in G=\mathrm{Gal}(\overline\Q/\Q)$ write
\[
 \sigma(\alpha_j)=\alpha_{\bar\sigma(j)}^{\,\epsilon_j(\sigma)},\qquad \bar\sigma\in S_m,\quad \epsilon_j(\sigma)\in\{\pm1\}.
\]
Let $\Gamma\subseteq\{\pm1\}^m\rtimes S_m$ be the image of $\sigma\mapsto(\epsilon(\sigma),\bar\sigma)$ and $N_\Gamma=\Gamma\cap\{\pm1\}^m$. Let $\mathbb D=\bigoplus_{j=1}^m\Q e_j$ with $\sigma e_j=\epsilon_j(\sigma)\,e_{\bar\sigma(j)}$, the signed permutation module, and
\[
 f:\mathbb D\longrightarrow\mathcal W,\qquad f(e_j)=[\alpha_j].
\]
Since $[\alpha^{-1}]=-[\alpha]$, $f$ is $G$-equivariant, and $f(\mathbb D)=W(X)$.

\emph{Step 1: $\mathbb D$ is absolutely irreducible.} By hypothesis $N_\Gamma=\{\pm1\}^m$. On $\overline\Q e_j$ it acts through the character $\varepsilon_j(\epsilon)=\epsilon_j$, and $\varepsilon_1,\ldots,\varepsilon_m$ are distinct. The roots are simple and their polynomial is irreducible \cite[Proposition 2.4]{IIKHS}, so $G$ permutes the roots, hence the lines $\overline\Q e_j$, transitively. A $\Gamma$-stable subspace of $\mathbb D\otimes\overline\Q$ is $N_\Gamma$-stable, hence of the form $\bigoplus_{j\in J}\overline\Q e_j$, and transitivity forces $J=\emptyset$ or $J=\{1,\ldots,m\}$.

\emph{Step 2: $f\ne0$.} If some $\alpha_j$ were a root of unity, then after a finite extension $\alpha_j=1$ and $V_X$ would contain a Tate class. That class would be algebraic by the Tate conjecture for divisors \cite{NygaardOgus,MadapusiPera,KimMP,IIK}, contrary to $V_X=\NS(X_{\bar k})^\perp_{\Q_\ell}$. So $[\alpha_j]\ne0$. Since $\mathbb D$ is irreducible, $\ker f=0$ and
\[
 W(X)\cong\mathbb D,\qquad \dim W(X)=m,\qquad\text{basis }[\alpha_1],\ldots,[\alpha_m].
\]
This proves assertion (1).

\emph{Step 3: intertwiners are signed permutations.} Fix a finite quotient $\overline G$ of $G$ through which all the actions factor, and suppose $\phi:\mathbb D_i\to\mathbb D_{i'}$ is a $\overline G$-isomorphism. The kernels of $\overline G\to\GL(\mathbb D_i)$ and $\overline G\to\GL(\mathbb D_{i'})$ coincide, so $\phi\Gamma_i\phi^{-1}=\Gamma_{i'}$ and $\phi\,O_2(\Gamma_i)\,\phi^{-1}=O_2(\Gamma_{i'})$, where $O_2$ is the largest normal $2$-subgroup. Since $\Gamma_i/N_{\Gamma_i}$ is the permutation image, which has no nontrivial normal $2$-subgroup,
\[
 O_2(\Gamma_i)=N_{\Gamma_i}=\{\pm1\}^{m}.
\]
Hence $\phi$ maps the $N_{\Gamma_i}$-isotypic lines to the $N_{\Gamma_{i'}}$-isotypic lines: $\phi(e_j)=c_j\,e'_{\tau(j)}$ for a bijection $\tau$ and $c_j\in\Q^\times$, where $\phi$ can be taken rational because $\End_{\overline G}(\mathbb D)=\Q$. From $\phi(\sigma e_j)=\sigma\phi(e_j)$ one gets $|c_{\bar\sigma(j)}|=|c_j|$, and transitivity gives $|c_j|=|c_1|$ for all $j$. After dividing by $|c_1|$, $\phi$ is a signed permutation. Fix one module $\mathbb D$ in each isomorphism class and such identifications, and write $f_i:\mathbb D\to\mathcal W$ for the resulting maps.

\emph{Step 4: valuations.} Fix a place $v$ of $\overline\Q$ above $p$ with $v(q)=1$; it vanishes on roots of unity and extends to $\mathcal W$. For a surface of height $h_i<\infty$ the slopes recalled in Section~\ref{fin:onesub} give, for the normalized roots on $V_{X_i}$,
\[
 v(\alpha)\in\{-1/h_i,\ 0,\ 1/h_i\},\qquad \#\{\alpha:v(\alpha)=-1/h_i\}=h_i ,
\]
and these $h_i$ roots lie in distinct pairs. Hence, with $S_i\subseteq\{1,\ldots,m\}$ of size $h_i$,
\[
 v\circ f_i=\frac1{h_i}\sum_{j\in S_i}\pm e_j^*.
\]

\emph{Step 5: $S_i$ is one $G_v$-orbit.} Apply \cite[Proposition 2.4(2)--(4)]{IIKHS} over the current finite field. Simplicity gives $e=1$ in that proposition. The normalized spectrum is stable under inversion by duality, so it is also the root set of the reciprocal characteristic polynomial. In the notation there, the monic polynomial
\[
 Q_i(T)=\prod_{v(\alpha)=-1/h_i}(T-\alpha)=T^{h_i}Q_{<0}(1/T)
\]
is irreducible over $\Q_p$ by part~(4), since taking the reciprocal preserves irreducibility here. Thus the decomposition group $G_v$ acts transitively on these roots and hence on the corresponding pairs $S_i$. This argument works over every common extension on which the roots are simple.

\emph{Step 6: equal supports force equal spectra.} For $\gamma\in G_v$ we have $v\circ\gamma=v$, so $vf_i(\gamma e_j)=vf_i(e_j)$, that is
\[
 vf_i(e_{\bar\gamma(j)})=\epsilon_j(\gamma)\,vf_i(e_j)\qquad(\gamma\in G_v).
\]
A functional with this property and support in one transitive orbit is determined by its value at one point. If $S_i=S_{i'}$, then $h_i=h_{i'}$ and $vf_i=\pm vf_{i'}$. For another place $v'=v\circ\tau^{-1}$ one has $v'f_i=vf_i\circ\tau^{-1}$, so the same sign works at every place over $p$. Each coordinate of $f_i\mp f_{i'}$ is then the class of a number which is a unit away from $p$ (normalized roots are $\alpha/q$ with $\alpha$ integral), has valuation $0$ at all places above $p$, and has all archimedean absolute values $1$. By Kronecker's theorem it is a root of unity, i.e.\ zero in $\mathcal W$ \cite[Theorem 2.2]{Li10}. So $f_i=\pm f_{i'}$, and since torsion has been killed, the reciprocal spectra coincide.

\emph{Step 7: directness.} Retain one surface for each spectrum. Within one isomorphism class the sets $S_i$ are $G_v$-orbits on $\{1,\ldots,m\}$, hence equal or disjoint, and by Step~6 pairwise disjoint. If $\sum_ic_if_i=0$ with $c_i\in\Q$, then $\sum_ic_i\,vf_i=0$; disjoint supports and $vf_i\ne0$ give $c_i=0$. Let $\Phi:\mathbb D^{\oplus n}\to\mathcal W$, $(x_i)\mapsto\sum_if_i(x_i)$. If $\ker\Phi\ne0$, semisimplicity gives an embedding $\mathbb D\hookrightarrow\ker\Phi$, necessarily of the form $x\mapsto(c_1x,\ldots,c_nx)$ with $c_i\in\End_{\overline G}(\mathbb D)=\Q$, and then $\sum_ic_if_i=0$, a contradiction. Images of nonisomorphic irreducible modules in the semisimple module $\mathcal W$ are independent. This proves assertion (2).

\emph{Step 8: $\rho=16$.} Now $\dim V_X=6$ and the characteristic polynomial of $F$ on $V_X$ is $P^e$ with $P$ irreducible \cite[Proposition 2.4]{IIKHS}, $\deg P\cdot e=6$. A root $\alpha$ is not a root of unity (Step 2) and $|\iota(\alpha)|=1$ for every embedding, so $\bar\alpha=\alpha^{-1}\ne\alpha$ and $\Q(\alpha)$ is CM: $\deg P\in\{2,6\}$. Degree $2$ would make $\Q(\alpha)$ imaginary quadratic, which is excluded. So
\[
 \deg P=6,\qquad e=1,\qquad m=3,\qquad \Gamma/N_\Gamma\in\{C_3,S_3\},\qquad O_2(C_3)=O_2(S_3)=1 .
\]
Complex conjugation $c$ inverts all roots, so $c\mapsto(-1,-1,-1)\in N_\Gamma$. Let $g\in\Gamma$ map to a $3$-cycle. As an $\F_2[\langle g\rangle]$-module,
\[
 \{\pm1\}^3=\langle(-1,-1,-1)\rangle\oplus\{\epsilon:\epsilon_1\epsilon_2\epsilon_3=1\},
\]
with the second summand irreducible of dimension $2$. So the $g$-stable subgroups containing $(-1,-1,-1)$ are the diagonal $\Delta$ and $\{\pm1\}^3$. Suppose $N_\Gamma=\Delta$. The map $\chi(\epsilon,\bar\sigma)=\epsilon_1\epsilon_2\epsilon_3$ is a character of $\Gamma$ with $\chi(c)=-1$. The stabilizer $\Gamma_\alpha$ of a root injects into the stabilizer of its pair in $\Gamma/N_\Gamma$, because $\Gamma_\alpha\cap N_\Gamma=\{1\}$ (the element $-1$ moves $\alpha$); so $|\Gamma_\alpha|\le2$. If $\Gamma_\alpha=1$, take $\chi'=\chi$. If $\Gamma_\alpha=\langle s\rangle$ with $\bar s$ a transposition, one of $\chi$, $\chi\cdot\mathrm{sgn}$ is trivial on $s$; call it $\chi'$, so that $\chi'(c)=-1$ since $\bar c=1$. The fixed field of $\ker\chi'$ is then quadratic, imaginary because $\chi'(c)=-1$, and contained in the fixed field $\Q(\alpha)$ of $\Gamma_\alpha$. This contradicts the hypothesis, so $N_\Gamma=\{\pm1\}^3$.
\end{proof}

\begin{theorem}\label{fin:pair}
Let $Y$ have semisimple Frobenius in every degree and satisfy full Tate on all powers. Take any list $X_i$ as in Lemma~\ref{fin:ind} with
\begin{equation}\label{fin:rank}
 \dim\left(W(Y)+\sum_i W(X_i)\right)
 =\dim W(Y)+\sum_{\text{distinct spectra }i} m_i.
\end{equation}
For each set of indices with equal stable transcendental spectrum choose a spanning tree. Full Tate for all products $Y^a\times\prod_i X_i^{b_i}$ with nonnegative exponents is equivalent to the following test on every tree edge $ij$. Over some extension there exists a rational codimension-two cycle $z_{ij}$ on $X_i\times X_j$, projected by $\pi_{X_i}\otimes\pi_{X_j}$, with
\[
                               \deg(z_{ij}^2)\ne0 .
\]
With distinct spectra all these conclusions, including the crystalline assertion of Lemma~\ref{fin:transfer}, hold without any edge tests.
\end{theorem}
\begin{proof}\label{proof:finite6}
\emph{Step 1: necessity on an edge.} Let $X_i,X_j$ have equal stable spectra and work over a common stabilizing extension, extending the coefficient field to split Frobenius in the following calculation. For each eigenvalue $\alpha$ of $F$ on $V_{X_i}$ the number $\alpha^{-1}$ is an eigenvalue on $V_{X_j}$, so
\[
 (V_{X_i}\otimes V_{X_j})^{F=1}\supseteq E_\alpha(V_{X_i})\otimes E_{\alpha^{-1}}(V_{X_j})\ne0 .
\]
As in Step~1 of the proof of Theorem~\ref{fin:one}, the pairing $(z,z')\mapsto\deg(z\cdot z')$ is nondegenerate on this fixed space, and surjectivity gives a rational projected $z_{ij}$ with $\deg(z_{ij}^2)\ne0$.

\emph{Step 2: sufficiency on an edge.} Let $f=(z_{ij})_*:V_{X_i}\to V_{X_j}$ and let $f^\dagger$, induced by ${}^tz_{ij}$, be its adjoint for the cup products. As in Step~3 of the proof of Theorem~\ref{fin:one},
\[
 \operatorname{tr}(f^\dagger f)=\deg(z_{ij}^2)\ne0 ,
\]
so $f^\dagger f$ is a numerically nonzero element of the division algebra $\End(t^2_{\rm num}(X_i))$. By Steps~4 and~5 of that proof it is invertible on $V_{X_i}$ with algebraic inverse. So $f$ is injective, and since equal spectra give $\dim V_{X_i}=\dim V_{X_j}$,
\[
 f:V_{X_i}\xrightarrow{\ \sim\ }V_{X_j},\qquad f^{-1}=(f^\dagger f)^{-1}f^\dagger\ \text{algebraic}.
\]

\emph{Step 3: reduction to representatives.} Composing these isomorphisms along paths of the spanning tree identifies every $V_{X_j}$ of a group with $V_{X_{i_0}}$ of a chosen representative by a realized isomorphism. All other parts of $H^*(X_j)$ are algebraic Tate lines after extension. Hence every K\"unneth summand of $H^*(Y^a\times\prod_jX_j^{b_j})$ is realized-isomorphic to a K\"unneth summand of $H^*(Y^a\times\prod_{i}X_{i}^{b'_i})$ with representatives only, up to algebraic Tate lines.

\emph{Step 4: each representative.} By Lemma~\ref{fin:ind}(1) the classes $[\alpha_1],\ldots,[\alpha_{m_i}]$ are linearly independent, i.e.\ the relation lattice of $X_i$ is zero. By \cite[Theorem 2.3]{Li10}, using Tate for $X_i\times X_i$ \cite[Theorem 1.5]{IIK}, Tate holds on all powers of $X_i$.

\emph{Step 5: splitting of the mixed classes.} By Lemma~\ref{fin:ind}(1), $\dim W(X_i)=m_i$, so \eqref{fin:rank} reads
\[
 \dim\Bigl(W(Y)+\sum_{i}W(X_i)\Bigr)=\dim W(Y)+\sum_i\dim W(X_i),
\]
the sum running over representatives, which says exactly that the sum $W(Y)+\sum_iW(X_i)$ is direct. Extend scalars so that $F$ is diagonal on every letter. A tensor of eigenvectors in a K\"unneth summand has normalized eigenvalue $\beta_Y\prod_i\beta_i$, with $\beta_Y$ coming from the $Y$-slots and $\beta_i$ from the $V_{X_i}$-slots. If it is fixed after some extension, then
\[
 [\beta_Y]+\sum_i[\beta_i]=0\ \ \text{in }\mathcal W,\qquad [\beta_Y]\in W(Y),\ [\beta_i]\in W(X_i)
 \quad\Longrightarrow\quad [\beta_Y]=[\beta_i]=0\ \ \text{for all }i .
\]
The K3 degrees are even and the total degree is even, so the $Y$-part has even degree $2c_Y$ and its eigenvalue is $q^{c_Y}$ times a root of unity. After an extension killing the torsion of the group generated by all normalized roots, each factor is fixed. Hence, writing each even part with its half-degree twist, for every K\"unneth summand $S=S_Y\otimes\bigotimes_iS_i$,
\[
 S^{F=1}=S_Y^{F=1}\otimes\bigotimes_iS_i^{F=1}
\]
over that extension, first after scalar extension and then over $\Q_\ell$ by faithfully flat descent of the inclusion of subspaces.

\emph{Step 6: conclusion.} The factors $S_Y^{F=1}$ are spanned by cycles by hypothesis, the factors $S_i^{F=1}$ by Step~4, so $S^{F=1}$ is spanned by external products of cycles. Transport back by the realized isomorphisms of Step~3, descend by the trace as in Step~6 of the proof of Theorem~\ref{fin:one}, and apply Lemma~\ref{fin:transfer}, which is legitimate because $F$ is semisimple on every product. With pairwise distinct spectra the trees have no edges.
\end{proof}

\begin{corollary}\label{fin:small}
With the abelian input of Theorem~\ref{fin:one}, take arbitrary products of K3 surfaces with $\rho\ge16$, elliptic curves and abelian surfaces. It suffices to perform the tree tests among the $\rho=16$ factors whose stable normalized root fields have no imaginary quadratic subfield. In particular, when these spectra are distinct, allowing arbitrary repetitions of each surface, full Tate and rational crystalline surjectivity hold in every codimension over every extension.
\end{corollary}
\begin{proof}\label{pf:fin:small}
Form $Y$ by deleting every retained $\rho=16$ position, including all repetitions. For the rank calculation alone choose $X_1,\ldots,X_n$ among the deleted positions, one per distinct spectrum. Keep all positions for the tree tests. Frobenius is semisimple on $Y$, and Corollary~\ref{fin:lifts} with \cite[Theorem 3.1]{Milne} gives full Tate on all powers of $Y$. By Theorem~\ref{fin:pair} it suffices to prove \eqref{fin:rank}. By Lemma~\ref{fin:ind}, $\bigoplus_iW(X_i)$ is a direct sum of absolutely irreducible modules of dimension $3$. Hence \eqref{fin:rank} holds as soon as
\[
 W(Y)\ \text{has no irreducible constituent of dimension }3,
\]
for then $W(Y)\cap\bigoplus_iW(X_i)=0$ by the isotypic decomposition. Since $W(Y)$ is the sum of the spans $W(Y_k)$ of the factors $Y_k$ of $Y$, it is a quotient of $\bigoplus_kW(Y_k)$, and its constituents occur among theirs.
\begin{itemize}
\item Elliptic curves and abelian surfaces: $H^*=\bigwedge^\bullet H^1$, so $W(Y_k)$ is spanned by the classes from $H^1$, which has $1$ or $2$ reciprocal pairs; the constituents have dimension at most $2$.
\item K3 surfaces with $\rho\ge18$: $\dim V\le4$, so there are at most $2$ pairs.
\item $\rho=16$ with root polynomial of degree $2$: there is at most one distinct pair.
\item $\rho=16$, degree $6$, with an imaginary quadratic field $K\subseteq\Q(\alpha)$. For a root $\beta=\sigma(\alpha)$ put
\[
 s(\beta)=\sigma|_K\in\mathrm{Gal}(K/\Q),
\]
which is well defined because the stabilizer of $\alpha$ fixes $K$. Complex conjugation $c$ satisfies $c(\beta)=\beta^{-1}$ and $c|_K\neq1$, so $s(\beta^{-1})=c|_K\,s(\beta)\neq s(\beta)$: each pair contains exactly one root $\beta_j$ with $s(\beta_j)=1$. For $g\in G$, $s(g\beta)=g|_K\,s(\beta)$, so
\[
 g\beta_j=\beta_{\bar g(j)}\ \ \text{if }g|_K=1,\qquad g\beta_j=\beta_{\bar g(j)}^{-1}\ \ \text{if }g|_K\neq1 .
\]
On the formal module with basis $e_j\leftrightarrow\beta_j$, which surjects onto the root span, this says $\mathbb D\cong\mathrm{Perm}_3\otimes\chi_K$, with $\chi_K$ the quadratic character of $K$. Since $\mathrm{Perm}_3=\mathbf 1\oplus\mathrm{St}_2$,
\[
 \mathbb D\cong\chi_K\ \oplus\ (\mathrm{St}_2\otimes\chi_K),
\]
a line and a plane.
\end{itemize}
No factor contributes a constituent of dimension $3$, so \eqref{fin:rank} holds. For repeated copies of one surface the edge cycle is the projector $\pi_X$ on $X\times X$ itself. It is symmetric, ${}^t\pi_X=\pi_X$, and acts as the identity on $V_X$ and as zero elsewhere, so the Lefschetz formula gives
\[
 \deg(\pi_X\cdot\pi_X)=\deg(\pi_X\cdot{}^t\pi_X)=\sum_i(-1)^i\operatorname{tr}(\pi_X\circ\pi_X\mid H^i)=\dim V_X\neq0 .
\]
\end{proof}

The rank test also allows higher-dimensional abelian auxiliaries. For example, the normalized roots of any number of abelian factors with abelian splitting fields have only one-dimensional constituents over $\overline{\mathbb Q}$. These cannot meet the absolutely irreducible modules in Lemma~\ref{fin:ind}. When \eqref{fin:rank} fails, Theorem~\ref{fin:one} gives a sufficient test with extra factors. Its necessity there concerns the assertion with arbitrary abelian auxiliaries. The tree equivalence concerns the specified list.

\begin{corollary}\label{fin:extra}
The same tree criterion as in Corollary~\ref{fin:small} allows any number of additional abelian factors satisfying the following condition, imposed separately on each Galois orbit of nontorsion normalized roots on $H^1$ after stabilization. It suffices that at least one of the following hold for each orbit.
\begin{enumerate}
\item Its splitting group has no quotient of the form $(\Z/2)^3\rtimes C_3$ or $(\Z/2)^3\rtimes S_3$, with the natural permutation action. In particular it suffices that its order be prime to at least one of $2,3$, or more generally not divisible by $24$.
\item It consists of at most three reciprocal pairs and the field of a root contains an imaginary quadratic field.
\end{enumerate}
Thus, for example, one may include abelian threefolds with an imaginary quadratic field acting by geometric endomorphisms.
\end{corollary}
\begin{proof}\label{proof:finite7}
\emph{The criterion.} By the proof of Corollary~\ref{fin:small} it suffices that the span of each Galois orbit $O$ of nontorsion normalized roots on $H^1$ of the extra factors has no constituent isomorphic to a retained $W(X_i)$. Let $\Sigma_O$ be the Galois group of the splitting field of $O$; the span of $O$ is a $\Sigma_O$-module. A constituent isomorphic to $W(X_i)$ would carry the image $\Gamma_i$ of $G$ in $\GL(W(X_i))$, which by Lemma~\ref{fin:ind} is one of
\[
 (\Z/2)^3\rtimes C_3\ \ (\text{order }24),\qquad (\Z/2)^3\rtimes S_3\ \ (\text{order }48),
\]
with the natural permutation action. So $\Sigma_O$ would surject onto one of these groups, which is excluded by (1). An order prime to $2$ or to $3$, or more generally not divisible by $24$, excludes both. Under (2) the orientation argument in the proof of Corollary~\ref{fin:small} applies to at most three pairs and gives constituents of dimension at most $2$. The sum of the orbit spans is a quotient of their direct sum, so no linear disjointness is needed.

\emph{The example.} Let $A$ be an abelian threefold and $K$ an imaginary quadratic field acting by geometric endomorphisms. Pass to a field over which the action is defined and the roots are stable, with $q$ a square. Orbits with at most $4$ roots have at most $2$ pairs. Suppose an orbit has $6$ roots. Then the Frobenius endomorphism $\pi$ has $6$ distinct eigenvalues on $H^1(A)$, which has dimension $6$, so its centralizer is
\[
 Z(\pi)=\Q_\ell[\pi],\qquad \dim_{\Q_\ell}Z(\pi)=6 .
\]
By Tate's theorem \cite{TateEnd}, $\End_k(A)\otimes\Q_\ell\cong Z(\pi)$. The six roots form one Galois orbit, so the characteristic polynomial of $\pi$ is irreducible and $\Q(\pi)\subseteq\End_k(A)_\Q$ is a field of degree $6$. Comparing dimensions, $\End_k(A)_\Q=\Q(\pi)$, so $K\subseteq\Q(\pi)$. Since $q$ is a square, $\Q(\pi/\sqrt q)=\Q(\pi)$, and condition (2) holds.
\end{proof}

\subsection{Counting the residual mixed tests}

Here all factors may repeat. Take a list of K3 surfaces $X_i$ and a product $A$ of the desired abelian factors, regarded as one block. Arbitrary products of the original abelian factors are direct summands of powers of $A$ using projections and origins. Assume first that full Tate holds on all powers of each individual block. For the abelian block this follows from \cite[Theorem 3.1]{Milne}. For K3 surfaces it includes \cite[Theorem 1.1]{Li16} and the zero-lattice case in \cite[Theorem 2.3]{Li10}. In general the geometric cycle assertion on a single K3 can first be tested as in \cite[Theorem A and Corollary 11.7]{Li10}. Semisimplicity, trace and Lemma~\ref{fin:transfer} give full Tate from that assertion.

Write $B$ for a block. The letters are the spaces $V_{X_i}$ and $H^1(A)$, and a word is a tensor product of letters, realized as a K\"unneth summand of the cohomology of a product. Choose one normalized root $\alpha_{Bj}$ per reciprocal pair in each letter after common extension, counting distinct roots once, and discarding torsion. Use the integral map
\[
 P_B:\mathbb Z^{m_B}\longrightarrow\mathcal W,\qquad
 e_j\longmapsto [\alpha_{Bj}].
\]
Let $\Lambda$ be the kernel of the sum of the maps on the direct sum of the domains, and $\Lambda_0=\bigoplus_B\ker P_B$. The quotient $\Lambda/\Lambda_0$ embeds in $\bigoplus_B\operatorname{im}P_B$ and is free of rank
\begin{equation}\label{fin:count}
 R=\sum_B\dim W(B)-\dim\sum_B W(B).
\end{equation}
Use lifts $z$ of an integral basis of this quotient. For each $z$ form a word with $|z_{Bj}|$ copies of the root or its reciprocal according to the sign. If the number of abelian letters is odd, append one torsion root from $H^1(A)$ when available.

\begin{theorem}\label{fin:lattice}
Assume that full Tate holds on all powers of each individual block. If the abelian letter has no torsion root, use instead the sublattice of $\Lambda$ with even abelian length and replace $\Lambda_0$ by its intersection with that sublattice. The rank in \eqref{fin:count} is unchanged. In every case the mixed assertion of full Tate in all powers is equivalent to $R$ tests as follows.

On the product for each word, project to its prescribed letters and to the simultaneous Galois orbit of its tuple of roots. With $s$ K3 letters and $2t$ abelian letters, seek a rational projected cycle $w$ of codimension $s+t$ satisfying
\[
 \deg\left(w^2\prod_{j=1}^{2t} L_j^{\dim A-1}\right)\ne0
\]
over some finite extension. The $L_j$ are ample classes on the separate abelian factors. All tests may be taken over a common extension.
\end{theorem}
\begin{proof}\label{proof:finite8}
\emph{Step 1: the rank.} Consider
\[
 \Psi:\Lambda\longrightarrow\bigoplus_B\operatorname{im}P_B,\qquad z\longmapsto\bigl(P_B(z_B)\bigr)_B .
\]
Its kernel is $\Lambda_0$ and its image is $\{(w_B):w_B\in\operatorname{im}P_B,\ \sum_Bw_B=0\}$, because preimages $z_B$ of such $w_B$ assemble to an element of $\Lambda$. As $\mathcal W$ is a $\Q$-vector space, $\operatorname{im}P_B$ is free of rank $\dim W(B)$, and
\[
 \operatorname{rk}(\Lambda/\Lambda_0)=\sum_B\dim W(B)-\dim\sum_BW(B)=R .
\]
For the parity sublattice, $\epsilon(z)=\sum_jz_{Aj}\bmod2$ is a homomorphism $\Lambda\to\Z/2$ with kernel $\Lambda'$, so $[\Lambda:\Lambda']\le2$. With $\Lambda'_0=\Lambda_0\cap\Lambda'$, the group $\Lambda'/\Lambda'_0$ embeds in $\Lambda/\Lambda_0$ with finite index, and the rank is still $R$.

\emph{Step 2: eigenprojectors and orbit pairing.} Pass to a common extension, still denoted by $\F_q$, over which the normalized torsion roots equal $1$, the relations in $\Lambda$ hold exactly, and $\sqrt q\in\Q$. It suffices to kill the torsion of the finitely generated group of all normalized roots and then take an even extension. Use a finite normal number field $L$ containing the normalized roots for the algebraic correspondences and their intersection degrees. Choose $\lambda\mid\ell$ and compute eigenspaces over $L_\lambda$. For a letter $\mathcal L$ from degree $j$ of $Z$ let $\pi_{\mathcal L}$ be its projector and $\Phi_j=q^{-j/2}F_Z$ on untwisted degree $j$, where $F_Z$ acts by geometric Frobenius. For a normalized eigenvalue $\beta$ use the distinct eigenvalues of this letter and put
\[
 e_\beta=\pi_{\mathcal L}\circ\prod_{\beta'\ne\beta}\frac{\Phi_j-\beta'\mathrm{id}}{\beta-\beta'}\circ\pi_{\mathcal L},
\]
a correspondence with coefficients in the splitting field $L$. For a tuple $\tau=(\tau_1,\ldots,\tau_n)$ of eigenvalues on the letters of a word put $e_\tau=\bigotimes_ke_{\tau_k}$ and $E_\tau=\operatorname{im}e_\tau=\bigotimes_kE_{\tau_k}$. For the Galois orbit $O$ of $\tau$ the projector $e_O=\sum_{\tau'\in O}e_{\tau'}$ is rational. For a test word $\prod_k\tau_k=1$ for every $\tau\in O$, so all vectors of $E_O=\operatorname{im}e_O$ are fixed after the twist. Complex conjugation inverts normalized roots, so $\tau^{-1}\in O$, and the pairing
\[
 \beta_O(w,w')=\deg\Bigl(w\cdot w'\cdot\prod_{j=1}^{2t}L_j^{\dim A-1}\Bigr)
\]
pairs $E_\tau$ with $E_{\tau^{-1}}$ only and is therefore perfect on $E_O$.

\emph{Step 3: necessity.} Surjectivity onto $E_O$ and the polarization argument of Step~1 of the proof of Theorem~\ref{fin:one} give a rational projected $w$ with $\beta_O(w,w)\neq0$. Degree check: $s$ K3 letters and $2t$ abelian letters give degree $2s+2t$, codimension $s+t$, and $\dim=2s+2t\dim A=2(s+t)+2t(\dim A-1)$.

\emph{Step 4: sufficiency for one word.} Write $w_\tau=e_\tau w$. Then
\[
 \beta_O(w,w)=\sum_{\tau\in O}\beta_O(w_\tau,w_{\tau^{-1}}),\qquad
 \sigma\bigl(\beta_O(w_\tau,w_{\tau^{-1}})\bigr)=\beta_O(w_{\sigma\tau},w_{\sigma\tau^{-1}})\quad(\sigma\in\mathrm{Gal}(L/\Q)),
\]
because $w$ is rational and $\sigma(e_\tau)=e_{\sigma\tau}$. A sum of Galois conjugates that is nonzero has all summands nonzero, so $w_\tau\neq0$ for every $\tau\in O$. By full Tate on $B\times B$ for each block, the centralizer
\[
 \End_F(\mathcal L\otimes_{\Q_\ell}L_\lambda)=\prod_\beta\End_{L_\lambda}(E_\beta)
\]
on each letter is spanned over $L_\lambda$ by algebraic correspondences. Indeed its untwisted description is the fixed part of $\mathcal L\otimes\mathcal L^\vee$ by Poincar\'e duality and the letter projectors. The algebra $\bigotimes_k\End(E_{\tau_k})$ is the full endomorphism algebra of $E_\tau$. Its translates of $w_\tau$ therefore span $E_\tau$. In particular the entire tuple space and its inverse tuple space are generated by classes of cycles after scalar extension.

\emph{Step 5: all words.} Let a fixed tensor lie in an even-degree word with tuple $\tau$, and let $\mathbf m(\tau)$ be its vector of signed multiplicities. Then $\mathbf m(\tau)\in\Lambda$ (or $\Lambda'$), so
\[
 \mathbf m(\tau)=\sum_k n_k z_k+z_0,\qquad n_k\in\Z,\ z_0\in\Lambda_0 ,
\]
with $z_k$ the chosen lifts. When there is no torsion letter take $z_0\in\Lambda'_0$. Realize each internal K3 relation by the hypothesis on that block. For the internal abelian relation append one torsion letter exactly when its length is odd. In this case the letter exists, has normalized eigenvalue $1$ and is its own inverse. Tate on powers of $A$ supplies the full space of the resulting even word.

Take tensor products of these spaces and $|n_k|$ copies of the appropriate tuple spaces from Step~4, using the inverse tuple for $n_k<0$. After permutation the nontorsion positions differ from the target only by inverse pairs on individual letters. Contraction of a surplus pair is onto the scalar line by perfect duality. For a K3 this uses the intersection pairing on $V_X$. On an abelian factor the pairing before normalization is $H^1\otimes H^1\to\Q_\ell(-1)$ given by cup product with $L^{\dim A-1}$ and trace. The total twist decreases by one when this pair is removed.

To insert a missing pair, use the \emph{whole} space $E_\beta\otimes E_{\beta^{-1}}$ with the appropriate twist. It is spanned by projected cycles by Tate on the square of the block. Equivalently the full endomorphism algebra on the first factor moves the coevaluation tensor through a spanning set. This also works when the eigenspaces have multiplicity greater than one. The two words have even abelian length, so the remaining difference in the numbers of torsion letters is even and is handled by these same operations. This extends the inverse-pair argument of \cite[Theorem 3.2]{Li10} to the mixed words.

Thus one obtains every vector of $E_\tau$. Diagonal pullback realizes the exterior products in abelian cohomology, and the other K3 positions are algebraic after extension. Surjectivity descends from $L_\lambda$ to $\Q_\ell$ by faithful scalar extension. For classes fixed over a smaller finite field use the normalized trace of cycles as in Theorem~\ref{fin:one}, then apply Lemma~\ref{fin:transfer}.
\end{proof}
\section{Mixed products over number fields}\label{sec:mixed}

Write $T$ for the rational transcendental space of a projective K3 surface or a projective hyper-K\"ahler variety, with its intersection or Beauville--Bogomolov form. For a cubic fourfold use the space of its variety of lines, identified by incidence with the transcendental part of middle cohomology up to twist and similarity. Consider the condition
\begin{equation}\label{mix:locus}
        \dim T\leq 5\quad\text{or}\quad
        \dim T=6\ \text{and}\ i_{\mathbb Q}(T)=2 ,
\end{equation}
where $i_{\mathbb Q}$ denotes the Witt index. There is no restriction on the Hodge endomorphism field in \eqref{mix:locus}.

\subsection{The cycle assertion}

We use the following external inputs. For the CM part we use rational Hodge surjectivity on powers of the joint CM abelian variety, including the auxiliary elliptic curves below. This is supplied by \cite[Theorem~1.1]{CM}, as discussed in \cite{Milne}. For the unitary part we use \cite[Theorem~1.5.1 and Corollary~1.6.1]{Mar}. For the whole cohomology of a generalized Kummer deformation we use \cite[Theorem~1.3]{WW}. The statements below are implications from these inputs and the geometric and comparison results specified in the proofs.

\begin{theorem}\label{mix:theorem}
Allow arbitrary finite products and arbitrary repetitions of the following varieties.
\begin{enumerate}
\item Abelian varieties whose simple geometric factors are CM, of dimension at most three, of prime dimension with totally real endomorphism field, or of dimension $g$ with totally real endomorphism field of degree $g$. One may also include curves whose Jacobians have these factors, and all abelian fourfolds of Weil type of discriminant one, in the convention of Section~\ref{sec:unitary}.
\item K3 surfaces, varieties of $\mathrm{K3}^{[n]}$-type, smooth cubic fourfolds and their varieties of lines satisfying \eqref{mix:locus}. Include also the OG10 presentations of \cite[\S4.1(2)]{GoelH} with the same condition on the associated K3 surface.
\item All projective varieties of generalized Kummer deformation type $\mathrm{Kum}^n$, $n\geq2$, and all OG6-resolutions of projective singular OG6-varieties as in \cite[Theorem~5.7]{FF}. In the latter construction one may include the associated smooth double cover $Z_K$ and K3 surface $S_K$ of that theorem.
\item Hilbert schemes of points on abelian surfaces, smooth Fermat hypersurfaces, and the split mirror of the Fermat quintic threefold.
\end{enumerate}
Then rational Hodge surjectivity holds in every codimension. For models over a number field it follows that rational Tate surjectivity holds in every codimension, at every coefficient prime and over every finite extension.

One may further include the quintics $D_t:\sum x_i^5=5t\prod x_i$ and their split mirrors $W_t$ for $t\in\mathbb Q\setminus\{0,1\}$. For Tate use \cite[Theorem~A]{Espejos} at the chosen prime. For Hodge assume that the Hodge group on the sum of $H^3(W_t)$ for the distinct parameters used is the product of the symplectic groups.
\end{theorem}

The rank bound in \cite[Theorem~D]{GoelH} concerns the algebraicity argument there. The change in \eqref{mix:locus} uses the same geometric presentation in rank six together with a larger list of spin representations. For K3 and Kummer products compare \cite{R29,R200,R204}. In particular the real quadratic case below uses the correction in \cite{R204}. The use of the CM theorem allows arbitrarily many simple CM surfaces in a common dihedral closure. This follows by applying that theorem to their \emph{product}.

\subsection{Unitary determinants}\label{sec:unitary}

Let $B$ be a polarized abelian variety with an imaginary quadratic field $E$ acting by rational endomorphisms, stable under Rosati with involution given by conjugation. Suppose that $g=\dim B=p+q$ with signature $(p,q)$, $p\ge q\ge1$. Polarizations correspond to $E$-Hermitian forms $H$ through $\psi=\operatorname{tr}_{E/\Q}(\eta H)$ for a fixed purely imaginary $\eta\in E$. When $p=q$ we call the class of $\det H$ in $\Q^\times/N_{E/\Q}E^\times$ the discriminant of $B$. With this convention the fourfolds of discriminant one and the sixfolds of discriminant $-1$ below are those with $\det H\equiv(-1)^{g/2}$, the class arranged in the proof of Lemma~\ref{mix:unitary}. In this subsection assume that the derived Hodge group is the full special unitary group of the $E$-Hermitian form. For the irreducibility arguments take $g\ge3$. Put
\[
     L_B=\bigwedge\nolimits_E^g H^1(B,\mathbb Q)
              \ \subset\ H^g(B,\mathbb Q).
\]
This is the rational subspace given by the two extreme determinant lines after splitting $E$.

\begin{lemma}\label{mix:unitary}
For $(p,q)=(2,1),(3,1),(3,2)$ the space $L_B$ is the image of an algebraic correspondence from a Tate twist of the cohomology of a power of a CM elliptic curve. For $(2,2)$ with discriminant one, and for $(3,3)$ with discriminant $-1$, it is generated by algebraic classes.
\end{lemma}
\begin{proof}\label{proof:mixed1}
\emph{Step 1: balancing the signature.} Let $d=p-q>0$. Choose a CM elliptic curve $C$ with $E$ acting through the embedding conjugate to the one of multiplicity $p$ on $B$, so that $E$ has signature $(0,1)$ on $H^1(C)$. On $B\times C^d$ the diagonal action of $E$ has signature
\[
 (p,\ q+d)=(p,p),\qquad \dim(B\times C^d)=p+q+d=2p .
\]

\emph{Step 2: the determinant class.} With a fixed purely imaginary $\eta\in E$, polarizations correspond to $E$-Hermitian forms via $\psi=\operatorname{tr}_{E/\Q}(\eta H)$. For the product polarization
\[
 H=H_B\perp H_{C_1}\perp\cdots\perp H_{C_d},\qquad\text{signature }(p,p),\qquad \operatorname{sign}\det H=(-1)^p .
\]
Replacing $H_{C_d}$ by $\lambda H_{C_d}$ with $\lambda\in\Q_{>0}$ multiplies $\det H$ by $\lambda$. With $\lambda=(-1)^p/\det H>0$ we get $\det H=(-1)^p$. Clearing denominators replaces $H$ by $NH$ with $N\in\Z_{>0}$ and $\det H$ by $N^{2p}\det H$, and $N^{2p}=N_{E/\Q}(N^p)$ is a norm. Hence
\[
 \det H\equiv(-1)^p\ \ \text{in }\Q^\times/N_{E/\Q}E^\times ,
\]
which is discriminant one for $2p=4$ and discriminant $-1$ for $2p=6$, in the convention of Section~\ref{sec:unitary}.

\emph{Step 3: the Weil classes.} By the fourfold and sixfold results of \cite{Mar}, the Weil space $\bigwedge^{2p}_EH^1(B\times C^d,\Q)\subseteq H^{2p}(B\times C^d,\Q)$ is spanned by algebraic classes. Over a splitting field of $E$, for each embedding $\sigma:E\hookrightarrow\C$,
\[
 H^1(B\times C^d)_\sigma=H^1(B)_\sigma\oplus\bigoplus_{k=1}^dH^1(C_k)_\sigma,\qquad \dim H^1(B)_\sigma=g,\quad \dim H^1(C_k)_\sigma=1,
\]
so the Weil space is spanned by the two lines
\[
 \det H^1(B)_\sigma\otimes H^1(C_1)_\sigma\otimes\cdots\otimes H^1(C_d)_\sigma\qquad(\sigma\in\{\sigma_0,\bar\sigma_0\}),
\]
both in K\"unneth multidegree $(g,1,\ldots,1)$, which is cut out by polynomials in the multiplication maps \cite{DeningerMurre}.

\emph{Step 4: contraction.} Let $w$ be a nonzero rational Weil class, $w=w_{\sigma_0}+w_{\bar\sigma_0}$. Complex conjugation exchanges the two components, so both are nonzero. Viewed as a correspondence from $C^d$ to $B$, $w$ raises degrees by $g-d=2q$:
\[
 w_*:\ H^d(C^d)(-q)\longrightarrow H^g(B).
\]
The intersection pairing on $H^1(C)$ pairs $H^1(C)_\sigma$ with $H^1(C)_{\bar\sigma}$, so $w_*$ maps $\bigotimes_kH^1(C_k)_{\bar\sigma}$ onto $\det H^1(B)_\sigma$ for both $\sigma$. Hence
\[
 \operatorname{im}(w_*)\otimes\overline\Q=\det H^1(B)_{\sigma_0}\oplus\det H^1(B)_{\bar\sigma_0}=L_B\otimes\overline\Q,
\]
and, $w_*$ being rational, $\operatorname{im}(w_*)=L_B$.

\emph{Step 5: the balanced cases.} For $(2,2)$ and $(3,3)$, $L_B$ is the Weil space of $B$ itself, and \cite{Mar} applies directly.
\end{proof}

\begin{proposition}\label{mix:abelian}
The Hodge conclusion for products in part~1 of Theorem~\ref{mix:theorem} continues to hold on adding the varieties of Lemma~\ref{mix:unitary}. More generally one may use any $g\ge3$ with the same group hypothesis for which $L_B$ is an image of twisted CM abelian cohomology by algebraic correspondences. The same additions apply in the full theorem. For Tate require Mumford--Tate comparison for the added abelian varieties. It follows for all the signatures and discriminants explicitly listed in Lemma~\ref{mix:unitary} from the argument below.
\end{proposition}
\begin{proof}\label{proof:mixed2}
First consider the list of simple factors in part~1 together with the unitary additions; the arbitrary discriminant-one fourfolds are included by the spin argument in the proof of Theorem~\ref{mix:theorem}. Identifying central characters separately on each variety can lose mixed invariants, so we argue with the joint group.

\emph{Step 1: constituents.} By the classification and the real multiplication calculation in \cite[\S\S3 and 6]{VIII}, apart from CM, the constituents of $H^1\otimes\C$ under the derived Hodge Lie algebras are: standard symplectic modules (including planes, with multiplicities); $\mathbf 3$ and $\bar{\mathbf 3}$ for a unitary threefold of signature $(2,1)$, handled by Lemma~\ref{mix:unitary}; and $\mathbf g$, $\bar{\mathbf g}$ of $\mathfrak{sl}_g$ for each added unitary variety. Each constituent has both Hodge types.

\emph{Step 2: Goursat.} Let $\mathfrak g\subseteq\prod_k\mathfrak g_k$ be the joint derived Lie algebra, surjecting onto each simple factor $\mathfrak g_k$. Images of distinct simple ideals of $\mathfrak g$ commute, so each $\mathfrak g_k$ receives exactly one simple ideal of $\mathfrak g$, isomorphically.

\emph{Step 3: intertwiners are Hodge maps.} Let $W,W'$ be constituents on which one simple ideal acts by equivalent representations. Automorphisms of $\mathfrak{sp}_{2n}$ are inner, and outer automorphisms of $\mathfrak{sl}_g$ exchange $\mathbf g$ and $\bar{\mathbf g}$, so the equivalence holds up to this pair. Let $h$ be the infinitesimal Hodge circle. On an absolutely irreducible constituent, by Schur,
\[
 h|_W=h^{\rm der}|_W+c_W\cdot\mathrm{id},\qquad h^{\rm der}\in\mathfrak g,\ c_W\in\C .
\]
The eigenvalues of $h$ on $W$ are $1$ and $-1$, both occurring, so
\[
 \operatorname{Spec}(h^{\rm der}|_W)=\{1-c_W,\,-1-c_W\},\qquad \operatorname{Spec}(h^{\rm der}|_{W'})=\{1-c_{W'},\,-1-c_{W'}\}.
\]
These sets coincide because $W$ and $W'$ are equivalent for $\mathfrak g$. Both elements occur, so $c_W=c_{W'}$, and every $\mathfrak g$-intertwiner $\phi:W\to W'$ satisfies $\phi h=h\phi$. The space of $\mathfrak g$-intertwiners between rational isotypic components is defined over $\Q$; its rational elements commute with $h$, hence are morphisms of Hodge structures of weight one, hence lie in $\Hom(A,A')\otimes\Q$. Pairings between dual copies are Hodge classes on the product and come from polarizations and homomorphisms.

\emph{Step 4: invariants.} By the first fundamental theorems for $\Sp$ and $\SL$ \cite{GoodmanWallach}, the $\mathfrak g$-invariants in a tensor word are generated by pairings between dual positions, the determinant tensors in $\bigwedge^g\mathbf g$ and $\bigwedge^g\bar{\mathbf g}$ for each $\mathfrak{sl}_g$, and arbitrary vectors in CM positions.
Transport the determinants by intertwiners to one representative $B$. The addition map $\mu:B^g\to B$ followed by the projection to multidegree $(1,\ldots,1)$ realizes the antisymmetrization
\[
 \bigwedge\nolimits^g_EH^1(B)\hookrightarrow H^1(B)^{\otimes g}\subseteq H^g(B^g),
\]
and by Lemma~\ref{mix:unitary} the space $L_B$ is the image of twisted CM cohomology under an algebraic correspondence. Using rational bases of the intertwiner spaces and checking after scalar extension, the $\mathfrak g$-fixed part of every word is the image of a finite sum of twisted CM cohomology groups under algebraic correspondences; alternation gives the same on abelian products. The Hodge group acts on this image through its torus quotient. A rational Hodge class in the image lifts to a rational Hodge class in the source, by semisimplicity of polarizable rational Hodge structures, and that class is algebraic by \cite{CM} applied to the combined CM source. Pushing forward gives algebraicity, including all relations between central characters.
\end{proof}

\subsection{Algebraic splittings and the rank-six case}
This subsection proves Theorem~\ref{mix:theorem}. Cycle classes are transported along algebraic splittings into abelian sources, and the rank-six orthogonal case is treated through the four possible Hodge endomorphism fields.

\begin{proof}[Proof of Theorem~\ref{mix:theorem} and the remaining assertion of Proposition~\ref{mix:abelian}]\label{pf:mix:theorem}
We first work over $\C$ and omit the nonzero quintic parameters.

\emph{Step 0: algebraic left inverses.} All splittings below are given by algebraic correspondences. Let $i:H\hookrightarrow H'$ be an injective morphism of polarizable Hodge structures induced by an algebraic correspondence between products of abelian varieties and surfaces. On such products the Lefschetz standard conjecture holds \cite{Lieberman,Kleiman}, so the adjoint $i^\dagger$ for the Hodge--Riemann forms $Q,Q'$ is algebraic. The restriction of $Q'$ to the sub-Hodge structure $i(H)$ is a polarization, hence nondegenerate, so
\[
 i^\dagger i\,x=0\ \Longrightarrow\ Q'(ix,iy)=Q(i^\dagger ix,y)=0\ \ \forall y\ \Longrightarrow\ ix=0 .
\]
Thus $i^\dagger i$ is invertible. If $\chi(T)=T^n+c_{n-1}T^{n-1}+\cdots+c_0$ is its characteristic polynomial, then $c_0\neq0$ and
\[
 (i^\dagger i)^{-1}=-c_0^{-1}\bigl((i^\dagger i)^{n-1}+c_{n-1}(i^\dagger i)^{n-2}+\cdots+c_1\bigr),\qquad r:=(i^\dagger i)^{-1}i^\dagger,\quad r\circ i=\mathrm{id}_H .
\]
The transcendental projector of a K3 surface is $\pi_T=\Delta-\pi_0-\pi_4-\sum_{a,b}(G^{-1})_{ab}D_a\times D_b$, and the degree-one projector of an abelian variety is a polynomial in $[2]^*$.

\emph{Step 1: K3 surfaces in \eqref{mix:locus}.} We show $T(S)\hookrightarrow U^{\oplus3}\perp\langle-b\rangle$ isometrically. In rank at most five this is \cite[\S2.1]{GoelH}. In rank six, $i_\Q(T)=2$ and the signature $(2,4)$ give
\[
 T\cong U^{\oplus2}\perp\langle-a_1,-a_2\rangle,\qquad a_1,a_2\in\Q_{>0}.
\]
With a hyperbolic basis $e,f$ of the third $U$ ($e^2=f^2=0$, $e\cdot f=1$) and a generator $\epsilon$ of $\langle-b\rangle$ ($\epsilon^2=-b$), the map that is the identity on $U^{\oplus2}$ and sends
\[
 t_5\longmapsto e-\tfrac{a_1}{2}f\quad\bigl((e-\tfrac{a_1}2f)^2=-a_1\bigr),\qquad t_6\longmapsto c^{-1}\epsilon,\quad b:=a_2c^2\in\Z_{>0},
\]
preserves the form. By \cite[Theorem~5.11]{FlK} the Kuga--Satake correspondence $\kappa:T(S)(1)\hookrightarrow H^2(\mathrm{KS}(S)^2)(1)$ is algebraic. Step~0 gives an algebraic retraction, so, as in \cite[\S4.2]{GoelH}, $H^*(S)$ is a direct summand of $\bigoplus_k H^*(\mathrm{KS}(S)^{n_k})(m_k)$ by algebraic correspondences.

\emph{Step 2: $\mathrm{K3}^{[n]}$, cubic fourfolds, OG10.} For $n\ge2$, $b_2(\mathrm{K3}^{[n]})=23$ and $\dim T\le6$ give
\[
 \rho\ \ge\ 23-6=17\ >\ 13,
\]
the threshold of \cite[Theorem~3.7 and Corollary~3.9]{PR}. Hence the untwisted moduli presentation, birational correspondence and motivic splitting of \cite[\S2.1]{GoelH} apply and give summands of twists of powers of a K3 surface with the same transcendental form. The incidence correspondence for cubic fourfolds and the OG10 splitting of \cite[Theorem~1.3]{FFZ}, applied to the presenting K3 surface, need no further rank bound.

\emph{Step 3: $\mathrm{Kum}^n$ and OG6.} By \cite[Theorem~1.3 and its proof]{WW}, the homological motive of a generalized Kummer deformation lies in the tensor category generated by the third intermediate Jacobian; for OG6 and its associated varieties use \cite[Theorems~3.4 and~5.7]{FF}. In both cases the abelian source is a Weil fourfold $J$ of discriminant one, with the same simple isogeny factors as the Kuga--Satake variety of the transcendental structure, by the Clifford identifications of \cite{FlK,WW,FF}. For generalized Kummer type and for the singular OG6 model one has $b_2=7$. The OG6 resolution has $b_2=8$ with the extra direction supplied by the exceptional divisor \cite[\S3]{FF}. Thus the transcendental rank is unchanged on resolution. On the model of second Betti number seven, projectivity gives
\[
 \dim T\le b_2-\rho\le7-1=6 .
\]
For a K3 surface of rank six in \eqref{mix:locus}, the even Clifford representation of $U^{\oplus2}\perp\langle a,b\rangle$ is a sum of copies of a Weil fourfold by the converse to the Clifford construction in \cite[proof of Corollary~E]{XI}, independently of the endomorphism field.

\emph{Step 4: the spin representation.} In rank at most five the spin calculation of \cite[\S4.3]{GoelH} shows that the non-toral constituents of $H^1$ of the abelian source are standard symplectic modules of dimension $2$ or $4$, the other isogeny factors being CM. An arbitrary Weil fourfold of discriminant one has the same description through a singular OG6-variety \cite[Theorem~3.4 and Proposition~3.5]{FF}. In rank six let $E=\End_{\rm HS}(T)$. The map $\mathrm{GSpin}(T)\to\mathrm{SO}(T)$ has central kernel $\mathbb G_m$ \cite[\S1.2]{SpinMP}. The spinor norm of the lifted Hodge circle is trivial, since its image is a compact connected subgroup of $\R^\times$. The smallest rational algebraic group containing this lift is therefore contained in $\mathrm{Spin}(T)$. Its projection to $\mathrm{SO}(T)$ equals $\Hg(T)$ by minimality in both directions, and the kernel lies in $\mu_2$. In the Clifford realization above the lifted circle acts on $H^1(J)$ through the spin representation. Its image generates $\Hg(H^1(J))$, again by minimality. The differential of this representation is faithful on $\mathfrak{so}_6$ since this Lie algebra is simple and the representation is nontrivial. Consequently the two differentials identify
\[
 \Lie\Hg(H^1(J))\xrightarrow{\ \sim\ }\Lie\Hg(T),
\]
and over $\C$ the two half-spin modules have dimension $4$ and are dual. By Zarhin \cite{Zar}, $E$ is totally real with $\dim_ET\ge3$, so $[E:\Q]\in\{1,2\}$, or $E$ is CM with $[E:\Q]$ even and dividing $6$, so $[E:\Q]\in\{2,6\}$. The four cases are:
\begin{enumerate}
\item $E=\Q$: $\Lie\Hg(T)=\mathfrak{so}(T)$, of type $D_3=A_3$ with real form $\mathfrak{so}(2,4)\cong\mathfrak{su}(2,2)$. The balanced signature $(2,2)$ of $J$ gives $\Hg(H^1(J))\subseteq\mathrm{SU}(H)$, and
\[
 \dim\mathrm{SO}_6=15=\dim\mathrm{SU}_4,
\]
so the two connected groups agree. Apply the case $(2,2)$ of Lemma~\ref{mix:unitary}.
\item $E$ imaginary quadratic: the derived algebra is $\mathfrak{su}(2,1)$, with complexification $\mathfrak{sl}_3$. In the model $\mathfrak{gl}(V)\subseteq\mathfrak{so}(V\oplus V^\vee)$, $\dim V=3$, the spin action on the exterior algebra differs from the natural action by the scalar $-\tfrac12\operatorname{tr}$ on the Lie algebra. On restriction to $\mathfrak{sl}(V)$ the sum of the two half-spins is
\[
 \bigwedge\nolimits^\bullet V=\mathbf 1\oplus V\oplus\bigwedge\nolimits^2V\oplus\mathbf 1\cong\mathbf 1^{\oplus2}\oplus\mathbf 3\oplus\bar{\mathbf 3},
\]
of dimension $8=\dim H^1(J)$. The derived-invariant subspace (dimension $2$) and its complement (dimension $6$) are rational Hodge summands, giving a CM elliptic curve and an abelian threefold of type $(2,1)$ up to isogeny; keep them together in Proposition~\ref{mix:abelian}.
\item $E$ sextic CM: $\Hg(T)$ is a torus.
\item $E$ real quadratic: $T\otimes_\Q\R=T_1\oplus T_2$ over the two real places, of signatures $(2,1)$ and $(0,3)$, and the real form is $\mathfrak{so}(2,1)\oplus\mathfrak{so}(3)\cong\mathfrak{sl}_2(\R)\oplus\mathfrak{su}(2)$. Under $\mathfrak{so}_3\oplus\mathfrak{so}_3\subseteq\mathfrak{so}_6\cong\mathfrak{sl}_4$ each half-spin restricts to $P\otimes P'$, the tensor product of the two standard planes, because
\[
 \bigwedge\nolimits^2(P\otimes P')=\operatorname{Sym}^2P\otimes\bigwedge\nolimits^2P'\ \oplus\ \bigwedge\nolimits^2P\otimes\operatorname{Sym}^2P'=\mathbf 3\oplus\mathbf 3',
\]
which is the vector representation $\bigwedge^2\mathbf 4$ of $\mathfrak{so}_6$; see also \cite{R204}.
\end{enumerate}

\emph{Step 5: separation in case (4).} Group the fourfolds $J$ by isogeny. If two rational simple ideals of type (4) are identified diagonally in the joint algebra, then $H^1(J)\otimes\C$ and $H^1(J')\otimes\C$ are equivalent modules, since exchanging the two simple factors preserves $P\otimes P'$. The intertwiner space $\mathcal H$ is defined over $\Q$ and $\det$ is a nonzero polynomial on it, so, $\Q$ being infinite, there is an invertible rational intertwiner. It commutes with the connected semisimple groups, hence with the Hodge circle, and is an isogeny. Distinct isogeny classes therefore separate; for each power use \cite[Theorem~1.3]{FlK}. A rational simple ideal of type (4) has the compact real factor $\mathfrak{su}(2)$. Every other ideal of absolute type $A_1$ in the list has only split real factors: $\mathfrak{sl}_2(\R)$ from real multiplication and abelian surfaces, and $\mathfrak{so}(2,1)$, $\mathfrak{so}(2,2)$, $\mathfrak{su}(1,1)$ from the small spin cases. Real forms are invariants of rational isomorphism, so no identification occurs, and the subdirect product argument gives independence, also for the unitary varieties added in Proposition~\ref{mix:abelian}.

\emph{Step 6: curves, Hilbert schemes and Fermat factors.} This completes the Hodge assertion for the abelian sources, including the fourfolds left out of Proposition~\ref{mix:abelian}. For curves use the Jacobian correspondence, for Hilbert schemes of abelian surfaces the splitting of \cite[\S4.2]{GoelH}, and for Fermat hypersurfaces the retractions of \cite{SK,VII,VIII}. Let $\mathcal F_j\subset\PP^{j+1}$ be the Fermat hypersurface of dimension $j$ and degree $e$, and let $\xi^e=-1$. The map
\[
 \phi:\mathcal F_a\times\mathcal F_b\dashrightarrow\mathcal F_{a+b},\qquad
 (x,y)\longmapsto[x_0y_{b+1}:\cdots:x_ay_{b+1}:\xi x_{a+1}y_0:\cdots:\xi x_{a+1}y_b]
\]
lands in $\mathcal F_{a+b}$, because
\[
 \sum_{i\le a}(x_iy_{b+1})^e+\sum_{j\le b}(\xi x_{a+1}y_j)^e=y_{b+1}^e\bigl(-x_{a+1}^e\bigr)-x_{a+1}^e\bigl(-y_{b+1}^e\bigr)=0 .
\]
It is undefined exactly where all coordinates vanish, i.e.\ on $\{x_{a+1}=y_{b+1}=0\}=\mathcal F_{a-1}\times\mathcal F_{b-1}$. Blowing this up resolves $\phi$, which is generically of degree $e$ \cite[Theorem I]{SK}. Then $\frac1e\tilde\phi_*\tilde\phi^*=\mathrm{id}$ on $H^*(\mathcal F_{a+b})$, and the blow-up formula reduces the claim to lower dimensions; points supply Tate classes. On the Fermat curve the diagonal group $\mu_e^3/\mu_e$ acts on $H^1$ through distinct characters, as one sees on the monomial differentials and their conjugates, so the image of its rational group algebra is commutative semisimple of dimension $2g$, and the Jacobian is CM. The split mirror uses the quotient graph of \cite{VII}. Tensoring the retractions proves the Hodge assertion.

\emph{Step 7: arithmetic comparison.} Work on the original motives. The hyper-K\"ahler cases use \cite[Theorem~1.18 and Corollaries~1.16--1.17]{FFZ}, the cubic case uses incidence, the abelian cases in part~1 use the individual comparisons of \cite{VIII}, and the Fermat factors use the CM comparison with the splittings above. After a finite extension, \cite[Theorem~10.3]{Com} combines the abelian Andr\'e motives. For abelian fourfolds with imaginary quadratic multiplication the individual comparison is \cite[proof of Corollary~5.12]{FF}, a nonsimple fourfold being treated through its factors; dimensions three and five are covered by \cite[Remark~10.4]{Com}; further unitary factors of Proposition~\ref{mix:abelian} by \cite{MTab}.

\emph{Step 8: signature $(3,3)$.} Let $B$ have signature $(3,3)$ and $\Hg(B)=\mathrm{SU}(H)$; this follows from the derived group hypothesis and the trivial determinant on the Hodge circle. Over $\overline\Q_\ell$, after passing to connected monodromy $G_\ell$ and defining all endomorphisms,
\[
 H^1(B)\otimes\overline\Q_\ell=W_\sigma\oplus W_{\bar\sigma},\qquad \dim W_\sigma=\dim W_{\bar\sigma}=6,\qquad G_\ell\subseteq\mathrm{MT}(B)=\mathbb G_m\cdot\mathrm{SU}(H).
\]
By Faltings \cite{Faltings}, as in \cite[\S4.4]{GoelH}, $\End_{G_\ell}=\End_{\mathrm{MT}}$, so $W_\sigma,W_{\bar\sigma}$ are irreducible and inequivalent. The connected center acts on them by scalars, which coincide since the two determinants coincide; hence $W_\sigma,W_{\bar\sigma}$ are inequivalent for $\mathfrak g_\ell^{\rm der}$, and dual by the polarization, so $W_\sigma$ is non-self-dual and faithful for $\mathfrak g^{\rm der}_\ell$. By \cite[Table~4.2, Theorem~5.10 and Corollary~5.11]{Pink} it is minuscule on each simple factor, so $\mathfrak g^{\rm der}_\ell$ is $\mathfrak{sl}_6$ acting by $\mathbf 6$ or $\bar{\mathbf 6}$, or $\mathfrak{sl}_2\oplus\mathfrak{sl}_3$ acting by $\mathbf 2\otimes\mathbf 3$, the other minuscule six-dimensional modules being self-dual. Let $\mu$ be a Hodge--Tate cocharacter with weights in $\{0,1\}$, nontrivial on $\mathfrak{sl}_3$. Its weights on $\mathbf 2\otimes\mathbf 3$ are $a_i+b_j$. If both factors acted non-scalarly, with $a_1<a_2$ and $b_1<b_3$, then
\[
 a_1+b_1<a_2+b_1<a_2+b_3
\]
would be three distinct weights. So $\mu$ is scalar on $\mathbf 2$, and each weight has even multiplicity on $W_\sigma$. But the weights on $W_\sigma$ have multiplicities $(3,3)$, by the signature and since polarization pairs $W_\sigma$ with $W_{\bar\sigma}$ with complementary weights and equal determinants. This excludes $\mathbf 2\otimes\mathbf 3$, so $\mathfrak g^{\rm der}_\ell=\mathfrak{sl}_6$, and the cyclotomic multiplier gives $G_\ell=\mathrm{MT}(B)$.

\emph{Step 9: descent of the comparison to geometric summands.} For a geometric summand the same tensor constructions apply to both groups: in the relevant twist, connected invariants are spanned by rational Hodge classes after extension to $\Q_\ell$. Algebraic classes on a variety over $\C$ with a number field model descend in cohomology to $\overline\Q$, by specializing each effective cycle on a connected component of a Hilbert scheme. For a class fixed over $L$, average its expression in cycles over a finite Galois extension $L'/L$ of definition, by pushforward divided by $[L':L]$.

\emph{Step 10: the quintic factors.} By \cite{III,VII,VIII}, for $t\in\Q\setminus\{0,1\}$,
\[
 H^3(D_t)=V_t\oplus H^1(A_t)(-1),\qquad V_t=H^3(W_t),\qquad A_t\sim\prod(\text{abelian surfaces}),
\]
and the other degrees are algebraic. The auxiliary cohomologies were treated above with these surfaces included. The auxiliary Lie algebra acts through tensor constructions on abelian first cohomologies, so on its adjoint representation
\[
 |\text{circle exponent}|\le2\quad(\text{Hodge}),\qquad |\text{Hodge--Tate weight}|\le1\quad(\text{Tate}),
\]
the latter using a generating product of abelian varieties for the auxiliary Andr\'e motives over a finite extension, with the Tate line, on which the adjoint action is trivial, accounted for separately. The circle exponents of $V_t$ are $3,1,-1,-3$, so
\[
 \mathfrak{sp}(V_t)\cong\operatorname{Sym}^2V_t(3)\ \ \text{has circle exponents up to }6\ \text{and Hodge--Tate weights up to }3 .
\]
A simple ideal shared with a mirror factor would make the adjoint representation of $\mathfrak{sp}(V_t)$ a subquotient of the auxiliary adjoint action, by the subdirect product argument (after a finite extension making the monodromy connected), which is impossible. So the joint group contains $\prod_t\Sp(V_t)$ acting trivially on the auxiliaries. By the symplectic first fundamental theorem the invariants are generated by pairings among copies of the same $V_t$, which are algebraic: the diagonal of $W_t\times W_t$ minus its algebraic even K\"unneth components. After the corresponding twists the residual invariant lies on the auxiliary product. This proves both assertions with quintics, under their respective group hypotheses, with the same descent.
\end{proof}

\subsection{The remaining tests for higher orthogonal rank}

The following fixed-product version allows the number of copies of an additional K3 surface to depend on its transcendental rank over the endomorphism field. It uses the orthogonal invariant calculation of \cite[the finite test for one K3 surface]{VIII} and the comparison of simple ideals in \cite{R107}.

\begin{corollary}\label{mix:det}
Adjoin to a product in Theorem~\ref{mix:theorem}, with the optional factors of Proposition~\ref{mix:abelian}, a finite nonempty list of projective K3 positions $S_i$. Assume
\[
 E_i=\operatorname{End}_{\mathrm{HS}}T(S_i)
       \ \text{is totally real},\qquad
 d_i=\dim_{E_i}T(S_i)\ge7 .
\]
Group the positions by isomorphism of rational Hodge structures $T(S_i)$, ignoring the forms. For a group of $m$ positions write $T,E,d$ for the data of a representative $S$. Under the respective inputs of the theorem the rational Hodge assertion, or the rational Tate assertion over all finite extensions at one prime, is equivalent to the following cycle tests on the extra positions.
\begin{enumerate}
\item For every two distinct positions in a group, all Hodge morphisms between their transcendental parts are algebraic correspondences. This includes endomorphisms for two copies of the same surface.
\item Whenever $m\ge d$, one nonzero rational vector of the determinant space
\[
     \bigwedge\nolimits_E^d T \ \subset\ T^{\otimes d}
                         \ \subset\ H^{2d}(S^d,\mathbb Q)
\]
is algebraic on $S^d$. Here the inclusion denotes the rational sum of the alternating lines on the individual embeddings of $E$.
\end{enumerate}
In particular, for arbitrary powers of pairwise nonisomorphic transcendental structures with $E_i=\mathbb Q$, every test is settled as long as each multiplicity is less than $d_i=22-\rho(S_i)$; here $d_i\ge7$ means $\rho(S_i)\le15$. For unrestricted powers there remains just one determinant class per such surface.
\end{corollary}

\begin{proof}\label{proof:mixed3}
\emph{Step 1: types.} For $E_i$ totally real and $d_i\ge7$, Zarhin's theorem gives
\[
 \Hg(T(S_i))=\Res_{E_i/\Q}\mathrm{SO}\bigl(T(S_i)/E_i\bigr),
\]
whose Lie algebra is rationally simple of absolute type $B_s$ ($d_i=2s+1$, $s\ge3$) or $D_s$ ($d_i=2s$, $s\ge4$). The simple ideals of the auxiliary list have types $A$ and $C$ only. The coincidences $A_3=D_3$ and $B_2=C_2$ are excluded by $s\ge4$, $s\ge3$, and $B_3\not\cong C_3$. So no orthogonal ideal is identified with an auxiliary one. For the mirrors, the argument of Step~10 of the proof of Theorem~\ref{mix:theorem} applies with weight-two generators: on the adjoint of the K3 Hodge algebra the circle exponents are at most $4$ and the Hodge--Tate weights at most $2$, below $6$ and $3$.

\emph{Step 2: two orthogonal ideals.} Over $\R$, exactly one simple factor of $\Res_{E_i/\Q}\mathrm{SO}$ is noncompact, namely $\mathrm{SO}(2,d_i-2)$, and the Hodge circle projects nontrivially only to it. An identification of two rational simple orthogonal ideals in the joint algebra matches these active factors. An automorphism of $B_s$ or $D_s$ ($s\ge5$) preserves the vector representation; in type $D_4$ triality could move it to a half-spin. With $h=2\epsilon_1^*$ on a maximal torus, the exponents are
\[
 \text{vector: }2,0,\ldots,0,-2,\qquad \text{half-spins: }\tfrac12(\pm2)\in\{1,-1\},
\]
the half-spin weights being $\frac12(\pm\epsilon_1\pm\cdots\pm\epsilon_4)$. So on the active factor the vector representation is preserved. A common constituent then gives a nonzero intertwiner after scalar extension; the rational intertwiner space commutes with scalar extension, and semisimplicity of the joint orthogonal group makes a rational intertwiner a Hodge map, an isomorphism by simplicity of $T(S_i)$. Hence distinct groups of positions separate.

\emph{Step 3: necessity.} Hodge morphisms $T_i\to T_j$ are Hodge classes on $S_i\times S_j$, cut out by the algebraic projectors $\pi_{T_i}\otimes\pi_{T_j}$; restricting to two positions gives test (1). If $m\ge2$ and $\phi:T\to T'$ is an algebraic isomorphism between two positions of a group, then $e=\phi^{-1}\circ(\phi\circ e)$ is algebraic for every $e\in E$. If $m\ge d$, transporting $d$ positions to $S^d$ by these isomorphisms gives test (2), because $\mathrm{SO}$ acts trivially on
\[
 \bigwedge\nolimits^d_ET=\bigoplus_\sigma\det T_\sigma\ \subseteq\ T^{\otimes d}\subseteq H^{2d}(S^d,\Q).
\]

\emph{Step 4: sufficiency.} Over a splitting field $T\otimes\overline\Q=\bigoplus_\sigma T_\sigma$ and $\Hg=\prod_\sigma\mathrm{SO}(T_\sigma)$. By the first fundamental theorem for special orthogonal groups \cite{GoodmanWallach}, the invariants in $T_\sigma^{\otimes n}$ are generated by the contractions $T_\sigma\otimes T_\sigma\to\overline\Q$ and, for $n\ge d$, by the volume forms $\det T_\sigma$. The contractions come from the intersection form composed with the projections to $T_\sigma$, which are polynomials in the algebraic action of $E$. A nonzero rational algebraic vector $\omega\in\bigwedge^d_ET$ generates
\[
 E\cdot\omega=\bigwedge\nolimits^d_ET,\qquad e\cdot(t_1\wedge\cdots\wedge t_d)=(et_1)\wedge t_2\wedge\cdots\wedge t_d,
\]
by the algebraic action of $E$ in the first position, and so supplies every $\det T_\sigma$. For $G_1\times G_2$ acting on $V_1\otimes V_2$ one has $(V_1\otimes V_2)^{G_1\times G_2}=V_1^{G_1}\otimes V_2^{G_2}$; with Step~1 the Hodge classes are therefore products of auxiliary Hodge classes, algebraic by Theorem~\ref{mix:theorem}, and orthogonal invariants, algebraic as above. Descend and use the algebraic summands of the other degrees. A single position uses only algebraic summands.

\emph{Step 5: Tate.} Apply the joint comparison of Theorem~\ref{mix:theorem} to the product without the nonzero quintic factors, including the new K3 surfaces. For these it follows from the Mumford--Tate conjecture for K3 surfaces \cite{AndreK3}, which reduces to their Kuga--Satake varieties, and from \cite[Theorem~10.3]{Com} applied to the product of these Kuga--Satake varieties with the auxiliary abelian varieties. Then the potential Tate space is the scalar extension of the rational Hodge space, and cycle surjectivity on one is equivalent to cycle surjectivity on the other by faithful scalar extension on the span of Betti cycle classes. Necessity also uses restriction to the extra positions, allowed over a finite extension. Sufficiency uses the pairing argument for the mirrors and descent by trace.
\end{proof}

\begin{corollary}\label{mix:tree}
In each group of $m\ge2$ positions in Corollary~\ref{mix:det}, its first test may be replaced by $m-1$ projected codimension-two cycles. Choose any spanning tree. On each edge ask for one cycle inducing a nonzero map $f:T_i\to T_j$. On just one edge require in addition
\[
                           \Q[f^\dagger f]=E_i
\]
for the adjoint under the intersection forms. This is automatic when $E_i=\Q$. The determinant test is unchanged. The additional condition can be checked by the degree of the minimal polynomial of the composite.
\end{corollary}
\begin{proof}\label{proof:mixed4}
\emph{Sufficiency.} Let $f:T_i\to T_j$ be a nonzero Hodge map induced by an edge cycle. As $T_i,T_j$ are simple, $f$ is an isomorphism. Its adjoint $f^\dagger$ is induced by the transposed cycle, and $f^\dagger f\in\End_{\rm HS}(T_i)=E_i$. If $\chi(T)=T^n+\cdots+c_1T+c_0$ is the characteristic polynomial of $f^\dagger f$, then $c_0\neq0$ and
\[
 f^{-1}=(f^\dagger f)^{-1}f^\dagger,\qquad (f^\dagger f)^{-1}=-c_0^{-1}\bigl((f^\dagger f)^{n-1}+\cdots+c_1\bigr),
\]
so $f^{-1}$ is algebraic. If $\Q[f^\dagger f]=E_i$ on one edge, then all of $E_i$ is algebraic on $T_i$, and by transport along the tree on every position. Since $\Hom_{\rm HS}(T_a,T_b)=\phi\circ E_a$ for any isomorphism $\phi:T_a\to T_b$, all pair morphisms are algebraic.

\emph{Necessity.} Suppose all pair morphisms are algebraic, and let $g$ be an isomorphism on the distinguished edge, $c=g^\dagger g\in E_i^\times$. Since $E_i$ is totally real, its elements are self-adjoint, so for $b\in E_i^\times$
\[
 (gb)^\dagger(gb)=b\,g^\dagger g\,b=c\,b^2 .
\]
For real embeddings $\sigma\ne\tau$ of $E_i$ let
\[
 Z_{\sigma\tau}=\bigl\{y\in E_i\otimes\R:\ \sigma(c)\,y_\sigma^2=\tau(c)\,y_\tau^2\bigr\},
\]
the zero set of a nonzero quadratic polynomial (as $\sigma(c)\neq0$), hence closed with empty interior. By density of $E_i$ in $E_i\otimes\R$ choose $b\in E_i^\times$ outside $\bigcup_{\sigma\ne\tau}Z_{\sigma\tau}$. Then $cb^2$ has $[E_i:\Q]$ distinct conjugates, so $\Q[cb^2]=E_i$. All the chosen maps are realized by hypothesis, and in the arithmetic case one common finite extension of the ground field suffices. The degree of the minimal polynomial of $f^\dagger f$ equals $[E_i:\Q]$ exactly when the additional condition holds.
\end{proof}

For instance, for repeated copies of one surface with totally real $E$ one algebraic endomorphism generating $E$ supplies all the pair tests. The generation condition on an edge may then be arranged by the preceding proof. With scalar endomorphisms the diagonal suffices.
\section{A single projector and the remaining support tests}\label{sec:support}
This section isolates what remains on the Betti side. One projector decides whether the mirror Hodge group is maximal, and for the generalized Hodge conjecture the only remaining test concerns repeated moving parameters.

\subsection{The dyadic input}
For an embedding $k\hookrightarrow\C$ of a number field use Betti--\'etale comparison. Call a rational Hodge tensor potentially fixed at $\ell$ if its realization, with its Tate twist, is fixed by an open subgroup of $G_k$. We will use the following two inputs separately.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The common-multiplier monodromy statement for the distinct nonzero moving mirrors at one prime \cite[Theorem A]{Espejos}.
\item Potential fixedness at that prime of the components of the projector in Proposition~\ref{betti:projector}. At $2$ it suffices to use either \cite[Theorem 1.1(2)]{GoelAbs} or the conditional finite-orbit result of \cite{ZY} under their assumptions (A1)--(A2).
\end{enumerate}
This use of recent comparison results concerns rational Hodge classes. The assertion about the dimension of a period field in \cite{Espejos} has its own hypotheses.

\begin{proposition}\label{betti:projector}
Let $V=\bigoplus_t V_t$, $V_t=H^3(W_t,\Q)$, and let $H=\Hg(V)$ and $S=\prod_t\Sp(V_t)$. Under \textup{(i)}, $H=S$ if and only if one rational $H$-equivariant projector
\[
                P:\End V\longrightarrow\Lie H\subseteq\End V
\]
is potentially fixed. The required components are Hodge classes of codimension six on products of four mirrors, repetitions allowed.
\end{proposition}
\begin{proof}\label{proof:support1}
\emph{Step 1: existence and type.} $H$ is reductive, so $\End V=\Lie H\oplus\mathfrak m$ as $H$-modules, and the projection $P$ onto $\Lie H$ along $\mathfrak m$ is $H$-equivariant. Equivariance under $H=\Hg(V)$ means that $P\in\End(\End V)$ is a Hodge class. The polarizations give $V_t^\vee\cong V_t(3)$, so
\[
 \End(\End V)\cong(V^\vee\otimes V)^\vee\otimes V^\vee\otimes V\cong V^{\otimes4}(6),
\]
and the components of $P$ lie in $V_{t_1}\otimes V_{t_2}\otimes V_{t_3}\otimes V_{t_4}(6)\subseteq H^{12}(W_{t_1}\times\cdots\times W_{t_4})(6)$: Hodge classes of codimension six on products of four mirrors.

\emph{Step 2: if $P$ is potentially fixed then $H=S$.} Each $V_t$ is polarized, so $H\subseteq S=\prod_t\Sp(V_t)$ and $\Lie H\subseteq\mathfrak s=\bigoplus_t\mathfrak{sp}(V_t)$. Let $G_\ell^\circ$ be the identity component of the $\ell$-adic monodromy. If $P$ is fixed by an open subgroup of $G_k$, it is fixed by $G_\ell^\circ$, which contains $S_{\Q_\ell}$ by \textup{(i)}. Then
\[
 \mathrm{Ad}(g)\bigl(\Lie H\otimes\Q_\ell\bigr)=\mathrm{Ad}(g)\bigl(\operatorname{im}P\bigr)=\operatorname{im}P=\Lie H\otimes\Q_\ell\qquad(g\in S),
\]
so $\Lie H\otimes\Q_\ell$ is an ideal of $\mathfrak s\otimes\Q_\ell$. The decomposition of a semisimple Lie algebra into simple ideals is unique, even with isomorphic summands, and its ideals are the sums of some of them; here
\[
 \Lie H\otimes\Q_\ell=\bigoplus_{t\in J}\mathfrak{sp}(V_t\otimes\Q_\ell)\quad\text{for some set }J.
\]
The Hodge circle acts nontrivially on every $V_t$, so the projection of $\Lie H$ to each $\mathfrak{sp}(V_t)$ is nonzero and $J$ contains every $t$. Hence $\Lie H=\mathfrak s$, and $H=S$ since both are connected.

\emph{Step 3: if $H=S$ then $P$ is potentially fixed.} The map
\[
 \End V\longrightarrow\bigoplus_t\End V_t\longrightarrow\bigoplus_t\mathfrak{sp}(V_t),\qquad X\mapsto(X_{tt})_t\mapsto\bigl(\tfrac12(X_{tt}-X_{tt}^*)\bigr)_t,
\]
with $*$ the adjoint for the symplectic forms, is equivariant for the group of similitudes with common multiplier, which contains $G_\ell^\circ$ by \textup{(i)}. Hence it is fixed by an open subgroup of $G_k$.

\emph{Step 4: sufficiency of \cite[Theorem 1.1(2)]{GoelAbs}.} Extend each $\sigma\in\mathrm{Aut}(\bar k/k)$ to $\C$. By absolute Hodge compatibility, $\sigma(P)$ is again a rational Hodge class of the same type and its $\ell$-adic realization is the Galois translate of that of $P$. So the orbit $G_k\cdot P$ lies in the image of a finite-dimensional $\Q$-vector space and is countable. The stabilizer of $P$ is a closed subgroup of countable index in the profinite group $G_k$; by the Baire category theorem it is open. Intersecting the finitely many stabilizers of the components gives an open subgroup fixing $P$.
\end{proof}

\subsection{Effective realizations in the presence of a CM factor}

We use the following criterion to control supports on products for which the ordinary cycle maps can be evaluated. Let $A$ be a complex abelian variety and $G=\Hg(H^1(A))$. Work over $\overline{\Q}$ with a fixed embedding into $\C$ for computing circle exponents. For a simple ideal of $\Lie G^{\rm der}$ choose a constituent $E$ in $H^1(A)$ on which only that ideal acts nontrivially among the simple ideals. Impose one of these conditions for each ideal.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ideal is symplectic and $E$ is standard, with both circle exponents $1,-1$ of the same multiplicity.
\item The ideal is $\mathfrak{sl}_m$ and $E$ is standard or dual. The multiplicities of $1,-1$ on $E$ differ by at most one.
\end{enumerate}
Require the same conditions for all the conjugates of the chosen constituents. We allow a central character on $E$ and arbitrary relations among the central characters. For a torus the list of ideals is empty.

\begin{theorem}\label{betti:level}
Suppose that the above conditions hold, and that $\HC(A^n\times B)$ holds for every $n\geq 0$ and every CM abelian variety $B$. Then $\GHC$ holds on all powers of $A$ and on all products of these powers with CM abelian varieties. The same conclusion holds on products whose cohomologies are algebraic direct summands of sums of twists of these cohomologies.
\end{theorem}
\begin{proof}\label{proof:support2}
\emph{Step 0: set-up.} Including a CM factor in $A$ changes $G=\Hg(H^1(A))$ only by a central torus, so $L=G^{\rm der}$ is unchanged up to isogeny. Let $U\subseteq H^d(A^n,\Q)$ be an irreducible rational Hodge structure and
\[
 c=\max\{\,c':\ U^{a,b}\neq0\Rightarrow a,b\ge c'\,\}
\]
its largest Hodge coniveau. Choose an absolutely irreducible $G$-constituent $U_0$ of $U\otimes\overline\Q$. The center of $G$ acts on $U_0$ by scalars, so $U_0|_L$ is irreducible, with highest weight $\lambda=\sum_jn_j\omega_j$ in fundamental coordinates (on each simple factor of $L$).

\emph{Step 1: columns with both extreme types.} For each simple ideal choose the constituent $C\subseteq H^1(A)\otimes\overline\Q$ of the hypothesis, with $p_C$ and $q_C$ the multiplicities of the circle exponents $1$ and $-1$.

Symplectic ideal, $\dim C=2n$, $p_C=q_C=n$. The $j$-th fundamental representation is
\[
 V(\omega_j)=\ker\Bigl(\bigwedge\nolimits^jC\xrightarrow{\ \iota_\omega\ }\bigwedge\nolimits^{j-2}C\Bigr),\qquad j\le n,
\]
with $\omega$ the invariant form. The circle acts trivially on $\omega$ (by the determinant condition and $p_C=q_C$), so $\omega(C^{1,0},C^{1,0})=\omega(C^{0,1},C^{0,1})=0$ and $\bigwedge^jC^{1,0}$, $\bigwedge^jC^{0,1}$ lie in $V(\omega_j)$: it contains the types $(j,0)$ and $(0,j)$.

Ideal $\mathfrak{sl}_h$, $C$ standard or dual, $p_C+q_C=h$, $|p_C-q_C|\le1$. Use $V(\omega_j)=\bigwedge^jC$ or $V(\omega_j)=\bigwedge^{h-j}\overline C$, the shorter column, of length $\min(j,h-j)\le\lfloor h/2\rfloor$, where $\overline C$ is the contragredient constituent, present by polarization. Since
\[
 \min(p_C,q_C)=\lfloor h/2\rfloor\ \ge\ \min(j,h-j),
\]
the column contains both types $(j',0)$ and $(0,j')$, $j'=\min(j,h-j)$. These statements concern the derived action; the actual central character of the column is retained.

\emph{Step 2: the module $R_0$.} Let
\[
 \mathcal C=\bigotimes_j V(\omega_j)^{\otimes n_j}\subseteq H^1(A)^{\otimes m}\subseteq H^m(A^m),\qquad m=\text{total column length},
\]
and let $R_0\subseteq\mathcal C$ be its Cartan component, of highest weight $\lambda$. Choose a maximal torus containing the circle and a Weyl chamber in which the derived part of the circle is dominant. Then a highest weight vector of each column has the maximal circle exponent of that column, equal to its length, and the tensor $v_\lambda$ of these vectors, which generates $R_0$, has exponent $m$; the lowest weight vector has exponent $-m$. So
\[
 R_0^{m,0}\neq0,\qquad R_0^{0,m}\neq0 .
\]
Only the chosen ideals act nontrivially on the columns, so $R_0|_L\cong U_0|_L$. The same holds for every Galois conjugate, by the hypothesis on conjugates. Let $R$ be the rational sub-Hodge structure generated by the conjugates of $R_0$; for $m=0$ take $R=\Q$.

\emph{Step 3: the CM factor.} Put
\[
 D=\Hom_L(R,U)\subseteq R^\vee\otimes U .
\]
It is a rational sub-Hodge structure on which $G$ acts through the torus $G/L$, so it is of CM type. The evaluation map $\epsilon:R\otimes D\to U$ is a nonzero morphism of Hodge structures (its image contains $U_0$), hence onto because $U$ is irreducible.

\emph{Step 4: effectivity.} Over $\C$, $D=\bigoplus_\chi D_\chi$ with lines $D_\chi$ of pure type $(a_\chi,b_\chi)$, and each $D_\chi$ consists of $L$-intertwiners. If $\epsilon(R_0'\otimes D_\chi)\ne0$ for a conjugate $R_0'$ of $R_0$, then $\epsilon$ is injective on $R_0'\otimes D_\chi$, since $R_0'$ is $L$-irreducible. By Step~2 this subspace contains the types $(m+a_\chi,b_\chi)$ and $(a_\chi,b_\chi+m)$, which therefore occur in $U$. Hence
\[
 a_\chi\ge c,\qquad b_\chi\ge c\qquad\text{for every line contributing to }D .
\]
So $D(c)$ is effective, of weight $e=d-m-2c\ge0$.

\emph{Step 5: realization.} Apply \cite[Theorem 3]{Abd} to the simple constituents of $D(c)$ and use semisimplicity. Keeping multiplicities, we obtain a surjection $\bigoplus_k H^e(B_k)\twoheadrightarrow D(c)$ for CM abelian varieties $B_k$. In weight zero use one copy of $H^0$ for each rational dimension. Projection to $R$ and evaluation give
\[
 \bigoplus_k \bigl(H^m(A^m)\otimes H^e(B_k)\bigr)
 \twoheadrightarrow R\otimes D(c)\xrightarrow{\ \epsilon\ } U(c)
 \hookrightarrow H^d(A^n)(c).
\]
For every $k$ extend the component of this map by zero on the other K\"unneth summands of $H^{d-2c}(A^m\times B_k)$. By Poincar\'e duality it is a Hodge class on $A^{m+n}\times B_k$, algebraic by the ordinary Hodge hypothesis for this product. The resulting correspondence raises degrees by $2c$, so its image lies in $N^c$ by \eqref{lv:move} with $u=c$. The sum of the images contains $U$. Summing over the irreducible $U$ of Hodge coniveau at least $c$ gives $M^c\subseteq N^c$, and $N^c\subseteq M^c$ always.

\emph{Step 6: summands.} A correspondence of degree $u$ maps $N^c$ into $N^{c+u}$ by \eqref{lv:move} (Appendix~\ref{lv:section}). A split inclusion $H\hookrightarrow\bigoplus_kH_k(u_k)$ with retraction therefore preserves $M^c=N^c$, the shifts cancelling.
\end{proof}

\begin{corollary}\label{betti:families}
Apply the ordinary Hodge results of Section~\ref{sec:mixed} with arbitrary CM auxiliaries. For the support assertion one can mix the symplectic standard factors, the balanced special unitary factors and the signatures $(2,1)$ and $(3,2)$ there, as long as the chosen weight-one sources satisfy the hypotheses of Theorem~\ref{betti:level}. In particular one may mix products of elliptic curves, abelian surfaces, abelian varieties with full real multiplication as in \cite{VIII}, CM abelian varieties, the Fermat factors, and algebraic summands of their powers. This includes the Kummer surfaces of products of elliptic curves, without a disjointness condition on their CM fields. It also includes the geometric presentations in parts 2 and 3 of Theorem~\ref{mix:theorem} when the spin calculation there avoids transcendental rank six with real quadratic endomorphisms.
\end{corollary}
\begin{proof}\label{proof:support3}
We check the hypotheses of Theorem~\ref{betti:level} for each source.
\begin{itemize}
\item Symplectic factors: standard modules with $p_C=q_C$. Diagonal identifications of simple ideals keep an individual constituent for each ideal.
\item Unitary factors: signatures $(2,1)$, $(3,2)$ and balanced ones satisfy $|p_C-q_C|\le1$, up to interchange.
\item Abelian surfaces: the noncommutative factors of the Hodge group act by standard symplectic representations \cite[\S4]{GoelH}. Full real multiplication contributes standard planes \cite{VIII}. CM factors and Fermat factors (by the retractions of \cite[Theorem A]{VII}) are toric.
\item Kummer surfaces of $E_1\times E_2$: blowing up the sixteen points of order two and passing to the quotient by $-1$ gives, by pullback and half pushforward,
\[
 H^2(\mathrm{Km}(E_1\times E_2))=H^2(E_1\times E_2)\oplus\Q(-1)^{16},
\]
a summand of the required form.
\item Geometric presentations of parts 2 and 3 of Theorem~\ref{mix:theorem}: by its proof the abelian sources have only standard symplectic, balanced unitary, $(2,1)$ or toric constituents, except in transcendental rank six with real quadratic endomorphisms. There the module $P\otimes P'$ of Step~4(4) of that proof provides no constituent on which only the compact factor acts, as Theorem~\ref{betti:level} requires.
\end{itemize}
Theorem~\ref{betti:level} now applies.
\end{proof}

\subsection{The moving factors}
For $m_t,n_t\ge0$ put $r_t=m_t+n_t$ and
\[
 X=\prod_t(D_t^{m_t}\times W_t^{n_t})\times Y,\qquad
 K_t=\ker\left(\bigwedge\nolimits^2 V_t\longrightarrow\Q(-3)\right).
\]
The exterior square is that of vector spaces. The exchange of two degree-three positions in cohomology carries the Koszul sign.

\begin{theorem}\label{betti:mirror}
Assume $\Hg(\bigoplus V_t)=\prod\Sp(V_t)$ for the occurring labels. Suppose $Y$ has the algebraic retractions of Theorem~\ref{betti:level}, with the same hypotheses after including the curve parts of the original quintics. Then
\[
       \GHC(X)\quad\Longleftrightarrow\quad
       K_t\subseteq N^1H^6(W_t^2,\Q)
                    \quad\text{for every }t\text{ with }r_t\ge2 .
\]
In particular there is no remaining support test when each moving label occurs at most once.
\end{theorem}
\begin{proof}\label{pf:betti:mirror}
\emph{Step 1: the joint group.} By the graph and curve correspondences of \cite{VII},
\[
 H^3(D_t)=V_t\oplus H^1(A_t)(-1),\qquad H^{2i}(D_t),\ H^{2i}(W_t)\ \text{algebraic}.
\]
The circle exponents on $\mathfrak{sp}(V_t)\cong\operatorname{Sym}^2V_t(3)$ reach $6$, while on $\End$ of a weight-one structure they are at most $2$. By the subdirect product lemma for semisimple Lie algebras no simple ideal is shared, so the joint Hodge group is $\prod_t\Sp(V_t)$ times the Hodge group of the abelian sources. The symplectic group has no torus quotient.

\emph{Step 2: weights.} Each Hodge number of $V_t$ in weight three is one. The circle exponents are $3,1,-1,-3$. The six exterior products have types $(5,1)$, $(4,2)$, $(3,3)$ twice, $(2,4)$ and $(1,5)$. Removing the pairing line $\Q(-3)$ gives
\[
 K_t:\ \text{types }(5,1),(4,2),(3,3),(2,4),(1,5),\quad\text{circle exponents }4,2,0,-2,-4 .
\]
With fundamental weights $\varpi_1,\varpi_2$ of $\Sp_4$, $V_t=V(\varpi_1)$ and $K_t=V(\varpi_2)$. For $a,b\ge0$ the Cartan component $V(a\varpi_1+b\varpi_2)\subseteq V_t^{\otimes a}\otimes K_t^{\otimes b}$ contains the tensor of highest weight vectors, so for a dominant circle
\[
 \max\{\text{circle exponents on }V(a\varpi_1+b\varpi_2)\}=3a+4b .
\]

\emph{Step 3: occurrence in tensor powers.} In $\epsilon$-coordinates $a\varpi_1+b\varpi_2=(a+b,b)$, of size $a+2b$. The constituents of $V_t^{\otimes r}$ have size $r-2u$ with $u\ge0$, and $-1\in\Sp_4$ acts by $(-1)^r$ on $V_t^{\otimes r}$ and by $(-1)^a$ on $V(a\varpi_1+b\varpi_2)$. Hence
\[
 V(a\varpi_1+b\varpi_2)\subseteq V_t^{\otimes r}\quad\Longrightarrow\quad r=a+2b+2u,\ u\ge0 .
\]

\emph{Step 4: the coniveau count.} Realize the constituent as the image of
\[
 V_t^{\otimes a}\otimes K_t^{\otimes b}\otimes\Q(-3)^{\otimes u}\ \subseteq\ H^{3r}(W_t^{\,a+2b+2u})=H^{3r}(W_t^{\,r}),
\]
where each $\Q(-3)$ is the pairing line, the class of the diagonal component of codimension $3$, and each $K_t$ lies in $N^1H^6(W_t^2)$ by hypothesis. External products add coniveau, so this copy lies in $N^{3u+b}$. Its Hodge coniveau is
\[
 \frac{3r-(3a+4b)}{2}=\frac{3a+6b+6u-3a-4b}{2}=b+3u,
\]
so the bound is sharp.

\emph{Step 5: all copies.} By the symplectic first fundamental theorem \cite{LZ}, $\End_{\Sp(V_t)}(V_t^{\otimes r})$ is spanned by Brauer diagrams. Permutations are realized by their graphs with the graded signs. The diagonal minus its even K\"unneth components gives the middle pairing and its dual. On $V_t^{\otimes2}$ the ordinary alternator is induced by $(1+\tau^*)/2$ for the geometric exchange $\tau$, since degree three is odd. Write $b:\bigwedge^2 V_t\to\Q(-3)$ for contraction and $i$ for the invariant coevaluation on this exterior square. Then $bi$ is a nonzero scalar, and $\mathrm{id}-i(bi)^{-1}b$ projects onto $K_t$. These correspondences and the contraction--coevaluation pairs preserve total degree and hence coniveau by \eqref{lv:move} with $u=0$. Semisimplicity gives an equivariant map between any two copies of a fixed simple constituent, extended by zero on a complement. The diagram description realizes this map algebraically.

\emph{Step 6: auxiliaries.} Both extreme exponents $\pm(3a+4b)$ occur in each symplectic constituent, so for a constituent $V(a\varpi_1+b\varpi_2)\otimes U'$ with $U'$ a rational auxiliary structure
\[
 \max(\text{exponent})=(3a+4b)+\max(\text{exponent on }U'),
\]
and the Hodge coniveau is the sum of the two coniveaux. The auxiliary parts have the corresponding supports by Theorem~\ref{betti:level}. External products and the retractions to $X$ give $M^c\subseteq N^c$ on $X$. This proves the implication from right to left.

\emph{Step 7: the converse.} Let $r_t\ge2$. Select two occurrences of $t$, insert units on the other factors (pullback by a projection, of degree zero), and use the graph retractions from $D_t$ to $W_t$ of \cite{VII} on original positions. All types of $K_t$ have both indices at least $1$, so $K_t\subseteq M^1=N^1$ on $X$ by $\GHC(X)$. Restriction to a fibre over points of the unused factors and the retractions are degree-zero correspondences, which preserve coniveau, so $K_t\subseteq N^1H^6(W_t^2,\Q)$.
\end{proof}

The remaining inclusion is a problem about a five-dimensional space on a square. By \cite[Theorems E and F]{VII} the bidegree of a supporting equation on the original square has both entries at least two, with further necessary restrictions. Ordinary algebraicity of the projector onto $K_t$ alone does not give this support.
\section{Pole orders for the potentially abelian part}\label{sec:tor}
Fix a number field $k$, an embedding of the coefficient field in $\C$, and a finite set $S$ containing the bad places, the places over $\ell$ and the infinite places. Write $L^S(s,U)$ using geometric Frobenius. We take a Tate twist before computing an order at $1$, and use positive orders for poles. An algebraic summand means the image of a correspondence over the stated field, idempotent on cohomology. Its cycle space is the projection of the image of the cycle map.

\begin{proposition}\label{tor:pole}
Suppose $U$ is a pure weight-zero geometric representation, unramified off $S$, de Rham at $\ell$, which becomes a sum of characters over a finite extension. Then
\[
 -\operatorname{ord}_{s=1}L^S(s,U)=\dim U^{G_k}.
\]
For a summand of $H^{2j}(X_{\bar k},\Q_\ell(j))$ this gives the cycle formula as soon as the projected Tate map is onto. Both assertions apply over any finite extension, using the corresponding fixed space and cycle map.
\end{proposition}

\begin{proof}\label{proof:toric1}
\emph{Step 1: decomposition into induced pieces.} Let $k'/k$ be finite Galois with $U|_{G_{k'}}=\bigoplus_\chi U_\chi$, the $U_\chi$ being the character spaces. $G_k$ permutes them; each orbit spans
\[
 \mathrm{Ind}_{G_\chi}^{G_k}U_\chi,\qquad G_\chi=\mathrm{Stab}_{G_k}(U_\chi)\supseteq G_{k'} .
\]
On $U_\chi$ the group $G_{k'}$ acts by the scalar $\chi$, so the image $P$ of $G_\chi$ in $\mathrm{PGL}(U_\chi)$ is finite. These representations are semisimple, by averaging a projection onto a stable subspace over the finite quotient.

\emph{Step 2: Brauer induction.} By Brauer's theorem \cite[\S10.5]{SerreLin},
\[
 1_P=\sum_in_i\,\mathrm{Ind}_{P_i}^P\psi_i,\qquad n_i\in\Z,\ P_i\ \text{elementary},\ \dim\psi_i=1 .
\]
With $\tilde P_i$ the preimage of $P_i$ in $G_\chi$, the projection formula gives
\[
 U_\chi=U_\chi\otimes1_P=\sum_in_i\,\mathrm{Ind}_{\tilde P_i}^{G_\chi}\bigl(U_\chi|_{\tilde P_i}\otimes\psi_i\bigr).
\]
The image of $\tilde P_i$ in $\mathrm{PGL}_d$, $d=\dim U_\chi$, is nilpotent. Its full preimage in $\SL_d$ is a central extension by $\mu_d$ of a nilpotent group, hence nilpotent, and irreducible representations of finite nilpotent groups are monomial \cite{Isaacs}. In an induced basis the inducing subgroup contains the scalars, which fix every coordinate line; the original action differs from these matrices by scalars and so permutes the same lines. Taking the actual character on one line and inducing from its stabilizer gives
\[
 U\ =\ \sum_kn'_k\,\mathrm{Ind}_{G_{K_k}}^{G_k}\theta_k\qquad(n'_k\in\Z,\ \theta_k\ \text{one-dimensional}),
\]
as virtual representations, without choosing roots of determinants; a finite character from Brauer induction only twists the lines.

\emph{Step 3: Hecke characters.} Each $\theta_k$ is a subquotient of a restriction of $U$ twisted by a finite character, hence de Rham at $\ell$; it is locally algebraic and so comes from an algebraic Hecke character of $K_k$ \cite[Chapter~III]{Serre}. By purity of weight zero it is unitary.

\emph{Step 4: orders at $s=1$.} Incomplete $L$-functions are inductive, $L^S(s,\mathrm{Ind}_{G_K}^{G_k}\theta)=L^{S_K}(s,\theta)$, with $S_K$ the places above $S$. By Hecke and Tate \cite{Hecke},
\[
 -\operatorname{ord}_{s=1}L^{S_K}(s,\theta)=\begin{cases}1&\theta=1,\\0&\theta\neq1\ \text{unitary},\end{cases}
\]
and removed good Euler factors are units at $s=1$ by purity. Hence, by Frobenius reciprocity,
\[
 -\operatorname{ord}_{s=1}L^S(s,U)=\sum_kn'_k\,\langle1,\theta_k\rangle_{G_{K_k}}=\sum_kn'_k\,\langle1,\mathrm{Ind}\,\theta_k\rangle_{G_k}=\dim U^{G_k}.
\]

\emph{Step 5: cycles.} If $U$ is an algebraic summand of $H^{2j}(X_{\bar k},\Q_\ell(j))$ and the projected cycle map onto $U^{G_k}$ is surjective, the cycle rank equals $\dim U^{G_k}$. For cycles defined over a finite extension, average by corestriction divided by the degree to descend fixed classes.
\end{proof}

\begin{corollary}\label{tor:CM}
Assume the CM Hodge theorem \cite{CM}. Let the cohomology of each factor, after some finite extension, be an algebraic direct summand of a finite sum of Tate twists of cohomologies of CM abelian varieties. The strong Tate formula holds for every power of their product over every finite extension of $k$.
\end{corollary}
\begin{proof}\label{proof:toric2}
Use one common finite extension for all the data of a given product. For a CM abelian variety $B$, the Mumford--Tate conjecture holds \cite{Pohlmann68,Pohlmann}: the identity component of the $\ell$-adic monodromy is the Mumford--Tate torus $T_B$. Hence for every power,
\[
 \bigcup_{[k':k]<\infty}H^{2c}(B^n_{\bar k},\Q_\ell(c))^{G_{k'}}=H^{2c}(B^n_\C,\Q(c))^{T_B}\otimes\Q_\ell=\bigl(\text{rational Hodge classes}\bigr)\otimes\Q_\ell ,
\]
and these are spanned by algebraic cycles by \cite{CM}. Complex cycle classes on varieties over $\bar k$ descend as classes to $\bar k$ by spreading out and specializing at a $\bar k$-point of a connected parameter space. Apply the retractions, descend by trace and use Proposition~\ref{tor:pole}. This includes products containing the Fermat fibres $D_0,W_0$, by the curve construction of \cite[proof of Theorem A]{VII}, and all their algebraic summands.
\end{proof}

\subsection{An unrestricted number of mirror factors}
Write $M=\prod_t W_t^{a_t}$ with distinct $t\in\Q\setminus\{0,1\}$ and put $d=\dim M$. Use the split models and the joint monodromy theorem \cite[Theorem A]{Espejos}. Write $P^i(M)$ for the rational space spanned by the invariant cycle classes in degree $2i$ given by the cycle bases of \cite{II}, before twisting. Let $p_i$ be its dimension. For a smooth projective $Y/k$ write $\mathrm{cl}^j_{Y,k}$ for the cycle class map from codimension-$j$ cycles on $Y$ defined over $k$ to $H^{2j}(Y_{\bar k},\Q_\ell(j))^{G_k}$, and $\mathrm{cl}^j_{e_M,k}$ for its composite with $e_M$ on $M\times Y$. The same notation in the different realizations is justified by the cycle bases in \cite{II}.

\begin{proposition}\label{tor:project}
There is an algebraic projector $e_M$ over $\Q$ onto the invariants of the product of symplectic groups in $H^*(M)$. For every smooth projective $Y/k$,
\begin{align*}
 L^S(s,e_M H^{2j}(M\times Y)(j))
   &=\prod_i L^S(s,H^{2j-2i}(Y)(j-i))^{p_i},\\
 \dim\operatorname{im}(\mathrm{cl}_{e_M,k}^j)
   &=\sum_i p_i\,\dim\operatorname{im}(\mathrm{cl}_{Y,k}^{j-i}).
\end{align*}
Use the identity on the auxiliary and omit out-of-range indices. Strong Tate for $Y$ therefore gives strong Tate for this summand for every $M$. If the joint derived monodromy has the entire product of mirror groups acting trivially on $Y$, the summand contains every Tate class of the product.
\end{proposition}
\begin{proof}\label{proof:toric3}
\emph{Step 1: invariants.} The odd-degree part of $H^*(M)$ has no $S$-invariants, $S=\prod_t\Sp(V_t)$: an odd K\"unneth summand contains an odd number of factors $V_t$ for some $t$, on which $-1\in\Sp(V_t)$ acts by $-1$. In degree $2i$ the invariants are spanned by the classes of $P^i(M)$, defined over $\Q$, on which $G_k$ acts through $\Q_\ell(-i)$ by \cite[Theorem A]{Espejos}.

\emph{Step 2: the projector.} Invariants pair only with invariants, and the total pairing is perfect, so the pairing $P^i(M)\times P^{d-i}(M)\to\Q$ is perfect. Choose bases $(u_{ia})_a$ of $P^i(M)$ and the dual bases $(v_{ia})_a$ of $P^{d-i}(M)$ for the inverse rational intersection matrix, so that $\deg(u_{ia}\cdot v_{ib})=\delta_{ab}$, and put
\[
 e_M=\sum_{i,a}v_{ia}\times u_{ia},\qquad (e_M)_*x=\sum_{i,a}\deg(x\cdot v_{ia})\,u_{ia} .
\]
Then $(e_M)_*u_{jb}=u_{jb}$ and $\ker(e_M)_*$ is the annihilator of the invariants, which is the sum of the nontrivial isotypic components. So $e_M$ is the equivariant projector onto the invariants; it is algebraic and defined over $\Q$.

\emph{Step 3: $L$-functions and cycles.} By K\"unneth and Step~1,
\begin{align*}
 e_MH^{2j}(M\times Y)(j)
 &=\bigoplus_i (P^i(M)\otimes_\Q\Q_\ell)(i)\otimes H^{2j-2i}(Y)(j-i)\\
 &\cong\bigoplus_i H^{2j-2i}(Y)(j-i)^{\oplus p_i}
\end{align*}
as Galois modules, which gives the identity of $L$-functions. For cycles, $y\mapsto\sum_au_{ia}\times y_a$ and $w\mapsto\bigl(\mathrm{pr}_{2*}(w\cdot(v_{ia}\times Y))\bigr)_a$ are mutually inverse on the images of the cycle maps over $k$, which gives the identity of ranks. The last assertion follows by first taking invariants under the subgroup $S$, which acts trivially on $Y$.
\end{proof}

For the original Dwork threefolds the graph and curve projectors of \cite[Propositions on the quotient graph and curve correspondences]{VII} give a direct-sum expansion. In each term one may use the same projector on the mirror letters and place the curve letters in the auxiliary. This requires the pole formula for those auxiliary summands. A pole calculation restricted to $e_M$ leaves the complementary Euler product to be studied, even if it has zero invariant space.
\section{Strong Tate for mixed products over number fields}\label{st:sect}

We compute the order at one in unitary normalization, using sufficiently
incomplete Euler products. Thus in degree $2r$ the representation is
$H^{2r}(r)$ and the unshifted point is $1+r$. Write $\operatorname{pole}_1$
for minus the order of vanishing. We ask for equality of this number with
the dimension of the fixed space and with the rank of rational cycles
modulo homological equivalence. All orders below include zero, meaning
regularity and nonvanishing. Purity makes the choice of additional good
omissions immaterial.

\subsection{The effect of parity}
Call a product of the split mirrors $W_t$ and the original Dwork
threefolds $D_t$ with $t\in\mathbb Q\setminus\{0,1\}$ a product of
moving factors. This terminology allows repeated parameters and both
models at a single parameter. For one factor $X$ put
$b_i(X)=\dim H^{2i}(X)$ for $0\le i\le 3$.
The even groups are sums of Tate lines over the ground field by the
hyperplane theorem and the split boundary calculation of \cite{III}.
The only odd group is $H^3$.

\begin{proposition}\label{st:even}
Let $B$ be smooth projective over a number field with vanishing odd
cohomology. If the strong Tate equalities hold on $B$ in every
codimension, they hold on $X\times B$ in every codimension for one
moving factor $X$. In codimension $r$ the common value is
\[
 \sum_{i=0}^3 b_i(X)\dim H^{2r-2i}(B_{\overline{\mathbb Q}},
                   \mathbb Q_\ell(r-i))^{G_k},
\]
where $k$ is the ground field, embedded in $\overline{\mathbb Q}$.
\end{proposition}
\begin{proof}\label{proof:strong1}
By K\"unneth and the vanishing of the odd cohomology of $B$,
\[
 H^{2r}(X\times B)=\bigoplus_{i=0}^3H^{2i}(X)\otimes H^{2r-2i}(B)\ \oplus\ \underbrace{H^3(X)\otimes H^{2r-3}(B)}_{=0}.
\]
By the hyperplane theorem and \cite{III}, $H^{2i}(X)\cong\Q_\ell(-i)^{\oplus b_i(X)}$ over $k$, spanned by algebraic classes defined over $k$. Hence
\begin{align*}
 H^{2r}(X\times B)(r)&\cong\bigoplus_{i=0}^3H^{2r-2i}(B)(r-i)^{\oplus b_i(X)},\\
 L^S\bigl(s,H^{2r}(X\times B)(r)\bigr)
 &=\prod_{i=0}^3L^S\bigl(s,H^{2r-2i}(B)(r-i)\bigr)^{b_i(X)} .
\end{align*}
Pole orders and dimensions of fixed spaces add over this decomposition. For classes of cycles use an algebraic basis of each even group of $X$ and its rational intersection-dual basis over $k$. Intersecting with a dual class and pushing forward to $B$ extracts the corresponding coefficient as a cycle class over $k$. Exterior products give the converse inclusion. Thus for each of the three quantities $a$ in the strong Tate equalities,
\[
 a_r(X\times B)=\sum_{i=0}^3 b_i(X)\,a_{r-i}(B),
\]
with out-of-range terms set to zero. The three sums agree by hypothesis.
\end{proof}

\subsection{Two regular systems with an auxiliary factor}
In the next two results $F$ is totally real and $k/F$ is a tower of
cyclic extensions of arbitrary signatures, possibly empty. Use a common
coefficient prime, extend scalars to $\overline{\mathbb Q}_\ell$, and
choose an identification with $\mathbb C$ for the Euler products. Allow
a semisimple geometric auxiliary representation $B_{\rm aux}$ of pure weight
which splits into characters on $G_L$, where
\begin{equation}\label{st:split}
 L=kRN,\qquad R/F\text{ finite Galois, totally real or CM},\qquad
 N/k\text{ finite Galois nilpotent}.
\end{equation}
Enlarging $R$ by $\mathbb Q(\sqrt5)$ is harmless.

\begin{lemma}\label{st:twist}
For $U$ take the unit, one regular input of \cite[Theorem 6.1]{Goel3}, that is, a regular compatible system satisfying the conditions of \cite[\S6]{Goel3},
or the tensor of two such inputs, all defined over $F$ and restricted
to $k$. Each nonconstant input has rank greater than one and is
absolutely irreducible on every open subgroup. In a pair require either
different ranks, different endomorphism characters on every open
subgroup, or the same input twice. Here the endomorphism character of an input $\rho$ on an open subgroup $H$ is the character of $\rho\otimes\rho^\vee$ on $H$. Different endomorphism characters exclude $\rho'|_H\cong\rho|_H\otimes\psi$ and $\rho'|_H\cong\rho^\vee|_H\otimes\psi$ for every character $\psi$. If $U\otimes B_{\rm aux}$ has weight $2r$,
then
\[
 \operatorname{pole}_1 L^S_k(s,(U\otimes B_{\rm aux})(r))
       =\dim ((U\otimes B_{\rm aux})(r))^{G_k}.
\]
\end{lemma}
\begin{proof}\label{proof:strong2}
\emph{Step 1: lines in a self pair.} Let $\rho$ be a regular input with multiplier $\mu=\chi_\ell^{-w}$ (\cite[Theorem 6.1]{Goel3}), so $\rho^\vee\cong\rho\otimes\mu^{-1}$, and let $H$ be open. A one-dimensional subrepresentation $\psi\subseteq(\rho\otimes\rho)|_H$ gives a nonzero element of
\[
 \Hom_H(\rho^\vee\otimes\psi,\rho)=\Hom_H(\rho\otimes\mu^{-1}\psi,\rho),
\]
so $\mu^{-1}\psi$ is a self-twist of the absolutely irreducible $\rho|_H$. Taking determinants, $(\mu^{-1}\psi)^{n}=1$ with $n=\operatorname{rk}\rho$, so $\mu^{-1}\psi$ is trivial on an open $H'\subseteq H$, and then $\Hom_{H'}(\rho,\rho)=\overline{\Q}_\ell$ by Schur's lemma. So the only line is the pairing line, with character $\mu$.

\emph{Step 2: no lines in a mixed pair.} If $(\rho\otimes\rho')|_H$ contained a line $\psi$, then $\rho'|_H\cong\rho^\vee|_H\otimes\psi$; hence $\operatorname{rk}\rho=\operatorname{rk}\rho'$ and $\rho'\otimes\rho'^\vee\cong\rho\otimes\rho^\vee$ on $H$, i.e.\ equal endomorphism characters. For a mixed pair the hypotheses exclude this simultaneous occurrence.

\emph{Step 3: no invariants in the remainder.} Set $\mathcal R=0$ for the unit, remove the pairing line for a self pair, and set $\mathcal R=U$ in the other cases. In the self pair the invariant bilinear form and its inverse split off the line, since their composite is a nonzero scalar. By Steps~1 and~2, $\mathcal R$ has no line on any open subgroup. As $B_{\rm aux}|_{G_L}=\bigoplus_\chi\chi$,
\[
 \bigl((\mathcal R\otimes B_{\rm aux})(r)\bigr)^{G_k}\subseteq\bigoplus_\chi\bigl(\mathcal R\otimes\chi(r)\bigr)^{G_L}=0,
\]
since a fixed vector would give a line $\chi^{-1}(-r)\subseteq\mathcal R|_{G_L}$.

\emph{Step 4: the pairing line and the unit.} Tensored with $B_{\rm aux}$ they are potentially sums of characters; Proposition~\ref{tor:pole} gives the pole order.

\emph{Step 5: the field argument.} For the remainder we apply the nonvanishing in \cite{Goel3} with Hecke twists over the field of evaluation. Let $\Delta=\mathrm{Gal}(L/k)$ and write $1_\Delta=\sum_in_i\mathrm{Ind}_{J_i}^\Delta\psi_i$ with $J_i$ elementary and $n_i\in\Z$ \cite[\S10.5]{SerreLin}; then $B_{\rm aux}=\sum_in_i\mathrm{Ind}(B_{\rm aux}|\otimes\psi_i)$. On the preimage of $J=J_i$ decompose into $G_L$-character spaces and pass to the stabilizer of one character; in an irreducible constituent $G_L$ acts by scalars and the image modulo scalars is a quotient of a subgroup of $J$, hence finite nilpotent. Write $P$ for the linear image of the stabilizer on the constituent and $Z$ for the subgroup of scalars in $P$. If $P$ is abelian, irreducibility gives a line. Otherwise the nontrivial finite nilpotent group $P/Z$ has a nontrivial central element. Choose a lift $g\in P$. Then $\langle g,Z\rangle$ is abelian and normal in $P$. The element $g$ is nonscalar and a power is scalar, so it is diagonalizable with at least two eigenvalues. Its eigenspaces are permuted transitively by irreducibility. Inducing from the stabilizer of one eigenspace reduces the dimension. Iteration yields characters of $G_{L^{J_0}}$, $J_0\subseteq J$. They are geometric as subrepresentations of the restricted geometric systems.

Let $\pi=\mathrm{res}_R$ and $R'=R^{\pi(J_0)}$. Restriction gives an injection
\[
 \mathrm{Gal}(L/kR')\hookrightarrow\pi(J_0)\times\mathrm{Gal}(N/k),\qquad \sigma\mapsto(\sigma|_R,\sigma|_N),
\]
injective because $L=kRN$. Both factors are nilpotent, so $\mathrm{Gal}(L/kR')$ is nilpotent, and its subgroup $J_0$ is subnormal with cyclic factors: $L^{J_0}/kR'$ is a cyclic tower. $R'\supseteq F$ is a subfield of a totally real or CM Galois field, so it is totally real or CM, and $[R':R'_+]\le2$ for its maximal totally real subfield $R'_+\supseteq F$. Base change of the cyclic tower $k/F$ makes $kR'/R'$ a cyclic tower. Altogether
\[
 R'_+\subseteq R'\subseteq kR'\subseteq L^{J_0}
\]
is a cyclic tower over a totally real extension of $F$. Apply \cite[Theorem 6.1, with $M=Y$ in (3.1)]{Goel3} there to the restricted systems; the geometric character gives a unitary Hecke twist after normalization, and the nonconstant factors after the removal of Step~1 are units at $1$. In the unitary normalization the removed finite local factors are regular and nonzero at $1$ by the local bounds in the regular input, and the archimedean gamma factors are regular and nonzero there. Thus passage from the completed products to the sufficiently incomplete products preserves the order. Artin induction of Euler products and integrality of the $n_i$ give the claim.
\end{proof}

\subsection{Regular constituents of the moving factors}
Write $V_t=H^3(W_t)$ and
$K_t=\ker(\bigwedge^2 V_t\to\mathbb Q_\ell(-3))$. The following
argument uses the simultaneous monodromy theorem of \cite{Espejos}.
Both $V_t$ and $K_t$ meet the regular system hypotheses by
\cite[\S\S7.1, 7.4]{Goel3}. Their ranks are four and five. The
derived group is $\mathrm{Sp}_4$ on each label, independently on
distinct labels, so they are absolutely irreducible on opens.
For different labels their endomorphism characters differ there since
one derived factor acts nontrivially on one endomorphism space and
trivially on the other.

By \cite[Theorem A]{III} the remaining constituents in $H^3(D_t)$
are copies of $H^1(C_{v,t})(-1)$ with $v=3,4$, over the ground
field itself. Use the models
\[
 C_{v,t}:\quad y^5=x^2(1-x)^v(1-x/t^5)^{5-v}.
\]
We explain the descent to regular systems, since a geometric splitting of a Jacobian would only give the tensor description over an unspecified extension. Put $K_5=\Q(\sqrt5)$ and $T=t^5$. The involution of \cite{V}
\[
 \iota(x,y)=\Bigl(\frac{T}{x},\ -\frac{t^{v+2}(1-x)(1-x/T)}{xy}\Bigr)
\]
is defined over $\Q$ and preserves $C_{v,t}$. Indeed, with $x'=T/x$ and $y^5=x^2(1-x)^v(1-x/T)^{5-v}$,
\[
 y'^5=-\frac{T^{v+2}(1-x)^5(1-x/T)^5}{x^5y^5}=-\frac{T^{2}(1-x)^{5-v}(T-x)^{v}}{x^{7}}
 =x'^2(1-x')^v(1-x'/T)^{5-v},
\]
and $\iota^2=\mathrm{id}$. Its projectors $\frac12(1\pm\iota^*)$ give abelian surfaces $P^+,P^-$ up to isogeny over $\Q$, with $H^1(C_{v,t})=H^1(P^+)\oplus H^1(P^-)$. The curve has branch points $0,1,T,\infty$ with exponents $2,v,5-v$ and $-7\equiv3\pmod5$, so Riemann--Hurwitz gives $2g-2=5\cdot(-2)+4\cdot4$, $g=4$, and $\dim H^1(P^\pm)=4$. Let $d(x,y)=(x,\zeta_5y)$. Then
\[
 \iota d\iota^{-1}=d^{-1},\qquad \iota(d+d^{-1})=(d+d^{-1})\iota,\qquad \iota(d-d^{-1})=-(d-d^{-1})\iota .
\]
Since $C/\langle d\rangle=\PP^1$, $d$ has no invariants on $H^1(C)$, so its eigenvalues are primitive fifth roots of unity and
\[
 (d+d^{-1})^2+(d+d^{-1})-1=0,\qquad (d-d^{-1})^2=d^2+d^{-2}-2\ \ \text{invertible}.
\]
So $d+d^{-1}$ is self-adjoint ($d^\dagger=d^{-1}$), acts on $H^1(P^\pm)$ with eigenvalues $\frac{-1\pm\sqrt5}2$, generates $K_5$, and $d-d^{-1}$ maps $H^1(P^+)$ isomorphically onto $H^1(P^-)$. The element $\zeta\mapsto\zeta^{-1}$ fixes $d+d^{-1}$ and $\zeta\mapsto\zeta^2$ sends it to $d^2+d^{-2}$; so $d+d^{-1}$ is defined over $K_5$, and $\mathrm{Gal}(K_5/\Q)$ exchanges its two eigenspaces on each surface. Hence
\[
 H^1(P^\pm)_{\overline{\Q}_\ell}\cong\mathrm{Ind}_{G_{K_5}}^{G_{\Q}}W^\pm,\qquad \dim_{\overline{\Q}_\ell}W^\pm=2 .
\]
On each plane the polarization is nondegenerate by self-adjointness, giving $\det W^\pm=\overline{\Q}_\ell(-1)$ and labelled Hodge--Tate weights $0,1$. These are regular compatible geometric systems: the good traces of $W^\pm$ are obtained from $\operatorname{tr}(\mathrm{Frob})$ and $\operatorname{tr}(\mathrm{Frob}\circ(d+d^{-1}))$ on $H^1(P^\pm)$ by solving the two idempotent equations, and traces of endomorphisms of an abelian variety on first cohomology are independent of $\ell$ by the degree polynomial. Crystallinity at good places and purity of the local parameters pass to summands of abelian first cohomology. The same holds for symmetric powers with the induced weights and multiplier.

Absolute irreducibility on opens follows from the toric-place argument of \cite{III}. For $t=a/b$ in lowest terms with $b>0$,
\[
 t^5-1=\frac{a^5-b^5}{b^5},\qquad \frac{a^5-b^5}{a-b}=a^4+a^3b+a^2b^2+ab^3+b^4 .
\]
If $5\mid a-b$, lifting the exponent gives $v_5\bigl(\tfrac{a^5-b^5}{a-b}\bigr)=1$; otherwise $a^5-b^5\equiv a-b\not\equiv0\pmod5$ and the valuation is $0$. For $a>0$, $a\ne b$, the quotient is at least $2^4+2^3+2^2+2+1=31$. For $a<0$ it equals $(|a|^5+b^5)/(|a|+b)\ge\max(|a|,b)^4/2\ge8$ unless $|a|=b=1$. So, for $t\neq-1$, the quotient exceeds $5$ and has a prime factor $p\neq5$, with $v_p(t^5-1)>0$; for $t=-1$, $t^5-1=-2$. At such a prime both surfaces have potentially totally toric reduction. For a geometric simple factor $A'$ the endomorphism division algebra acts faithfully on the cocharacter space of its torus after a finite extension, a space of dimension $\dim A'$, so
\[
 [\End^0(A'):\Q]\ \text{divides}\ \dim A' .
\]
Thus a simple surface has $\End^0=K_5$, and a nonsimple one is isogenous to $\mathcal E_0^2$ with $\mathcal E_0$ non-CM, since CM curves have potentially good reduction; two nonisogenous elliptic factors are excluded because $\Q\times\Q\not\supseteq K_5$. Faltings's endomorphism theorem \cite{Faltings} now gives absolute irreducibility of each plane after every finite extension of $K_5$, with connected derived image $\SL_2$.

\begin{proposition}\label{st:regular}
The pole formula of Lemma~\ref{st:twist} applies to every even-weight
product of a coefficient as in \eqref{st:split}, Tate twists and at
most two factors taken from $V_t,K_t,H^1(C_{v,t})$, with arbitrary
labels and repetitions.
\end{proposition}
\begin{proof}\label{proof:strong3}
\emph{Step 1: passing to $kK_5$.} If a plane $W$ of some $P^\pm$ occurs, then $H^1(P^\pm)=\mathrm{Ind}_{K_5}^{\Q}W$ and the projection formula gives
\[
 L^S\bigl(s,\mathrm{Ind}_{kK_5}^{k}W\otimes U'\bigr)=L^{S'}\bigl(s,W\otimes U'|_{G_{kK_5}}\bigr),
\]
with fixed spaces matched by Frobenius reciprocity; if $K_5\subseteq k$ take both planes separately. The other factor also splits over $kK_5$ if it comes from a curve. Now $kK_5/FK_5$ is a cyclic tower and \eqref{st:split} persists by compositum.

\emph{Step 2: the pairs.} Mirror inputs have rank $4$ or $5$ and planes rank $2$, so they have different ranks. For two planes $W,W'$ the only extra case is equality of endomorphism characters on an open subgroup. Then the joint derived Lie algebra is a diagonal $\mathfrak{sl}_2$, since a product $\mathfrak{sl}_2\times\mathfrak{sl}_2$ would distinguish the characters. After conjugation the projective representations $\bar\rho_W,\bar\rho_{W'}$ agree on a normal open subgroup, hence on $G_{FK_5}$, because the projective image is Zariski dense and has trivial centralizer. So
\[
 \rho_{W'}\cong\rho_W\otimes\eta,\qquad \eta^2=\det\rho_{W'}\cdot\det\rho_W^{-1}=1,
\]
as both determinants equal $\Q_\ell(-1)$. Absorb $\eta$ in the coefficient, enlarging $N$ by the quadratic extension cut out by $\eta$; a compositum of two finite Galois extensions of $k$ with nilpotent groups is Galois with nilpotent group. Apply Lemma~\ref{st:twist} and return by induction and Frobenius reciprocity.
\end{proof}

Over $FK_5$ one can take any positive symmetric power of a plane as
one input. Its Hodge--Tate weights are consecutive with multiplicity
one and it is irreducible on opens. Even in matching dimensions the
endomorphism characters for a mirror input and a symmetric power
differ on every open, by the independent simple Lie algebras
$\mathfrak{sp}_4$ and $\mathfrak{sl}_2$. Two symmetric powers of the
same dimension on diagonally linked planes differ by a finite sign,
as above. Thus one mirror input can be paired with an arbitrary
tensor power of one such plane over $FK_5$, by Clebsch--Gordan.

\begin{theorem}\label{st:short}
Let $Z/k$ be smooth projective. Assume its cohomology over a finite
extension is a retract by algebraic correspondences of finite sums
of Tate twists of cohomologies of CM abelian varieties. Assume
\eqref{st:split} on its cohomology, with a common splitting field at
the comparison prime. Write $a$ for the smallest odd degree with
nonzero cohomology of $Z$, using $+\infty$ if there is none. Put
\[
 X=X_1\times\cdots\times X_m\times Z,\qquad d=\dim X,
\]
where the $X_i$ are moving factors. With the CM cycle input \cite{CM},
the strong Tate formula holds in codimension $r$ whenever
\[
 m\le 2,\quad\text{or}\quad
 (m=3,\ a=+\infty),\quad\text{or}\quad
 2\min(r,d-r)<\min(12,9+a).
\]
More precisely it holds on the sum of all K\"unneth terms having
at most two moving middle cohomologies, in every even degree.
\end{theorem}
\begin{proof}\label{pf:st:short}
\emph{Step 1: the range.} A K\"unneth term of $H^{2r}(X)$ with $h$ moving middle positions has degree at least $3h$. If $h$ is odd, the total degree $2r$ forces an odd-degree factor $H^j(Z)$ with $j\ge a$. The Poincar\'e dual term lies in $H^{2d-2r}(X)$, has the same $h$ because $H^3$ is self-dual, and for odd $h$ contains $H^{2\dim Z-j}(Z)$, again of odd degree $\ge a$. Hence
\[
 h\ge4\ \Longrightarrow\ 2r\ge12\ \text{and}\ 2(d-r)\ge12,\qquad
 h=3\ \Longrightarrow\ 2r\ge9+a\ \text{and}\ 2(d-r)\ge9+a .
\]
So every term has $h\le2$ if $2\min(r,d-r)<\min(12,9+a)$, if $m\le2$, or if $m=3$ and $a=+\infty$.

\emph{Step 2: poles of the terms with $h\le2$.} By \cite[Theorem A]{III} a middle position contributes $V_t$ or, on $D_t$, a summand $H^1(C_{v,t})(-1)$ with its multiplicity. Expand the tensor product over these direct sums. Each term has at most two such inputs, Tate twists and a coefficient from $H^*(Z)$ satisfying \eqref{st:split}. Proposition~\ref{st:regular} gives its pole order. The primitive square $K_t$ can occur in decomposing a pair of mirror positions.

\emph{Step 3: cycles.} Pass to a finite extension defining the retractions and the curve splittings. By Step~10 of the proof of Theorem~\ref{mix:theorem}, the connected derived monodromy is
\[
 \prod_t\Sp(V_t)\times\prod(\text{diagonal copies of }\SL_2),
\]
where distinct simple ideals are independent and the CM action is toric. Write $G$ for the connected monodromy group over the extension, $G' = G^{\rm der}$, and $H_C=H^1(C)$. Over splitting coefficients the two-position invariants are
\begin{align*}
 (V_t\otimes V_u)^{G'}&=
 \begin{cases}\langle\omega_t\rangle &t=u,\\ 0&t\ne u,\end{cases}\\
 (V_t\otimes H_C)^{G'}&=0,\\
 (H_C\otimes H_{C'})^{G'}&=\Hom_{G'}(H_C^\vee,H_{C'}).
\end{align*}
The pairing $\omega_t$ after twist by $(3)$ is the diagonal of $W_t\times W_t$ minus its even K\"unneth components, transported to $D_t$ by \cite[Theorem A]{III}. There are no one-position moving invariants.

For the last equality decompose the two curve groups into the planes of Proposition~\ref{st:regular}. Only diagonally linked planes $U,U'$ can contribute. The connected center acts by scalars on each by Schur's lemma. Their squares are the same character, the inverse cyclotomic character by polarization, so the two scalars agree on the connected center. It follows that the center acts trivially on $(U\otimes U')(1)$. Since $G=Z(G)^\circ G'$, all the derived invariants of this twisted tensor are $G$-fixed. By the polarization these are precisely the intertwiners $U\to U'$ for $G$. Reassembling the planes in the first cohomology of the Jacobians gives the scalar extension of the Galois-equivariant Hom space. By Faltings \cite{Faltings} it is spanned by algebraic homomorphisms over the extension.

Consequently the normalized pair spaces used here carry trivial connected monodromy. The remaining invariants come from the CM source and are algebraic by the CM Mumford--Tate theorem and \cite{CM}. All moving K\"unneth projectors are algebraic by the even cycle bases, and those of $Z$ by \cite{DeningerMurre} transported along the retractions. Apply the projectors, descend the spanning assertion by scalar extension and descend fixed classes by normalized trace. Comparison with Betti cohomology identifies the rational homological rank with the $\Q_\ell$-dimension, since the classes of the cycles in question have rational Betti realizations.
\end{proof}

In particular, take $Z$ to be a point. Every product of at most three
moving factors satisfies the formula in every codimension. Every
product of any length satisfies it for $\min(r,d-r)\le5$. For a pair
the first middle calculation already covers the tensor product of
the two full $204$-dimensional groups of the original quintics.
The same proof allows arbitrary powers of $D_0,W_0$ in $Z$. Indeed
the Fermat retraction in \cite{III} uses the Fermat curve of degree
five. Its first cohomology splits over $\mathbb Q(\mu_5)$ into distinct
one-dimensional character spaces for the diagonal automorphisms,
and the rational scalar orbits give CM factors. The Fermat threefold
also splits there by the Fermat construction in \cite{VII}, and the
mirror is a summand in degree three with split even cohomology.
For these auxiliaries $a\ge3$, so the same range through codimension
five holds at both ends.

For four moving factors alone the first additional term is in
codimension six. For a square of a mirror middle group the decomposition
is
\[
 V_t^{\otimes2}=\mathbb Q_\ell(-3)\oplus K_t\oplus
                        \operatorname{Sym}^2 V_t .
\]
For two such squares the $K_t\otimes K_u$ term is covered as well.
The individual normalized symmetric square has an exterior unit by
\cite[\S7.4]{Goel3}, as do its twists obtained by the same subtraction
with \eqref{st:split}. Its Hodge--Tate weights have repetitions.
The regular-input theorem leaves, for example, the product of two
such symmetric squares to be tested after removal of the invariant
lines. The pole formula in the full degree amounts to regularity and
nonvanishing at one of the product of the remaining normalized factors
after division by their predicted zeta powers. This formulation allows
cancellation among the remaining factors.

\subsection{Small transcendental rank and the CM condition}
The CM theorem also removes a bound in the cycle arguments of \cite{GoelA,GoelH}, since it applies to the whole CM block at once.

\begin{proposition}\label{st:planes}
Use the arithmetic list and all analytic hypotheses of
\cite[Theorem C, \S\S5--7]{GoelH}. With \cite{CM} the pole orders
there equal cycle ranks without the bound on the number of CM
surface classes in a dihedral closure. One may also include arbitrary
CM abelian varieties whose first cohomologies split into characters
over the common field $RP$ of (5.3) there, enlarging $R,P$ within the
allowed hypotheses. The same removal of the dihedral bound holds for
the products in \cite[Theorem C, \S5.1]{GoelA}, retaining that paper's
analytic list.
\end{proposition}
\begin{proof}\label{proof:strong4}
In the two cycle arguments \cite[\S\S4.2--4.4]{GoelH} and \cite[\S5.5]{GoelA}, keep the joint CM factor $B_{\rm CM}$ intact. Its Hodge classes on all powers are algebraic by \cite{CM}. The non-CM derived groups of the abelian sources are products $\prod\Sp$ in standard representations with multiplicities; they have no torus quotient, so for $G=G_{\rm CM}\times G'$ acting on $V_{\rm CM}\otimes V'$,
\[
 (V_{\rm CM}\otimes V')^{G}=V_{\rm CM}^{G_{\rm CM}}\otimes V'^{\,G'},
\]
which separates the CM part. Use the Mumford--Tate comparisons of those sections and \cite[Theorem 10.3]{Com} for the product with CM factors, followed by finite descent; this also applies before descent to the geometric class spaces used for finite twists. The order calculation in each paper is independent of the dihedral bound. The added CM characters enter the factor $\lambda$ of \cite[(5.3)]{GoelH}, and the projection lemma and the individual calculation \cite[(7.1), \S7.4]{GoelH} apply in each degree.
\end{proof}

For clarity, in the case with nontrivial derived group in
Proposition~\ref{st:planes} for \cite{GoelH}, the initial field is
totally real or CM. The transcendental ranks in parts 1, 2 and 4 of
\S4.1 there are at most four. Part 4 supplies the transcendental
summand only. In part 3 the abelian surfaces have geometric Picard
number at least two. The joint bound is two simple factors of type
$A_1$ over algebraically closed coefficients, counting planes up to
projective equivalence on an open subgroup. Exchanged pairs must have
totally real or CM ordering field. Keep the qualification on CM
elliptic squares in \S6.4 and the joint finite tests of \S\S5.1 and
6.5 on divisor, cubic, resolution and torsion actions where indicated.
For example the tests on finite actions suffice if these become abelian
over $RP$, with $R$ Galois totally real or CM and $P$ Galois nilpotent
over the initial field. The same restrictions on the enlarged list
apply to extra first cohomologies in (5.3). Thus for one fixed
$(v,t)$ the entire curve $C_{v,t}$ can be repeated with compatible
factors whenever the common plane count and these tests hold.
Indeed $P^\pm$ are geometrically isogenous, have Picard number at
least two, and their ordering extension in the real multiplication
case lies in the compositum with $\mathbb Q(\sqrt5)$. Their first
cohomologies give the entire $H^1$ of the curve. In particular products
of any length of this one curve satisfy the formula over cyclic
towers of totally real fields.

\subsection{Kummer surfaces with no rank restriction on the abelian input}
For a Kummer surface the transcendental part comes from an abelian surface and the exceptional classes form a permutation module, so the pole calculation reduces to the abelian surfaces.

\begin{corollary}\label{st:kum}
Let $A_i$ be arbitrary abelian surfaces over a totally real field $F$
and take $k/F$ as in Lemma~\ref{st:twist}. For each two-torsion point $x$ of each surface assume $k(x)$ is a cyclic tower over some totally real extension of $F$ contained in $k(x)$. It suffices that all two-torsion be defined over an extension as in \eqref{st:split}.
For
\[
  Y=\prod_{i=1}^m\mathrm{Km}(A_i)_k
\]
where $\mathrm{Km}$ denotes the Kummer surface,
the strong Tate formula holds for $\min(r,2m-r)\le2$. In particular
it holds in every codimension for a pair, allowing equal surfaces
and transcendental rank five. One moving factor can be added to
any such pair in every codimension. For $\min(r,2m-r)\le1$ the field condition on two-torsion is unnecessary.
\end{corollary}
\begin{proof}\label{proof:strong5}
\emph{Step 1: the cohomology.} Let $\beta:\tilde A_i\to A_i$ blow up the sixteen points of $A_i[2]$ and $\tilde A_i\to\mathrm{Km}(A_i)$ be the quotient by $-1$. Since $[-1]^*=(-1)^j$ on $H^j(A_i)$, inversion acts trivially on $H^2(A_i)$ and on the exceptional classes, and pullback with half pushforward give, with rational coefficients,
\[
 H^2(\mathrm{Km}(A_i))=H^2(A_i)\oplus\Q_\ell[A_i[2]](-1),\qquad 6+16=22,
\]
while the other degrees are $0$ or Tate lines.

\emph{Step 2: the range.} $\dim Y=2m$, and a term in codimension $r$ with $\min(r,2m-r)\le2$ has at most two slots of degree $2$. Pure permutation terms are covered by Proposition~\ref{tor:pole}. For a permutation term paired with $H^2(A_i)$, decompose $A_j[2]$ from the other position $j\ne i$ into Galois orbits. For an orbit $O=G_k\cdot x$,
\[
 \Q_\ell[O]\otimes H^2(A_i)(1)=\mathrm{Ind}_{k(x)}^{k}H^2(A_i)(1),\qquad
 L^S\bigl(s,\mathrm{Ind}_{k(x)}^kH^2(A_i)(1)\bigr)=L^{S'}_{k(x)}\bigl(s,H^2(A_i)(1)\bigr).
\]
The single-surface calculation over $k(x)$ follows from \cite[Theorem C]{GoelA}, using the surface and a split product of elliptic curves and retaining the single-surface term of its proof, or from the single-surface case of \cite[\S5.3]{GoelA}; it needs $k(x)$ to be a cyclic tower over a totally real field (Step~3). Fixed spaces match by Frobenius reciprocity. For two degree-two terms use \cite[\S\S5.2--5.4]{GoelA}: the calculation is termwise in the two degrees, on the stable fields the two degrees are paired by Rankin--Selberg, and the signed Brauer descent preserves the indices, which gives the order on $H^2(A_i)\otimes H^2(A_j)$. The cycle lemma of \cite[\S5.5]{GoelA} applies to the pair, where the dihedral bound is automatic, and its single-factor version applies after splitting the permutation term. Project and average. With at most one degree-two slot no mixed permutation term occurs, so the field condition is not needed. Proposition~\ref{st:even} adds one moving factor to a pair.

\emph{Step 3: the field condition.} Let $L=kRN$ be as in \eqref{st:split}, $\Delta=\mathrm{Gal}(L/k)$, $H=\mathrm{Gal}(L/k(x))$, $\pi=\mathrm{res}_R$, $\nu=\mathrm{res}_N$; $(\pi,\nu)$ is injective. Put
\[
 \Theta=\mathrm{Gal}(L/kR^{\pi(H)})=\{\sigma\in\Delta:\pi(\sigma)\in\pi(H)\},\qquad C=H\cap\ker\nu .
\]
Then $\pi(\Theta)=\pi(H)$. $C$ is normal in $H$, so $\pi(C)\trianglelefteq\pi(H)$. For $\theta\in\Theta$ and $c\in C$,
\[
 (\pi,\nu)(\theta c\theta^{-1})=\bigl(\pi(\theta)\pi(c)\pi(\theta)^{-1},\,1\bigr)\in\pi(C)\times\{1\}=(\pi,\nu)(C),
\]
so $\theta c\theta^{-1}\in C$ by injectivity: $C\trianglelefteq\Theta$. The map $\Theta\to\pi(\Theta)/\pi(C)\times\nu(\Theta)$ has kernel $\{\theta:\pi(\theta)\in\pi(C),\ \nu(\theta)=1\}=C$, again by injectivity, so
\[
 \Theta/C\hookrightarrow\bigl(\pi(H)/\pi(C)\bigr)\times\mathrm{Gal}(N/k).
\]
Here $H/C\cong\nu(H)\subseteq\mathrm{Gal}(N/k)$ is nilpotent and $\pi(H)/\pi(C)$ is a quotient of $H/C$, so $\Theta/C$ is nilpotent. Hence $H/C$ is subnormal with cyclic steps in $\Theta/C$, i.e.\ $k(x)/kR^{\pi(H)}$ is a cyclic tower, and $kR^{\pi(H)}$ is a cyclic tower over a totally real extension of $F$ by Step~5 of the proof of Lemma~\ref{st:twist}.
\end{proof}
\section{Pole polynomials and mixed examples}\label{sec:examples}
This section adds elliptic factors, computes explicit pole orders, and gives a finite-field example and an integral refinement.

\subsection{Adding arbitrarily many elliptic factors}
Symmetric powers of the first cohomology of a non-CM elliptic curve are regular inputs, so arbitrary powers of such a curve can be added to one moving factor.

\begin{corollary}\label{example:ell}
Keep $F,k,Z$ and the inputs of Theorem~\ref{st:short}. Let $\mathcal E/F$ be any non-CM elliptic curve. For any one moving threefold $X$, the strong Tate equalities hold in all codimensions of
\[
                         X_k\times \mathcal E_k^s\times Z,\qquad s\ge0 .
\]
With no moving threefold, two non-CM elliptic curves over $F$ are allowed, each to any power. In either assertion one may include factors whose cohomology is a sum of Tate lines with bases given by algebraic cycles over $k$.
\end{corollary}
\begin{proof}\label{proof:examples1}
\emph{Step 1: powers of $U=H^1(\mathcal E)$.} By Clebsch--Gordan, every tensor power of $U$ is a sum of Tate twists of $\operatorname{Sym}^iU$:
\[
 U^{\otimes n}\cong\bigoplus_{0\le i\le n,\ i\equiv n\ (2)}\operatorname{Sym}^iU(-\tfrac{n-i}2)^{\oplus c_{n,i}} .
\]
For $i>0$, $\operatorname{Sym}^iU$ is a regular system: Hodge--Tate weights $0,1,\ldots,i$ with multiplicity one, polarization with multiplier $\chi_\ell^{-i}$, and absolute irreducibility on every open subgroup by the open image theorem for non-CM curves \cite{SerreOpen}. The local purity and infinity conditions of \cite[\S6]{Goel3} follow from those of elliptic cohomology by tensor functoriality.

\emph{Step 2: two curves.} For non-CM curves $\mathcal E,\mathcal E'$ and symmetric powers of the same degree, equal endomorphism characters on an open subgroup would force a diagonal identification of the two derived $\mathfrak{sl}_2$'s, since independent $\SL_2$ factors act differently on the two endomorphism spaces. The projective representations then agree on a normal open subgroup, hence everywhere by density, and
\[
 \rho_{U'}\cong\rho_U\otimes\eta,\qquad \eta^2=1,
\]
by determinants; $\eta$ is absorbed in \eqref{st:split}. Each term is thus a tensor of at most two regular inputs and Lemma~\ref{st:twist} applies.

\emph{Step 3: one moving threefold.} A middle letter is either $V_t$ or an induced plane, up to twists. For $V_t$ (rank $4$) the only symmetric power of equal rank is $\operatorname{Sym}^3U$, and the endomorphism characters differ because the simple Lie algebras $\mathfrak{sp}_4$ and $\mathfrak{sl}_2$ act independently. For a plane, pass to $kK_5$ as in Proposition~\ref{st:regular}; equal ranks force $i=1$ and Step~2 applies. So every term involves at most two regular inputs.

\emph{Step 4: cycles.} The cycle assertion follows from Theorem~\ref{mix:theorem} on the abelian sources, the retraction for $Z$, and the trace; all factors used for $Z$ may be treated together.
\end{proof}

\subsection{Computing numerical pole orders}

For $X_i=D_{t_i}$ or $W_{t_i}$ write $A_i$ for the abelian variety of the curve part in the first case, and the zero variety in the second case. Put
\[
 e_D(x)=1+x+x^2+x^3,\qquad
 e_W(x)=1+101x+101x^2+x^3,\qquad
 h_{ij}=\dim_\Q\Hom_k(A_i,A_j)_\Q .
\]
For the zero variety the Hom space has dimension zero. The $e_i$ refer to the model of $X_i$. Take $d=3m$. Under Theorem~\ref{st:short} with $Z$ a point, the pole order in every codimension $r$ covered there is
\begin{equation}\label{example:formula}
 [x^r]\left(\prod_i e_i(x)+x^3\sum_{i<j}
  \left({\bf1}_{t_i=t_j}+h_{ij}\right)\prod_{v\ne i,j} e_v(x)\right).
\end{equation}
Indeed, with $Z$ a point a contributing term has either no middle position or exactly two, at positions $i<j$. A term with no middle position is $\bigotimes_vH^{2c_v}(X_v)(c_v)$ with $\sum_vc_v=r$, and contributes
\[
 \prod_v\dim H^{2c_v}(X_v)=\prod_v[x^{c_v}]e_v(x),\qquad\text{in total }[x^r]\prod_ve_v(x).
\]
A term with middle positions $i<j$ contributes $\prod_{v\ne i,j}[x^{c_v}]e_v(x)$, with $\sum_{v\ne i,j}c_v=r-3$, times
\[
 \dim\bigl(H^3(X_i)\otimes H^3(X_j)(3)\bigr)^{G_k}
 =\underbrace{\dim(V_{t_i}\otimes V_{t_j}(3))^{G_k}}_{=\mathbf 1_{t_i=t_j}}
 +\underbrace{\dim\bigl(H^1(A_i)\otimes H^1(A_j)(1)\bigr)^{G_k}}_{=h_{ij}}
 +0 ,
\]
where the first term is the mirror pairing (Theorem~\ref{st:short}), the second is $\dim\Hom_k(A_i,A_j)_\Q$ by Faltings's theorem \cite{Faltings} (using $A_i^\vee\sim A_i$), and the mixed mirror--plane terms vanish by independence of the derived groups. Summing gives \eqref{example:formula}. The coefficient extraction also computes rational cycle ranks in this range over any number field using the algebraic argument alone.

For pure mirror products of any length the same polynomial with a sum over \emph{all} pairs calculates the part with at most two middle positions, even outside the range of the full equality. The following are full orders. Different letters stand for different parameters.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Mirror labels & $r=2$ & $r=3$ & $r=4$\\
\midrule
$AA$ & $10\,403$ & $20\,405$ & $10\,403$\\
$AB$ & $10\,403$ & $20\,404$ & $10\,403$\\
$AAA$ & $30\,906$ & $1\,091\,513$ & $3\,122\,415$\\
$AAB$ & $30\,906$ & $1\,091\,511$ & $3\,122\,213$\\
$ABC$ & $30\,906$ & $1\,091\,510$ & $3\,122\,112$\\
\bottomrule
\end{tabular}
\end{center}
For example $D_t\times W_u$ has middle pole order $204+{\bf1}_{t=u}$, and $D_t\times D_u$ has order $4+{\bf1}_{t=u}+h_{12}$. The change from $AA$ to $AB$ in the table records the loss of one diagonal class.

\subsection{A finite field example where no independence test is needed}
Let $X$ be any of the nonneat Picard-number-sixteen surfaces in \cite[Theorem 1.2 and examples]{Li16}. Let $A$ be any abelian variety over the same finite field and let $S_i$ be K3 surfaces of geometric Picard number at least eighteen. Then all powers and all mixtures of
\[
                              X,\quad A,\quad S_i
\]
satisfy \eqref{fin:full} and the crystalline assertion. This follows from Corollary~\ref{fin:lifts} with the abelian input. In particular there is no disjointness condition between the Frobenius field of $A$ and that of $X$. The new mixed invariant spaces can arise from the very same abelian source. This is why replacing that input by separate cycle assertions on each factor would need a further argument.

\subsection{An integral refinement for mirrors}
For $M$ as in Proposition~\ref{tor:project} put $d=\dim M$. Fix a number field $k$ and a prime $\ell$. Write $h_j(Y)$ for the least $s\ge0$ for which $\ell^s$ annihilates the cokernel of the cycle map with $\Z_\ell$ coefficients into fixed classes in $H^{2j}(Y_{\bar k},\Z_\ell(j))$. Use $\infty$ if no such $s$ exists, and zero outside the cohomological range.

\begin{proposition}\label{example:integral}
Assume the integral basis theorem of \cite{II} and the rational separation for $M,Y$, that is, the last assertion of Proposition~\ref{tor:project}. Suppose $\ell^e$ kills the torsion in the geometric cohomology of $Y$. Then
\[
 h_*=\max_{0\le i\le d}h_{j-i}(Y),\qquad
                  h_*\le h_j(M\times Y)\le h_*+e.
\]
In particular there is equality with $h_*$ for torsion-free cohomology. If $Y$ is a K3 surface with index $I$ over $k$, the greatest common divisor of the degrees of its closed points, then for $2\le j\le d+2$ one has $h_j(M\times Y)=v_\ell(I)$.
\end{proposition}
\begin{proof}\label{proof:examples2}
Write $\mathrm{coker}_j(Y)$ for the cokernel of the cycle map into $H^{2j}(Y_{\bar k},\Z_\ell(j))^{G_k}$, so $h_j(Y)$ is the least $s$ with $\ell^s\mathrm{coker}_j(Y)=0$. Here $p_i>0$ for $0\le i\le d$, by the powers of an ample class.

\emph{Lower bound.} By \cite{II}, for each $i$ there are cycles $\alpha_i\in\CH^i(M)$, $\beta_i\in\CH^{d-i}(M)$ over $k$ with $\deg(\alpha_i\cdot\beta_i)=1$. The integral maps
\[
 \iota_i:\ y\longmapsto\alpha_i\times y,\qquad \kappa_i:\ w\longmapsto\mathrm{pr}_{2*}\bigl(w\cdot(\beta_i\times Y)\bigr),\qquad \kappa_i\circ\iota_i=\mathrm{id},
\]
send cycles to cycles and fixed classes to fixed classes. So $\mathrm{coker}_{j-i}(Y)$ is a direct summand of $\mathrm{coker}_j(M\times Y)$, and $h_j(M\times Y)\ge h_{j-i}(Y)$ for all $i$, i.e.\ $h_j(M\times Y)\ge h_*$.

\emph{Upper bound.} $H^*(M_{\bar k},\Z_\ell)$ is torsion free, so integral K\"unneth holds without Tor terms:
\[
 H^{2j}\bigl((M\times Y)_{\bar k},\Z_\ell(j)\bigr)=\bigoplus_iH^{2i}(M_{\bar k},\Z_\ell(i))\otimes H^{2j-2i}(Y_{\bar k},\Z_\ell(j-i))\ \oplus(\text{odd terms}).
\]
Let $P^i_{\Z_\ell}(M)$ be the intersection of $(P^i(M)\otimes_\Q\Q_\ell)(i)$ with $H^{2i}(M_{\bar k},\Z_\ell(i))$. By \cite{II} this saturated lattice has an integral basis $(u_{ia})_a$ of cycle classes over $k$. Extend it to a $\Z_\ell$-basis of the latter group and write a fixed class $\xi$ in coordinates. By rational separation (Proposition~\ref{tor:project}) all coordinates outside the invariant bases and the odd terms are torsion, hence killed by $\ell^e$. The remaining basis vectors are individually fixed, giving
\[
 \ell^e\xi=\sum_{i,a}u_{ia}\otimes y_{ia},\qquad y_{ia}\in H^{2j-2i}(Y_{\bar k},\Z_\ell(j-i))^{G_k},
\]
where fixedness of the coefficients follows from uniqueness of the coefficients in this basis. If $h_*=\infty$ the lower bound already gives equality. Otherwise each $\ell^{h_*}y_{ia}$ is a $\Z_\ell$-linear combination of cycle classes. Hence $\ell^{h_*+e}\xi$ is algebraic and $h_j(M\times Y)\le h_*+e$. No inverse of an intersection matrix modulo $\ell$ is needed.

\emph{The K3 surface.} K3 cohomology is torsion free, so $e=0$. In degree $4$ the degree map has image $I\Z$, so $h_2(Y)=v_\ell(I)$; in degree $0$, $h_0(Y)=0$. In degree $2$, $\NS(Y_{\bar k})\otimes\Z_\ell\to H^2(Y_{\bar k},\Z_\ell(1))$ has torsion-free cokernel, so by the rational divisor theorem the invariant integral classes are $(\NS(Y_{\bar k})\otimes\Z_\ell)^{G_k}$. The Hochschild--Serre spectral sequence gives the exact sequence
\[
 \mathrm{Pic}(Y)\longrightarrow\mathrm{Pic}(Y_{\bar k})^{G_k}\longrightarrow\mathrm{Br}(k)\longrightarrow\mathrm{Br}(Y),
\]
and the obstruction group $\ker(\mathrm{Br}(k)\to\mathrm{Br}(Y))$ is killed by $I$: restricting to a closed point $y$ and corestricting multiplies by $[k(y):k]$. So $h_1(Y)\le v_\ell(I)$. The separation follows from the adjoint weight comparison with a weight-two generator, as in \cite{II}. Hence $h_*=\max_ih_{j-i}(Y)=v_\ell(I)$ for $2\le j\le d+2$, where $i=j-2\in[0,d]$ occurs, and $h_j(M\times Y)=v_\ell(I)$.
\end{proof}
\section{Scope and reproducibility}
For a fixed collection, the finite-field criteria can be used in two ways. A retraction into an abelian source handles all future abelian auxiliaries. Tests on a spanning tree or on a basis of the mixed relation quotient can be smaller when only the prescribed factors are needed. The computations of the eigenvalue lattice give the tests to perform. Producing the projected cycles with the specified intersections remains the geometric step in the unresolved cases.

Over number fields, completion of the CM block removes a restriction on the cycle argument. The regular-system hypotheses, field conditions and finite-action tests in Section~\ref{st:sect} govern the assertion about poles. Already in middle degree on four moving factors a product of nonregular representations can occur. On the Hodge side the primitive square in Theorem~\ref{betti:mirror} requires a supporting divisor. No such divisor is constructed here for a general nonzero rational parameter.

\subsection*{Code and reproducibility}
The archive \href{https://doi.org/10.5281/zenodo.25394765}{10.5281/zenodo.25394765} contains the present paper, the twelve preceding preprints and the files for the following checks. The programs and certificates are also available in the \href{https://github.com/sapinedamo/Hodge-Tate/tree/main/code}{code directory of the repository}.
\begin{enumerate}
\item The script \texttt{mixed.py} expands the degree polynomial while retaining the number of moving $H^3$ positions. Its coefficient in bidegree $(j,h)$ is the total Betti dimension in degree $j$ from exactly $h$ such positions. The factor is $e_D(x^2)+204x^3y$ or $e_W(x^2)+4x^3y$. Auxiliary factors use their ordinary Poincar\'e polynomials. Integer multiplication checks duality and the scope of Theorem~\ref{st:short} for lengths one through thirty-two with five auxiliary choices. For three lists of eight moving letters and all five choices a second implementation enumerates the $19\,921\,875$ labelled degree tuples on an NVIDIA GeForce RTX 3050 Laptop GPU. It sums dimensions modulo $1\,000\,003$ and compares every entry with the reduction of the integer answer. The pole polynomials are computed separately from \eqref{example:formula}.
\item The script \texttt{verificar\_grafos.py} compares the combinatorial formula of Appendix~\ref{sec:graphs} with the integral relation lattice for every nonempty labelled simple graph on two through five vertices in the toric case.
\item The files \texttt{circuitos.py} and \texttt{circuitos.cu} examine sign matrices of rank $d$ on $d+1$ pairs of opposite weights. For a primitive kernel vector $z$ of full support the first relation unbalanced on the separate pairs has length $\|z\|_1$, since every signed multiplicity vector lies in $\Z z$. The exhaustive search in dimensions three through six used $739\,320$ matrices and gave respective maxima $4,6,10,18$. Seven deterministic samples of $262\,144$ entries each in even dimensions eight through twenty produced a witness of length $885\,802$ in dimension twenty. This last integer pertains to the specified projected weight spaces. The upper bound for a single K3 surface in \cite{Li10} uses additional arithmetic constraints.
\end{enumerate}
All three checks are independent of the cycle constructions and of the analytic continuation results. The archived data, source and instructions permit verification of the recorded certificates without a GPU.

\section*{Provenance statement}
OpenAI tools assisted with mathematical arguments, literature and source comparisons, implementation, verification and typesetting. The results depending on recent preprints use the hypotheses stated in the text. The computational checks address the finite calculations specified above. This preprint is submitted for independent verification.
\appendix
\section{Short tensors and the full stabilizer}\label{app:group}
Let $G\subset\GL(V)$ be connected reductive over an algebraically closed field of characteristic zero, $b=\dim V\ge1$. A word has letters $V,V^\vee$. Generation allows linear combinations, permutations, external products, evaluation and coevaluation. Length bounds concern the inputs, with arbitrary reuse. Write
\[
 V=\bigoplus_{i=1}^t W_i\otimes M_i,\qquad d_i=\dim W_i,\qquad
 \mathfrak s=\Lie(G^{\mathrm{der}}),
\]
using distinct irreducibles and nonzero multiplicity spaces. Write $\chi_i$ for the character of the full center $Z(G)$ on $W_i$ and set
\[
 L=\ker\bigl(\Z^t\to X^*(Z(G)),\ e_i\mapsto\chi_i\bigr),\qquad
 U_z=\bigotimes_i W_i^{\otimes z_i^+}\otimes(W_i^\vee)^{\otimes z_i^-},
\]
where $z_i^\pm=\max(\pm z_i,0)$. Let $h$ be the largest Coxeter number of the simple ideals of $\mathfrak s$, or one for a torus.

\begin{theorem}\label{bound:group}
For any finite integral generating set $\mathcal B$ of $L$, put
\[
 q=\max\left(4,2h,\ \max_{z\in\mathcal B}
         \left(\|z\|_1+\sum_{z_i\ne0}(d_i-1)\right)\right)
\]
and omit the last entry for the empty set. The pointwise stabilizer in $\GL(V)$ of the invariants of length at most $q$ is $G$. They generate every invariant. We have $h\le b$. If $Z(G)$ has exponent dividing two, in particular if all $W_i$ are self-dual, the bound $\max(4,2b)$ suffices.
\end{theorem}

The degree-four test in \cite[Theorem F]{XI} concerns the identity component in the self-dual case. For $\mathrm{SO}_b$, $b>4$, the reflection ambiguity in degree four illustrates why a statement on the full group requires further tensors.

\subsection{The cost of a central relation}
The scalar part of the recognition argument needs one invariant tensor for each central relation. The following lemma bounds its length.
\begin{lemma}\label{bound:linear}
For every $z\in L$ one has
\[
 (U_z\otimes\mathfrak s^{\otimes k})^G\ne 0
 \quad\text{for some }k\ge0\text{ with }\quad
                  2k\le\sum_{z_i\ne0}(d_i-1)\le b-t.
\]
\end{lemma}
\begin{proof}\label{proof:group1}
\emph{Notation.} Let $\mathfrak a$ be simple. For its simply connected group write $\mathrm W$ for the Weyl group, $Q_{\rm rt}$ for the root lattice and $\rho^\vee$ for the half sum of the positive coroots. Put
\[
 \operatorname{ht}(\lambda)=\langle\lambda,\rho^\vee\rangle,\qquad
 \operatorname{dom}(\nu)=\text{the dominant $\mathrm W$-translate of }\nu .
\]
Write $E_\lambda$ for the irreducible module of highest weight $\lambda$.

\emph{Claim.} If $\lambda_1,\ldots,\lambda_n$ are dominant, $m_i>0$ and $\sum_im_i\lambda_i\in Q_{\rm rt}$, then
\[
 \Bigl(\bigotimes_iE_{\lambda_i}^{\otimes m_i}\otimes\mathfrak a^{\otimes k}\Bigr)^{\mathfrak a}\ne0\quad\text{for some}\quad k\le\sum_i\operatorname{ht}(\lambda_i),
\]
a bound independent of the $m_i$.

\emph{Tools.} (a) PRV \cite{Kumar,Mathieu}, see also \cite[\S2.3]{PRV}: for $w_1,\ldots,w_N\in\mathrm W$,
\[
 E_{\operatorname{dom}(w_1\mu_1+\cdots+w_N\mu_N)}\subseteq E_{\mu_1}\otimes\cdots\otimes E_{\mu_N};
\]
for $N>2$ this follows by induction, since if $\nu=u\operatorname{dom}(\nu)$ then $\operatorname{dom}(\nu+w\mu)=\operatorname{dom}(\operatorname{dom}(\nu)+u^{-1}w\mu)$. (b) Kostant \cite{Kostant63}, \cite[\S2.2]{Kos}: for dominant $\kappa\in Q_{\rm rt}$, $E_\kappa^\vee\subseteq\operatorname{Sym}^{\operatorname{ht}(\kappa)}\mathfrak a\subseteq\mathfrak a^{\otimes\operatorname{ht}(\kappa)}$. (c) The function
\[
 \nu\longmapsto\operatorname{ht}(\operatorname{dom}\nu)=\max_{w\in\mathrm W}\langle w\nu,\rho^\vee\rangle
\]
is subadditive and invariant under $\nu\mapsto-\nu$. By (a) and (b) it suffices to choose a translate $w_{ij}\lambda_i$ for each copy so that $\nu=\sum_{i,j}w_{ij}\lambda_i$ satisfies $\operatorname{ht}(\operatorname{dom}\nu)\le\sum_i\operatorname{ht}(\lambda_i)$. The choices use the balanced collections of \cite{Anisimov}.

\emph{Types with $-1\in\mathrm W$.} Pair each copy $\lambda_i$ with a copy $-\lambda_i=w_0\lambda_i$; at most one translate per index remains, and (c) gives $\operatorname{ht}(\operatorname{dom}\nu)\le\sum_i\operatorname{ht}(\lambda_i)$.

\emph{Type $E_6$.} The exponents are $1,4,5,7,8,11$ and the Coxeter number is $12$. A Coxeter element $c$ has eigenvalues $e^{2\pi im/12}$, so $w=c^4$ has eigenvalues $e^{2\pi i\cdot4m/12}$ with $4m\equiv4$ or $8\pmod{12}$: only primitive cube roots of unity occur, and
\[
 1+w+w^2=0,\qquad \lambda+w\lambda+w^2\lambda=0,\qquad \lambda+w\lambda=-w^2\lambda .
\]
Triples cancel; a leftover pair is the negative of one translate, and one leftover copy is one translate.

\emph{Type $D_s$, $s\ge5$ odd.} Sign changes on an even number of coordinates lie in $\mathrm W$. Split the coordinates into blocks of sizes $1,1,s-2$ and let $\epsilon_{ab}$ change the signs on blocks $a$ and $b$ (on $2$, $s-1$, $s-1$ coordinates). Then
\[
 \lambda+\epsilon_{12}\lambda+\epsilon_{13}\lambda+\epsilon_{23}\lambda=0,
\]
since on every block exactly two of the four signs are $-1$. Quadruples cancel; three copies leave the negative of one translate. For two copies, with $\lambda=(a_1,\ldots,a_s)$, $a_1\ge\cdots\ge a_{s-1}\ge|a_s|$, let $\epsilon$ change all signs but the last ($s-1$ coordinates):
\[
 \lambda+\epsilon\lambda=(0,\ldots,0,2a_s),\qquad \operatorname{dom}=2|a_s|e_1,\qquad
 \operatorname{ht}=2(s-1)|a_s|\le\tfrac{s(s-1)}2|a_s|\le\operatorname{ht}(\lambda),
\]
using $\rho^\vee=(s-1,s-2,\ldots,0)$ and $s\ge4$.

\emph{Type $A_{n-1}$.} Use sum-zero coordinates and put $M=\max_i(\lambda_{i,1}-\lambda_{i,n})$. Add the copies one at a time. At each stage order the coordinates of the current partial sum $s$ in decreasing order, breaking ties by index. Choose a Weyl translate $v$ of the next weight with coordinates in increasing order along that same list. Initially $s=0$. If the range of $s$ is at most $M$ and $a$ precedes $b$, then $s_a\ge s_b$ and $v_a\le v_b$, so
\[
 -M\le v_a-v_b\le(s+v)_a-(s+v)_b\le s_a-s_b\le M .
\]
So the range of the final sum $\nu$ is at most $M$. As $\nu\in Q_{\rm rt}$, its coordinates are integers summing to zero. If $\nu$ has $p>0$ positive coordinates with sum $k$, then its maximum is at least $k/p$ and its minimum at most $-k/(n-p)$, so
\[
 \frac kp+\frac k{n-p}\le M,\qquad k\le\frac{p(n-p)}nM\le\frac{nM}4 .
\]
Matching units of opposite sign writes $-\nu$ as a sum of $k$ roots $e_b-e_a$, each a $\mathrm W$-translate of the highest root; PRV applied to the copies and $k$ adjoint factors, with total weight $\nu-\nu=0$, gives an invariant. For an index attaining $M$,
\[
 2\operatorname{ht}(\lambda_i)=\sum_{j=1}^{n-1}j(n-j)(\lambda_{i,j}-\lambda_{i,j+1})\ge(n-1)M\ge\frac{nM}2,
\]
because $j(n-j)\ge n-1$ for $1\le j\le n-1$; hence $k\le\operatorname{ht}(\lambda_i)$. If $\nu=0$ use PRV directly. This covers $D_3=A_3$.

\emph{The general group.} On the simply connected cover $\tilde G$ of $G^{\rm der}$ each $W_i$ is irreducible, with highest weights $\lambda_{ia}$ on the simple factors $\mathfrak s_a$. The image of $Z(\tilde G)$ lies in $Z(G)$, which acts trivially on $U_z$ for $z\in L$, so
\[
 \sum_iz_i\lambda_{ia}\in Q_{\rm rt}(\mathfrak s_a)\qquad\text{for every }a .
\]
Use $\lambda_{ia}^*$ for $z_i<0$; heights are unchanged. Apply the claim on each $\mathfrak s_a$ with $m_i=|z_i|$ and tensor the invariants; $Z(G)$ acts trivially, so the tensor is $G$-invariant. The principal $\mathfrak{sl}_2$ of $\mathfrak s$ has semisimple element $(2\rho_a^\vee)_a$ \cite{Rohr}, which takes the value $2\sum_a\operatorname{ht}(\lambda_{ia})$ on a highest weight vector of $W_i$; that vector generates an $\mathfrak{sl}_2$-module of dimension $1+2\sum_a\operatorname{ht}(\lambda_{ia})\le d_i$. Summing over the support,
\[
 2k\le2\sum_{z_i\neq0}\sum_a\operatorname{ht}(\lambda_{ia})\le\sum_{z_i\ne0}(d_i-1)\le\sum_i\bigl(d_i\dim M_i\bigr)-t=b-t .
\]
The empty support and a torus allow $k=0$.
\end{proof}

For $\mathrm{SO}_{2r+1}$ standard and $z=1$ the additional cost $b-1$ is attained. An odd invariant tensor in $V^{\otimes(1+2k)}$ uses each coordinate an odd number of times in every nonzero term, by the changes of sign on pairs of coordinates. Hence $1+2k\ge2r+1$. The volume tensor lies in $V\otimes(\bigwedge^2 V)^{\otimes r}$ and gives equality.

\subsection{Recognition and generation}
Recognition first reduces an element fixing the short invariants to scalars on the isotypic blocks. Generation then follows from a closed-orbit argument.
\begin{proof}[Proof of Theorem~\ref{bound:group}]\label{proof:group2}
Let $g\in\GL(V)$ fix all invariants of length at most $q$.

\emph{Step 1: block form.} Length-two invariants span $\End_GV=\prod_i1\otimes\End(M_i)$, so $g$ lies in its commutant: $g=\prod_ig_i\otimes1_{M_i}$ with $g_i\in\GL(W_i)$. Length-four invariants include, for each simple ideal $\mathfrak s_a$, an equivariant projector $p_a\in\End(\End V)$ onto $\mathfrak s_a$; from $gp_ag^{-1}=p_a$ we get $\mathrm{Ad}(g)\mathfrak s_a=\mathfrak s_a$, and $\phi_a=\mathrm{Ad}(g)|_{\mathfrak s_a}$ is a Lie automorphism.

\emph{Step 2: $\phi_a$ is inner.} For an invariant polynomial $f$ of degree $j$ on $\mathfrak s_a$, the polarization of $f\circ p_a$ is an invariant tensor of length $2j$. The fundamental degrees are at most $h$ \cite{Lie}, so length $2h$ suffices for $\phi_a$ to fix $\C[\mathfrak s_a]^{\mathfrak s_a}$. After an inner automorphism, $\phi_a(\mathfrak h)=\mathfrak h$ for a Cartan subalgebra $\mathfrak h$. By Chevalley restriction $\phi_a|_{\mathfrak h}$ preserves $\C[\mathfrak h]^{\mathrm W}$, whose elements separate $\mathrm W$-orbits, so $\phi_a(x)\in\mathrm Wx$ for all $x\in\mathfrak h$ and
\[
 \mathfrak h=\bigcup_{w\in\mathrm W}\ker(\phi_a|_{\mathfrak h}-w).
\]
A vector space is not a finite union of proper subspaces, so $\phi_a|_{\mathfrak h}=w$ for one $w$. After correcting by $w$, $\phi_a$ fixes $\mathfrak h$ and permutes nothing, so it multiplies each simple root vector $X_\alpha$ by a scalar $c_\alpha$; an element of the adjoint torus corrects these, and the bracket relations then force $\phi_a=\mathrm{id}$. These inner corrections lift simultaneously to $G^{\rm der}$.

\emph{Step 3: $h\le b$.} The principal $\mathfrak{sl}_2$ of $\mathfrak s$ has weights up to $2(h-1)$ on the ideal of largest Coxeter number (twice the largest exponent), and at most $2(b-1)$ on $\End V$ because $\dim V=b$. As that ideal lies in $\End V$, $h\le b$.

\emph{Step 4: scalars.} After Step~2, $g$ centralizes $\mathfrak s$; $W_i$ is irreducible for $\mathfrak s$, so $g_i=a_i\cdot1$. On the invariant of Lemma~\ref{bound:linear} for $z\in\mathcal B$, built from copies of the $W_i$ and $\mathfrak s\subseteq\End V$ (two letters per adjoint factor), $g$ acts by
\[
 a^z=\prod_ia_i^{z_i},
\]
so $a^z=1$ for $z\in\mathcal B$, hence for all $z\in L$. The image of $Z(G)$ in $\mathbb G_m^t$ has character group $\Z^t/L$, so it equals $\{a\in\mathbb G_m^t:a^z=1\ \forall z\in L\}$ by duality of diagonalizable groups. Hence $(a_i)\in\mathrm{im}\,Z(G)$ and $g\in Z(G)\,G^{\rm der}=G$. The lengths used are $2$, $4$, $2h$ and $\|z\|_1+2k\le\|z\|_1+\sum_{z_i\ne0}(d_i-1)$.

\emph{Step 5: exponent two.} If $\chi_i^2=1$ for all $i$, then $2e_i\in L$, of cost $2+(d_i-1)=d_i+1\le2b$, and $L$ is generated by the $2e_i$ and by representatives of $L/2\Z^t$ with entries in $\{0,1\}$, of cost at most $\sum_id_i\le b$.

\emph{Step 6: generation.} Let $z=(u_1,\ldots,u_N)$ be a tuple of complete bases of the invariants in all short words, with their duals. Its orbit $\GL(V)\cdot z$ is closed. To see this, pass to $\C$ through a finitely generated field of definition and fix a Hermitian metric invariant under a compact form of $G$. Each adjoint covector $u_i^*$ is invariant by Zariski density of the compact form, hence a combination of entries, and we append these. Let
\[
 A(X)=(Xu_i)_i,\qquad \operatorname{tr}\bigl(X\,B(v)\bigr)=\sum_iu_i^*(Xv_i)\qquad(X\in\mathfrak{gl}(V)).
\]
At $z$ one has $B=A^*$ for the trace metric, so $BA=A^*A$ has exactly $\operatorname{rank}A=\dim\GL(V)\cdot z$ nonzero eigenvalues, with multiplicity. The matrix $BA$ depends polynomially on the entries and is conjugated along the orbit, so its characteristic polynomial is constant on the orbit closure. At a boundary point the number of nonzero eigenvalues with multiplicity is at most the rank of $A$ there, which is the strictly smaller dimension of the boundary orbit: a contradiction. For $v\in T^G$ the map $g\cdot z\mapsto g\cdot v$ on the closed orbit $\GL(V)/G$ is regular; by reductivity of $\GL(V)$ it extends to an equivariant polynomial map, which by the first fundamental theorem for $\GL(V)$ is a linear combination of contraction diagrams, as in \cite[Theorem A]{XI}. Evaluating at $z$ expresses $v$ through the short invariants. The same works for the smaller tuple formed by generators of $\End_GV$, one projector per simple ideal, the polarized fundamental polynomials and one tensor per relation from Lemma~\ref{bound:linear}, with both orientations and their adjoints; for a geometric application the adjoints must themselves lie in the cycle span.
\end{proof}

\subsection{A bound from determinants}
Let $D=\operatorname{diag}(d_i)$. Suppose the integral matrix $A$ of rank $r$ cuts out all determinant relations, so that $Ax=0$ exactly when $\prod_i(\det W_i)^{x_i}=1$. Then
\[
                    D\ker_\Z A\subset L\subset D\ker_\Q A.
\]
For the first inclusion, $\det W_i|_{Z(G)}=\chi_i^{d_i}$, so for $x\in\ker_\Z A$
\[
 \prod_i\chi_i^{d_ix_i}=\Bigl(\prod_i(\det W_i)^{x_i}\Bigr)\Big|_{Z(G)}=1,\qquad\text{i.e. }Dx\in L .
\]
For the second, let $z\in L$ and $N'=\operatorname{lcm}(d_i)$. The character $\prod_i(\det W_i)^{N'z_i/d_i}$ restricts to $\prod_i\chi_i^{N'z_i}=1$ on $Z(G)$ and is trivial on $G^{\rm der}$, hence on $G=Z(G)G^{\rm der}$; so $x=(N'z_i/d_i)_i\in\ker_\Q A$ and $z=N'^{-1}Dx\in D\ker_\Q A$. Choose $r$ independent rows and $r$ pivot columns; adjoining each other column $j$ and taking signed maximal minors gives integral vectors $v_j$ spanning $\ker_\Q A$. Put $P=\max_j\|Dv_j\|_1$ ($0$ for an empty kernel, coordinate vectors when $r=0$). Every $z\in L$ is $z=\sum_jc_jDv_j$ with $c_j\in\Q$, and
\[
 z-\sum_j\lfloor c_j\rceil Dv_j=\sum_j\{c_j\}Dv_j\in L,\qquad |\{c_j\}|\le\tfrac12,\qquad \Bigl\|\sum_j\{c_j\}Dv_j\Bigr\|_1\le\max\bigl(1,\tfrac{t-r}2\bigr)P,
\]
where $\lfloor c\rceil$ is a nearest integer. So the $Dv_j$ and the points of $L$ of norm at most $\max(1,\frac{t-r}2)P$ generate $L$, and with $\sum_{z_i\ne0}(d_i-1)\le b-t$ and $2h\le2b$, Theorem~\ref{bound:group} gives
\begin{equation}\label{bound:minor}
 q\le\max\{4,2b,b-t+\lceil\max(1,(t-r)/2)P\rceil\}.
\end{equation}
For $r<t$ and $|A_{ji}|\le Hd_i$, each entry of $Dv_j$ is $d_i$ times an $r\times r$ minor whose columns are bounded by $Hd_{i'}$, so by expansion $\|Dv_j\|_1\le\sum_{i\in I}d_i\cdot r!\prod_{i'\in I\setminus\{i\}}Hd_{i'}$ for a set $I$ of $r+1$ columns; with the arithmetic--geometric mean and $(r+1)!\le(r+1)^{r+1}$ this gives
\[
 P\le (r+1)!\,H^r\max_{|I|=r+1}\prod_{i\in I}d_i
 \le b^{r+1}H^r.
\]
The standard representation of $\SL_d$ has $L=d\Z$, so the full lattice is essential.
\section{Short products and arithmetic monodromy}\label{bound:arith}

Let $X_1,\ldots,X_s$ be a nonempty list of smooth projective
geometrically connected varieties. Write
$X^{\mathbf a}=\prod_iX_i^{a_i}$ and $|\mathbf a|=\sum_i a_i$.
Every position can be repeated, including in intermediate
correspondences. For rational Hodge classes we work over
$\mathbb C$ with Betti cohomology. For Tate classes fix a field $k$
finitely generated over its prime field and a prime
$\ell\ne\operatorname{char}k$. Use geometric cohomology over
$\mathbb Q_\ell$. In codimension $c$ the three targets are
\[
 \operatorname{Hom}_{\mathrm{HS}}(\mathbb Q(0),H^{2c}(c)),\qquad
 H^{2c}(c)^{G_k},\qquad
 \bigcup_{[k':k]<\infty}H^{2c}(c)^{G_{k'}} .
\]
The second and third problems use cycles over $k$ and $\bar k$,
respectively, with coefficients extended to $\mathbb Q_\ell$.
Surjectivity in the third problem is equivalent by rational transfer
to surjectivity over every finite extension. Purely inseparable
extensions cause no change, by invariance of the \'etale site and
rational push-pull.

Put $b=\sum_{i,j}\dim H^j(X_i)$, $n=b+1$, $m=n+2$, and let $g(n)$
be the largest order of a permutation of $n$ letters. Define
\begin{equation}\label{bound:constants}
\begin{aligned}
 H_0&=2n, & H_p&=2n g(n)\quad(p>0),\\
 Q(m,H)&=4+2m+m^{m+1}H^{m-1},
 &u_n&=2(n!)^2,\\
 J_n&=(\max\{n,71\}+1)!, &B_n&=J_n u_n n^{2n}.
\end{aligned}
\end{equation}
Let $\Omega$ be the geometric component group of the Zariski closure of
the arithmetic action on the direct sum of all cohomology groups and
the Tate line, without weight normalization.

\begin{theorem}[Products with contractions]\label{bound:geo}
For the Tate problems in characteristic zero assume semisimplicity of
the cohomology of each member at the chosen prime. In the Hodge and
positive characteristic cases no semisimplicity hypothesis is needed.
For each problem, surjectivity in every codimension on all products
is equivalent to surjectivity in every codimension for
$|\mathbf a|\le N$, with
\begin{equation}\label{bound:N}
 N_{\mathrm{Hodge}}=Q(m,H_0),\qquad
 N_{\mathrm{pot}}=Q(m,H_{\operatorname{char}k}),\qquad
 N_{\mathrm{fix}}=\min(|\Omega|,B_n)N_{\mathrm{pot}}.
\end{equation}
Replacing the minimum by $B_n$ gives a bound uniform in finite
extensions and in all primes satisfying the hypotheses. The lengths
are $\exp(O(n\log(n+1)))$ in characteristic zero and
$\exp(O(n^{3/2}\sqrt{\log(n+1)}))$ in positive characteristic.
\end{theorem}

The bounds concern the lengths of the inputs to compositions.
The disjoint-block assertion of \cite{IX} also applies to a prescribed
multidegree and permits a separate auxiliary used only once.
We recall the two points needed to pass from Theorem~\ref{bound:group}
to the full arithmetic group. Work temporarily over algebraically
closed coefficients of characteristic zero.

\subsection{A central additive group}
In positive characteristic the arithmetic group may have a central additive factor. The following lemma reduces its invariants to those of reductive groups.
\begin{lemma}\label{bound:add}
Suppose $R=H\times U\subseteq\mathrm{GL}(V)$ with $H$ connected
reductive and $U\simeq\mathbb G_a$. Extend the action of $U$ on each
$H$-multiplicity space to $\mathrm{SL}_2$ using symmetric powers of
its standard plane $E$ of dimensions equal to the Jordan block sizes.
Let $J,K$ be the images of $H\times\mathrm{SL}_2$ on $V\oplus E,V$,
respectively, with $H$ trivial on $E$. A common length $q\ge4$
in Theorem~\ref{bound:group} for $J,K$ generates the tensor invariants
of $R$ on $V$ by contractions.
\end{lemma}
\begin{proof}\label{proof:bounds1}
\emph{Step 1: the nilpotent.} Let $e\in E$ be a highest vector and choose the $\mathrm{SL}_2$-equivariant inclusion
\[
 \operatorname{Sym}^2E\cong\mathfrak{sl}_2\hookrightarrow\End V,\qquad e^2\longmapsto N,
\]
with $N$ a generator of $\Lie U$; it is injective because $\mathfrak{sl}_2$ is simple, and $N$ is $R$-invariant since $R=H\times U$ with $U$ commutative.

\emph{Step 2: invariants as highest vectors.} In a word $T$ on $V,V^\vee$, $U$ acts on $T^H$ through the upper unipotent subgroup of $\mathrm{SL}_2$, so
\[
 T^R=(T^H)^U=\{\text{highest weight vectors of the }\mathrm{SL}_2\text{-module }T^H\}.
\]
A highest vector $w$ of weight $2a$ generates $\operatorname{Sym}^{2a}E\subseteq T^H$, and $N^{\otimes a}\in(\End V)^{\otimes a}$ generates a copy of $\operatorname{Sym}^{2a}E$ (its Cartan component). Projecting onto that copy and mapping it to the copy of $w$ gives a $K$-equivariant map $\Phi_w:(\End V)^{\otimes a}\to T$ with $\Phi_w(N^{\otimes a})=w$. Such maps are $K$-invariant tensors, available by the length bound for $K$.

\emph{Step 3: odd weights.} If $-1\in\mathrm{SL}_2$ acts on $V$ through an element of $H$, all weights are even and we are done. Otherwise $(1_V,-1_E)\notin J$, so by full stabilizer recognition (Theorem~\ref{bound:group} for $J$) some $J$-invariant of length at most $q$ is not fixed by $(1_V,-1_E)$, i.e.\ has a nonzero labelled component with an odd number of $E$-slots (identifying $E^\vee\cong E$). Keep one $E$-slot and decompose each other pair as $E\otimes E=\mathbf 1\oplus\operatorname{Sym}^2E$; choose a nonzero projection and replace each $\operatorname{Sym}^2E=\mathfrak{sl}_2$ by its image in $\End V$. This gives a nonzero invariant in $W\otimes E$ with $W$ a word on $V,V^\vee$ of length at most $q-1$, so $W^H\supseteq E$ and its highest vector $w_1$ is an $R$-invariant of weight $1$. Images of $w_1\otimes N^{\otimes a}$ under $K$-equivariant maps give all highest vectors of weight $2a+1$, as in Step~2.
\end{proof}

\subsection{Components}
Passing from the identity component to the whole group multiplies the lengths by a bound attached to the component group.
\begin{lemma}\label{bound:finite}
Let $R$ have finite component group $\Omega$. If $R^\circ$-invariants are
generated with input length $q$, then $R$-invariants are generated
with length $q|\Omega|$. For an abelian normal subgroup $A\subset \Omega$ of
index $j$ one can use $qjD(A)$, where $D(A)$ is the Davenport
constant of its character group, the least $D$ such that every sequence of $D$ elements has a nonempty subsequence with sum zero.
\end{lemma}
\begin{proof}\label{proof:bounds2}
\emph{Step 1: averaging.} Take the complete spaces of $R^\circ$-invariants of length at most $q$ as generators. Contraction diagrams are $\Omega$-equivariant. If $v\in T^R$, write $v=\Phi(x)$ with $x$ a sum of products of short $R^\circ$-invariants and $\Phi$ a diagram; then
\[
 v=\frac1{|\Omega|}\sum_{\gamma\in\Omega}\gamma v=\Phi\Bigl(\frac1{|\Omega|}\sum_{\gamma\in\Omega}\gamma x\Bigr),
\]
and the averaged tensor is a fixed sum of products. By Noether's bound in characteristic zero on the symmetric algebra of separately labelled copies, the invariants of the finite group $\Omega$ are generated in degree at most $|\Omega|$; the multilinear part partitions the labels into blocks of at most $|\Omega|$ positions. Applying the original contractions last gives generation with length $q|\Omega|$.

\emph{Step 2: an abelian normal subgroup.} Let $A\trianglelefteq\Omega$ be abelian of index $j$. In a basis of $A$-weight vectors, an $A$-invariant monomial has characters $\chi_1,\ldots,\chi_r$ with $\chi_1\cdots\chi_r=1$; by definition of $D(A)$ it splits into zero-sum blocks of length at most $D(A)$. So $A$-invariants are generated in degree at most $D(A)$, and averaging over $\Omega/A$ with Noether's bound for a group of order $j$ gives length $q\,j\,D(A)$. For $A=1$ this is the first bound.
\end{proof}

Suppose $R$ has a possibly disconnected reductive complement with a
faithful representation of dimension at most $n$, mapping onto $\Omega$,
and every element of $\Omega$ has order at most $u_n$. Then the multiplier
$|\Omega|$ can be replaced by $\min(|\Omega|,B_n)$. Indeed, let $T_0$ be a maximal torus of the identity component of the complement and $\mathcal N$ its normalizer there. By conjugacy of maximal tori $\mathcal N$ maps onto $\Omega$, and $Q=\mathcal N/T_0$ is finite, of order $h$ say. Choose lifts $s_a\in\mathcal N$ of $a\in Q$ and write $s_as_b=c(a,b)s_{ab}$ with $c(a,b)\in T_0$. Put $b_a=\prod_{x\in Q}c(a,x)$. Multiplying the cocycle identity $c(a,b)c(ab,x)=a(c(b,x))\,c(a,bx)$ over $x\in Q$ gives
\[
 c(a,b)^h=b_a\;a(b_b)\;b_{ab}^{-1}.
\]
Replacing $s_a$ by $\beta_a^{-1}s_a$ with $\beta_a^h=b_a$ replaces $c$ by a factor set with $c(a,b)^h=1$, which takes values in the finite group $T_0[h]$; so the lifts generate a finite subgroup mapping onto $\Omega$, as in \cite[\S11]{IX}.

Jordan's theorem in the form of Collins \cite{Collins}, padding with
trivial dimensions up to $71$ when needed, now gives a normal abelian
image $A\subset \Omega$ of index at most $J_n$. Simultaneous diagonalization
bounds its rank by $n$. Its exponent $a\le u_n$ is attained as an
element order. For the $p$-part of its dual of exponent $p^e$, the
augmentation ideal over $\mathbb F_p$ has zero power $1+n(p^e-1)$,
using the generators $g_i-1$. A product $\prod_i(1-h_i)$ for a
sequence without a nonempty zero sum has identity coefficient one,
so the primary Davenport constant is at most $np^e$ \cite{Olson}. Bounds multiply
for direct products by extracting zero-sum blocks in one coordinate
and then summing the blocks in the next. Thus
\[
 D(A)\le n^{\omega(a)}a\le n^{2n}u_n,
 \qquad \omega(a)!\le a\le 2(n!)^2\le(2n)!,
\]
where $\omega$ counts distinct prime divisors and $D(1)=1$.

\subsection{Proof of the length bound}
We now assemble the determinant tests, the additive factor and the component bound.
\begin{proof}[Proof of Theorem~\ref{bound:geo}]\label{pf:bound:geo}
Put $V=\bigoplus_{i,j}H^j(X_i)\oplus\Q(1)$ in the chosen realization, so $\dim V=b+1=n$.

\emph{Step 0: the groups.} In the Hodge case let $G=\mathrm{MT}(V)$, defined over $\Q$; the invariants in each word are the scalar extensions of its rational tensors of type $(0,0)$. In the Tate cases let $R$ be the Zariski closure of the arithmetic image after extending coefficients. Every finite-index subgroup of the Galois group has closure containing $R^\circ$, and the preimage of $R^\circ$ is open, so
\[
 \bigcup_{[k':k]<\infty}T^{G_{k'}}=T^{R^\circ},\qquad T^{G_k}=T^{R}
\]
for every word $T$. We use the arithmetic inputs of \cite[\S\S7,8,11]{IX} and construct integer rows of the determinant test \eqref{bound:minor}, with $d_i$ the dimensions of the distinct irreducible types $W_i$ and the bound $|A_{ji}|\le Hd_i$.

\emph{Step 1: Hodge classes.} $G$ is connected reductive by polarizability. For each $\sigma\in\mathrm{Aut}(\C/\Q)$ let $\mu^\sigma$ be the conjugate of the Hodge cocharacter. The images of all $\mu^\sigma$, complex conjugation included, generate a Zariski dense subgroup of $G$ by minimality of the Mumford--Tate group, so a character $\prod_i(\det W_i)^{x_i}$ is trivial on $G$ if and only if
\[
 \sum_ix_i\,\langle\det W_i,\mu^\sigma\rangle=0\qquad\text{for all }\sigma .
\]
These are the rows. The weights of $\mu$ on $H^j(X_i)$ lie in $[0,j]\subseteq[0,2\dim X_i]$, and on the Tate line in $\{-1\}$; powers of an ample class give $\dim X_i+1\le b$. Hence
\[
 |\langle\det W_i,\mu^\sigma\rangle|\le d_i\cdot2\dim X_i\le2n\,d_i=H_0d_i .
\]
Retain a basis of rows.

\emph{Step 2: Tate classes in characteristic zero.} If necessary, specialize the list simultaneously to a number field preserving the joint image at $\ell$, as in \cite[\S11]{IX}. Indeed the compact $\ell$-adic linear image $\Gamma$ has a finitely generated normal open pro-$\ell$ subgroup $U$. Its Frattini subgroup $\Phi(U)$ is characteristic in $U$ and open. If a closed subgroup $H\subseteq\Gamma$ surjects onto $\Gamma/\Phi(U)$, then $H\cap U$ surjects onto $U/\Phi(U)$, hence contains $U$ by the Frattini property. Thus $H=\Gamma$. Apply Hilbert irreducibility to this finite quotient on a good open set. After a finite extension the closure is connected, and semisimplicity makes it reductive. Realize all irreducibles over a finite coefficient extension. The rows are, for each place $v\mid\ell$ and each embedding of the coefficients, the labelled Hodge--Tate weights $\mathrm{HT}_{v}(\det W_i)$, again bounded by $2nd_i$. If $\sum_ix_i\mathrm{HT}_v(\det W_i)=0$ for all rows, the character $\psi=\prod_i(\det W_i)^{x_i}$ has all weights zero; by Sen's theorem (after restriction of scalars) it has finite inertia above $\ell$, by local reciprocity finite inertia at other finite places, and the torsion of the coefficient field has bounded exponent, so a power of $\psi$ is unramified at all finite places and has finite image by global class field theory. Connectedness forces $\psi=1$. The converse is clear. This is the unnormalized determinant argument of \cite[\S6]{XI}.

\emph{Step 3: positive characteristic.} Spread out over a smooth geometrically connected model over the constant field $\F_q$. By purity and geometric semisimplicity, the identity component of the geometric closure is semisimple. The arithmetic quotient by the geometric closure is topologically generated by one Frobenius, so its unipotent part is $1$ or $\mathbb G_a$. The arithmetic unipotent radical meets the geometric closure trivially, so it injects into that part and, if nonzero, maps isomorphically onto $\mathbb G_a$; projection gives a retraction, and conjugation is trivial by injectivity. Hence
\begin{gather*}
 R=R_0\times U,\qquad R_0^\circ\ \text{reductive},\qquad U\in\{1,\mathbb G_a\},\\
 (R_0^\circ)^{\rm der}=\text{geometric identity component},
\end{gather*}
as in \cite[\S11]{IX}. Pass to a field realizing $R_0^\circ$, and use $R_0^\circ$ if $U=1$ and the groups $J,K$ of Lemma~\ref{bound:add} otherwise; determinants on $J,K$ can be checked on $R_0^\circ$, since $\SL_2$ has no characters. At a good closed point $x$ with residue field of size $q_x$, let $\{\alpha\}$ be the roots of the total geometric Frobenius polynomial, including $q_x^{-1}$; removing the central unipotent part preserves eigenvalues. For each place $w$ of the splitting field above $p$ the row is
\[
 \Bigl(\sum_{\alpha\in\mathrm{Spec}(\Phi_x|W_i)}\frac{w(\alpha)}{w(q_x)}\Bigr)_i .
\]
If all rows annihilate $x\in\Z^t$, the value of $\psi=\prod(\det W_i)^{x_i}$ at $\Phi_x$ is a unit above $p$; it is a unit at the other finite places by integrality and duality. Each constituent lies in one pure degree (or in the auxiliary plane), using the construction on multiplicities and the distinct absolute values of different weights, so $\psi(\Phi_x)$ has constant absolute value at all archimedean places, equal to $1$ by the product formula, and it is a root of unity by Kronecker's theorem. A power of $\psi$ kills the geometric closure, since it kills the connected derived subgroup; on the constants the point $x$ gives a positive power of the topological generator, so $\psi$ has finite image and is trivial by connectedness. The converse is immediate. To clear denominators in each row: at a fixed $w$ the denominator of a slope divides its multiplicity in its degree, by crystalline comparison of Frobenius polynomials and the isocrystal classification \cite[\S8]{IX}. Choosing one slope for each distinct denominator gives denominators of sum at most $n$ (the auxiliary plane adds none), whose least common multiple is the order of a permutation of $n$ letters with these cycle lengths, hence at most $g(n)$. The entries are then bounded by $2n\,g(n)\,d_i=H_pd_i$.

\emph{Step 4: lengths.} All connected reductive representations above have dimension at most $m=n+2$ (the auxiliary plane adds $2$). With $t\le m$ types and a matrix of rank $r<t$, so $r\le m-1$, \eqref{bound:minor} gives
\[
 q\le\max\Bigl\{4,\ 2m,\ m+\Bigl\lceil\max\bigl(1,\tfrac{t-r}2\bigr)P\Bigr\rceil\Bigr\},\qquad P\le m^{r+1}H^r,\quad \tfrac{t-r}2\le m,
\]
hence $q\le4+2m+m^{m+1}H^{m-1}=Q(m,H)$, also when $r=t$. Apply Lemma~\ref{bound:add} when $U\ne1$. This gives $N_{\rm Hodge}$ and $N_{\rm pot}$.

\emph{Step 5: components.} For fixed classes, each component of the arithmetic group is represented up to conjugacy by a good Frobenius (Chebotarev on the component quotient, using the full-image specialization in characteristic zero; over a finite field the generator suffices). The unipotent part lies in the identity component. The order of the component of the semisimple part divides the exponent $e$ of the torsion of the group generated by its eigenvalues, by duality for the diagonalizable closure of its powers. These eigenvalues are roots of a rational polynomial of degree $n$, whose splitting field has degree at most $n!$, so
\[
 \varphi(e)\le n!,\qquad \varphi(e)\ge\sqrt{e/2}\quad\Longrightarrow\quad e\le2(n!)^2=u_n .
\]
Lemma~\ref{bound:finite} and the uniform estimate after it give $N_{\rm fix}=\min(|\Omega|,B_n)N_{\rm pot}$, using $R_0$ in positive characteristic. The asymptotic bounds follow from $\log g(n)\sim\sqrt{n\log n}$ \cite{Landau}:
\begin{align*}
 \log Q(m,H_0)&=O(n\log n),\qquad \log B_n=O(n\log n),\\
 \log Q(m,H_p)&=O\bigl(n\log n+n\sqrt{n\log n}\bigr).
\end{align*}

\emph{Step 6: from tensors to cycles.} Take labelled components. Every nonzero invariant word has weight zero, by purity at a good point over a field fixing the tensor in the arithmetic case. Duality replaces $H^j(X_i)^\vee$ by $H^{2d_i-j}(X_i)(d_i)$, $d_i=\dim X_i$, and collecting Tate lines places every input in degree $2c$ with twist $c$ on a product of at most $N$ factors. Surjectivity on such a short product represents a prescribed labelled component, with zeros elsewhere; in particular it supplies the labelled diagonal classes on squares without assuming algebraic K\"unneth projectors. External products, permutations, pullback to diagonals and proper pushforward realize the tensor operations with the graded signs, and coevaluations use the diagonal classes. Equality descends by faithful scalar extension. So surjectivity holds in all lengths; restriction gives the converse.
\end{proof}

\subsection{Two semisimplicity criteria}
In characteristic zero semisimplicity can be replaced by a test on endomorphisms or by a weight condition on socle determinants.
\begin{proposition}\label{bound:four}
For a connected linear group $P\subseteq\mathrm{GL}(V)$ in
characteristic zero with Levi subgroup $H$, reductivity is equivalent to
\[
 \dim\operatorname{End}_P(\operatorname{End}V)
  =\dim\operatorname{End}_H(\operatorname{End}V).
\]
\end{proposition}
\begin{proof}\label{proof:bounds3}
Write $P=H\ltimes U$ with $U$ the unipotent radical, $\mathfrak h=\Lie H$, and $V=\bigoplus_iW_i\otimes M_i$ as an $H$-module.

\emph{Step 1.} Since $\End_P(\End V)\subseteq\End_H(\End V)$, equality of dimensions gives equality of spaces. The $H$-equivariant projector $p_{\mathfrak h}:\End V\to\mathfrak h$ is therefore $P$-equivariant, so $\mathrm{Ad}(P)\mathfrak h=\mathfrak h$ and
\[
 [\Lie U,\mathfrak h]\subseteq\Lie U\cap\mathfrak h=0 .
\]
Hence $U$ centralizes $H$ (both connected), and $U\subseteq\prod_i1_{W_i}\otimes\GL(M_i)$.

\emph{Step 2.} For $a\in\End_HV=\prod_i1\otimes\End(M_i)$ the map $X\mapsto\operatorname{tr}(X)\,a$ lies in $\End_H(\End V)=\End_P(\End V)$, so for $p\in P$ and $X$ with $\operatorname{tr}X\ne0$,
\[
 \operatorname{tr}(X)\,pap^{-1}=p\bigl(\operatorname{tr}(p^{-1}Xp)\,a\bigr)p^{-1}=\operatorname{tr}(X)\,a ,
\]
so $P$ centralizes $\End_HV$ and $U\subseteq\prod_i\GL(W_i)\otimes1_{M_i}$. With Step~1, $U$ acts on each block $W_i\otimes M_i$ by scalars; being unipotent, $U=1$. The converse is immediate.
\end{proof}

For the characteristic-zero Tate tests use the full-image
specialization above to a number field $K$. For each nonzero
degree $V_i=H^{j_i}(X_{a(i)})$ let $S_i$ be its
$\mathbb Q_\ell$-socle, the sum of all simple submodules, and put
$m_i=\dim S_i$ and $\psi_i=\det S_i$. At $v\mid\ell$ write $w_{vi}$
for the Hodge--Tate weight of $\psi_i$, counting $\mathbb Q_\ell(-1)$
as weight one. Put $B_{vi}=2w_{vi}-j_i m_i$.

\begin{corollary}\label{bound:socle}
If $Bt=0$ has a strictly positive integral solution, one may drop
semisimplicity in Theorem~\ref{bound:geo}, using $B_n N_{\rm pot}$
in the fixed problem. The condition holds if the constant number
field of $k$ has no CM subfield, in particular over every totally
real number field. It also holds if a decomposition group at $\ell$
in the normal closure of the constant field over $\mathbb Q$ contains
a complex conjugation. Under the corresponding short tests the weight
condition is also necessary for semisimplicity.
\end{corollary}
\begin{proof}\label{proof:bounds4}
We adapt \cite[Theorem 11.4]{IX}.

\emph{Step 1: necessity of the weight condition.} If the $V_i$ are semisimple, hard Lefschetz and duality give $V_i^\vee\cong V_i(j_i)$, so $S_i=V_i$ and
\[
 \psi_i^{2}=\det(V_i)^2=\Q_\ell(-j_im_i),\qquad 2w_{vi}=j_im_i,\qquad B_{vi}=0
\]
for all $v$: every column vanishes and any positive $t$ solves $Bt=0$. Under either constant-field hypothesis the socle determinant $\psi_i$ has parallel weights by \cite[\S\S7,11, corollary after Theorem 11.4]{IX}: a power of $\psi_i$ kills the geometric closure (semisimplicity of its identity component) and descends to the constants, the unit theorem forces parallel exponents, and purity at a good specialization gives $2w_{vi}=j_im_i$.

\emph{Step 2: a short positive solution.} Intersect the cone $\{t\ge0:Bt=0\}$ with $\sum_it_i=1$. At most $b$ vertices cover every coordinate by their supports. At a vertex with support of size $h+1$ the columns on the support have rank $h$ by extremality, and signed maximal minors of $h$ independent rows give a positive integral vector on the support (a unit vector if $h=0$). Since $|B_{vi}|\le2nm_i$ and $\sum_im_i\le b$, the weighted minor estimate gives on that ray
\[
 \sum_im_it_i\le b^{h+1}(2n)^h ,
\]
and summing the rays gives a strictly positive integral solution of cost at most $b^{b+1}(2n)^{b-1}\le Q(b+3,2n)$. The equations $\sum_iB_{vi}t_i=0$ give $\sum_ij_im_it_i=2\sum_iw_{vi}t_i=2r$ with $r\in\Z$, so
\[
 \Psi=\Bigl(\prod_i\psi_i^{t_i}\Bigr)\chi_\ell^{\,r}\ \ \text{has all Hodge--Tate weights }0,
\]
hence finite image by the character argument in the proof of Theorem~\ref{bound:geo}, of order at most $u_n$ by a good Frobenius and the same splitting-field estimate.

\emph{Step 3: the line is a direct summand.} For potential classes use the line $\Psi$. For fixed classes use its tensor power with exponent equal to its order. Antisymmetrization realizes the chosen line on a product within the respective bound. By the short tests we may choose finitely many rational cycles whose $\Q_\ell$-span contains that line, after a common finite extension in the potential case. Their rational Betti span is definite for the Lefschetz form with primitive signs (Hodge--Riemann), so their $\ell$-adic span is nondegenerate by comparison, even if the line itself is isotropic. The form is equivariant, being built from a ground-field ample class, duality and inverse Lefschetz maps. Project orthogonally onto the cycle span, retract linearly onto the line there, and average over cosets to descend to the initial field.

\emph{Step 4: splitting of the socle.} Restrict to $\bigwedge^{m_i}V_i$ tensored with the other determinant lines and cancel these to obtain a retraction $\pi_i:\bigwedge^{m_i}V_i\to\det S_i$. Then
\[
 V_i\longrightarrow\Hom\bigl(\bigwedge\nolimits^{m_i-1}S_i,\det S_i\bigr)\cong S_i,\qquad v\longmapsto\bigl(w\mapsto\pi_i(v\wedge w)\bigr),
\]
is a retraction $V_i\to S_i$. A nonzero complement would contain a simple submodule, contradicting the definition of the socle; so $V_i=S_i$ is semisimple and Theorem~\ref{bound:geo} applies.
\end{proof}

\subsection{One list of cycles for all primes}
In characteristic $p>0$ let $S$ be a smooth geometrically connected
good model over its constant field $\mathbb F_q$, of dimension $d$.
For a product $Z$ and codimension $c$ let $\mathcal V_\ell$ be the
lisse sheaf spreading out $H^{2c}(Z)(c)$. In the fixed problem let
$\nu(Z,c)$ be the pole order at $t=q^{-d}$ of
\[
 \prod_{x\in |S|}\det(1-t^{\deg x}\Phi_x\mid
                   \mathcal V_{\ell,\bar x})^{-1},
\]
with geometric Frobenius $\Phi_x$. In the potential problem take
the maximum over finite separable extensions with their own models
and constants. The top weight calculation of \cite[\S11]{IX}
identifies these orders with $\dim H^{2c}(Z)(c)^{R'}$, where
$R'=R_0$ or $R_0^\circ$ respectively. In particular they are
independent of $\ell$.

\begin{corollary}\label{bound:primes}
For either choice the following conditions are equivalent.
\begin{enumerate}
\item For all products $Z$ through length $Q(n,H_p)$ in the potential
case or $B_n Q(n,H_p)$ in the fixed case and all $c$, there are cycles
$A_i,B_j$ of complementary codimensions $c,\dim Z-c$ over the
corresponding field such that
\[
 \operatorname{rank}_{\mathbb Q}(\deg(A_i\cdot B_j))=\nu(Z,c).
\]
\item At one prime $\ell\ne p$ the individual cohomologies are
semisimple and Tate surjectivity holds on all products.
\item The same holds at every prime $\ell\ne p$.
\end{enumerate}
The common short lists then generate at every such prime.
\end{corollary}
\begin{proof}\label{proof:bounds5}
\emph{(1)$\Rightarrow$(2),(3).} For every test, with $A_i,B_j$ as in (1),
\[
 \operatorname{rank}_\Q\bigl(\deg(A_i\cdot B_j)\bigr)\le\dim\operatorname{span}\{\mathrm{cl}(A_i)\}\le\dim\bigl(H^{2c}(Z)(c)^{R'}\bigr)^U\le\dim H^{2c}(Z)(c)^{R'}=\nu(Z,c).
\]
Equality forces $U$ to fix every $R'$-invariant in each test, at every prime $\ell\ne p$. On $X_i^2$ in codimension $\dim X_i$ this includes the $R_0$-invariants of $\End H^j(X_i)$. On each $R_0$-isotypic block $W\otimes M$ of $H^j(X_i)$, the infinitesimal generator of $U$ acts as $1\otimes\nu_U$ with $\nu_U\in\End(M)$ nilpotent, and $\nu_U$ commutes with all of $\End(M)$, hence $\nu_U=0$. So $U=1$ and the groups are reductive. The reductive proof uses dimension $n$ without the auxiliary plane, and the short lists span and propagate by Theorem~\ref{bound:group} and Lemma~\ref{bound:finite}.

\emph{(2)$\Rightarrow$(1).} With semisimplicity and surjectivity at one prime choose cycles whose classes are bases of the two complementary fixed spaces. Their pairing is perfect by reductivity, also for disconnected groups in characteristic zero, so the rational intersection matrix has rank $\nu(Z,c)$, since rank is unchanged by extension of coefficients. Hence the three conditions are equivalent, and the short lists generate at every prime.
\end{proof}
\section{A length bound for geometric supports}\label{lv:section}

Let $X_1,\ldots,X_s$ be a nonempty list of smooth projective geometrically connected complex varieties. Write $X^{\mathbf m}=\prod_i X_i^{m_i}$, $|\mathbf m|=\sum_i m_i$ and $b=\sum_{i,j}\dim H^j(X_i,\mathbb Q)$. The Hodge coniveau space $M^cH^d$ is the largest rational substructure with both Hodge indices at least $c$. The geometric space $N^cH^d$ consists of classes supported on closed algebraic subsets of codimension at least $c$. We take both spaces to be the whole cohomology for $c\le0$.

\begin{theorem}\label{lv:levels}
The generalized Hodge conjecture $M^cH^d=N^cH^d$ for all $d,c$ on all $X^{\mathbf m}$ is equivalent to the same assertion for
\[
 |\mathbf m|\le N_{\rm Hodge}=Q(b+3,2(b+1)).
\]
In particular $\exp(O(b\log(b+1)))$ positions suffice. All members of the list may occur in intermediate products.
\end{theorem}

The rational level calculation and the use of common cones of additivity follow \cite{IX,XI}. We lift these cones to the weights of one faithful representation. This gives a bound on the lengths needed to realize the highest weights, using adjoint tensors to pass from a weight space to an irreducible constituent.

\subsection{Moving supports}
External products send $N^c\otimes N^{c'}$ into $N^{c+c'}$ by the exterior product in cohomology with supports. For smooth projective $A,B$, $a=\dim A$ and a rational correspondence $\Gamma$ of codimension $a+u$ on $A\times B$, one has
\begin{equation}\label{lv:move}
 \Gamma_* N^cH^d(A)\subseteq N^{c+u}H^{d+2u}(B).
\end{equation}
Indeed, for $0\le c\le a$ enlarge a support of codimension at least $c$ to a closed subset $Z$ of pure codimension $c$, by intersecting successively with hypersurfaces of sufficiently high degree containing the original support and avoiding the components of the preceding intersection. By the \href{https://stacks.math.columbia.edu/tag/0B0D}{moving lemma, Stacks Project, Lemma 43.24.3}, move $\Gamma$ within its rational equivalence class to meet $Z\times B$ properly. Then
\[
 \dim\bigl(\Gamma\cap(Z\times B)\bigr)\le\underbrace{(\dim B-u)}_{\dim\Gamma}+\underbrace{(a-c+\dim B)}_{\dim Z\times B}-\underbrace{(a+\dim B)}_{\dim A\times B}=\dim B-c-u .
\]
For $x$ supported on $Z$, $\Gamma_*x=\mathrm{pr}_{2*}\bigl([\Gamma]\cdot\mathrm{pr}_1^*x\bigr)$ and $\mathrm{pr}_1^*x$ is supported on $Z\times B$, so $[\Gamma]\cdot\mathrm{pr}_1^*x$ is supported on $\Gamma\cap(Z\times B)$ and $\Gamma_*x$ on its image in $B$, of codimension at least $c+u$; this holds also for negative $u$. The other values of $c$ follow from $c=0$ or vanishing. The same argument applies over any algebraically closed field.

In degree $2c$ the space $N^c$ is generated by algebraic classes. Indeed, cohomology with support in $Z$ in this degree is Borel--Moore homology of $Z$ in degree $2(a-c)$, generated by fundamental classes of the components of dimension $a-c$. Thus the short tests imply ordinary Hodge on the same products. Theorem~\ref{bound:geo}, using the generation result of Theorem~\ref{bound:group}, gives ordinary Hodge on all products. Consequently every rational Hodge map
\[
 H^d(A)\longrightarrow H^{d+2u}(B)(u)
\]
between products of the list is induced by a correspondence as in \eqref{lv:move}. Take its Poincar\'e dual in the indicated K\"unneth component and zero on the others. This applies also to maps of homogeneous K\"unneth summands by extension by zero, independently of the length of $A\times B$.

\subsection{Rational levels and additive decompositions}
Let $G$ be the Hodge group of $V=\bigoplus_{i,j}H^j(X_i,\mathbb Q)$, the smallest rational algebraic subgroup of $\operatorname{GL}(V)$ containing the Hodge circle. It is connected reductive by polarizability. In a homogeneous word the rational substructures are the rational $G$-submodules. A rational equivariant map between degrees differing by $2u$ is a Hodge map after twisting the target by $u$.

Choose a maximal torus $T$ and a Borel containing it over $\overline{\mathbb Q}$. Conjugate the complexified circle to a dominant cocharacter $\mu$ of $T_{\mathbb C}$, with exponent $p-q$ on type $(p,q)$. Write $\Pi$ for the finite Galois image on the based root datum. Here one brings the conjugate pair of torus and Borel back to the original pair by inner conjugation, uniquely on characters since the ambiguity lies in $T$. For a dominant weight $\lambda$ set
\[
 l(\lambda)=\max_{\gamma\in\Pi}\langle\gamma\lambda,\mu\rangle.
\]
In degree $d$ the sum of the full isotypic spaces in the orbit of $\lambda$ descends to a rational space of exact Hodge coniveau
\begin{equation}\label{lv:level}
                       (d-l(\lambda))/2.
\end{equation}
Indeed dominance computes the largest exponent in each constituent at its highest weight. Complex conjugation gives the opposite minimum on the rational sum. Every rational submodule meeting an absolute type contains copies of all its conjugates. Thus $M^c$ is the sum of the orbit spaces for which \eqref{lv:level} is at least $c$. This uses descent of complete isotypic sums and accommodates arbitrary Schur indices.

The weights $\nu_1,\ldots,\nu_b$ of $V$, with multiplicity, generate $X^*(T)$ integrally by faithfulness. Put $P(z)=\sum_i z_i\nu_i$. For fixed $\gamma\in\Pi$, in each closed orthant of $\mathbb R^b$ impose
\[
 \langle P(z),\alpha^\vee\rangle\ge0\quad(\alpha\text{ simple}),\qquad
 \langle(\gamma-\tau)P(z),\mu\rangle\ge0\quad(\tau\in\Pi).
\]
On this cone $l(P(z))$ is linear. All coefficients are integers of absolute value at most $2b$. For simple coroots use the root $\mathfrak{sl}_2$, giving at most $b-1$. For the other rows, $\Pi$ permutes the weights and the circle exponents on $V$ are bounded in absolute value by $\max_i\dim X_i\le b-1$ by the nonzero powers of a hyperplane class.

The cone is pointed. Its integral monoid is generated in $\ell^1$-norm at most
\[
                 L_b=b^2(b-1)!(2b)^{b-1}.
\]
Indeed $b-1$ independent rows vanish on an extreme ray, and signed $(b-1)\times(b-1)$ minors of these rows, with entries bounded by $2b$, give an integral direction $\varrho$ with $\|\varrho\|_\infty\le(b-1)!(2b)^{b-1}$, hence $\|\varrho\|_1\le b\,(b-1)!(2b)^{b-1}$; for $b=1$ use the empty minor. By Carath\'eodory a lattice point $z$ of the cone lies in a subcone spanned by at most $b$ primitive ray generators $\varrho_1,\ldots,\varrho_k$, $z=\sum_ic_i\varrho_i$ with $c_i\ge0$, and
\[
 z-\sum_i\lfloor c_i\rfloor\varrho_i=\sum_i\{c_i\}\varrho_i,\qquad \Bigl\|\sum_i\{c_i\}\varrho_i\Bigr\|_1<b\cdot b\,(b-1)!(2b)^{b-1}=L_b .
\] This includes cones of smaller dimension. Lifting any dominant $\lambda$ integrally and choosing an orthant and a maximizing $\gamma$ therefore gives
\begin{equation}\label{lv:add}
 \lambda=\sum_j\lambda_j,\qquad
 l(\lambda)=\sum_j l(\lambda_j),\qquad
 \lambda_j=P(z_j),\quad \|z_j\|_1\le L_b
\end{equation}
with each $\lambda_j$ dominant.

\subsection{Short realizations}
The decomposition \eqref{lv:add} reduces the problem to dominant weights of bounded length, which the following lemma realizes in short words.
\begin{lemma}\label{lv:occurrence}
If $\lambda=P(z)$ is dominant and $\|z\|_1=r$, the absolute irreducible $E_\lambda$ occurs in a homogeneous cohomology word of length at most $(2b-1)r$.
\end{lemma}
\begin{proof}\label{proof:levels1}
\emph{Step 1: a constituent of the word.} Let $z^\pm=\max(\pm z,0)$ and $T_z=\bigotimes_iV_i^{\otimes z_i^+}\otimes(V_i^\vee)^{\otimes z_i^-}$, a word of length $r$, where $V_i$ is the letter carrying the weight $\nu_i$. The tensor of the corresponding weight vectors has weight $P(z)=\lambda$. Let $E_\eta\subseteq T_z$ be a constituent containing this weight. Then $\eta-\lambda\in Q_{\rm rt}$, so the center acts trivially on $E_\eta^\vee\otimes E_\lambda$, whose Cartan component has highest weight $\eta^*+\lambda$, $\eta^*$ the highest weight of $E_\eta^\vee$.

\emph{Step 2: the adjoint factors.} By Kostant's theorem used in the proof of Lemma~\ref{bound:linear}, $E_{\eta^*+\lambda}$ occurs in $\mathfrak s^{\otimes k}$, $\mathfrak s=\Lie(G^{\rm der})$, for
\[
 k=\langle\eta^*+\lambda,\rho^\vee\rangle=\langle\eta^*,\rho^\vee\rangle+\langle\lambda,\rho^\vee\rangle .
\]
The eigenvalues of $2\rho^\vee$ on a letter have absolute value at most $b-1$ (principal triple on a space of dimension at most $b$), so every weight $\kappa$ of a word of length $r$ satisfies $|\langle\kappa,\rho^\vee\rangle|\le r(b-1)/2$. Both $\eta$ and $\lambda$ are weights of $T_z$ and $\eta^*$ has the same height as $\eta$, so
\[
 k\le\frac{r(b-1)}2+\frac{r(b-1)}2=(b-1)r .
\]
For a torus take $k=0$.

\emph{Step 3: the realizing word.} Projection onto the common constituent gives a nonzero map $E_\eta^\vee\otimes E_\lambda\to\mathfrak s^{\otimes k}$, so by adjunction $E_\lambda\subseteq E_\eta\otimes\mathfrak s^{\otimes k}\subseteq T_z\otimes(V\otimes V^\vee)^{\otimes k}$, using $\mathfrak s\subseteq\End V=V\otimes V^\vee$. Project to a homogeneous word on which this copy has nonzero image, and replace dual letters by cohomology of complementary degree via Poincar\'e duality, up to Tate twists, which are trivial on $G$. The length is at most $r+2k\le(2b-1)r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lv:levels}]\label{pf:lv:levels}
Assume the short tests.

\emph{Step 1: the constant.} Since $(b-1)!\le b^{b-1}$,
\[
 (2b-1)L_b=(2b-1)\,b^2(b-1)!\,(2b)^{b-1}\le(2b-1)\,b^2(2b^2)^{b-1}\le Q(b+3,2(b+1)).
\]
So every word of length at most $(2b-1)L_b$ lies on a product covered by the tests, and by Theorem~\ref{bound:geo}, with the generation result of Theorem~\ref{bound:group}, ordinary Hodge holds on all products.

\emph{Step 2: decomposition of a type.} Fix a homogeneous word of degree $d$ in a product $B$ and an absolute type $E_\lambda$ in it. By \eqref{lv:add},
\[
 \lambda=\sum_j\lambda_j,\qquad l(\lambda)=\sum_jl(\lambda_j),\qquad \lambda_j=P(z_j)\ \text{dominant},\quad\|z_j\|_1\le L_b .
\]
By Lemma~\ref{lv:occurrence} each $E_{\lambda_j}$ occurs in a homogeneous word of degree $d_j$ on a product $A_j$ of length at most $(2b-1)L_b$. By the short tests and \eqref{lv:level}, the rational orbit space $\mathcal O_j$ of this type satisfies
\[
 \mathcal O_j\subseteq N^{(d_j-l(\lambda_j))/2}H^{d_j}(A_j).
\]

\emph{Step 3: the external product.} Let $A=\prod_jA_j$ and $D=\sum_jd_j$. External products add coniveau, so
\[
 \bigotimes_j\mathcal O_j\subseteq N^{\sum_j(d_j-l(\lambda_j))/2}H^D(A)=N^{(D-l(\lambda))/2}H^D(A).
\]
Over splitting coefficients this contains a copy of $E_\lambda$, generated by the tensor of highest weight vectors (the Cartan component). For the empty sum use the point and the trivial type.

\emph{Step 4: transport.} The exponent $l(\lambda)$ has the parity of the degree in both source and target (circle exponents $p-q\equiv p+q$), so $u=(d-D)/2\in\Z$. Map the copy of $E_\lambda$ equivariantly onto a prescribed copy in the target and extend by zero on a stable complement. Equivariant $\Hom$ commutes with extension of coefficients, so this map is a linear combination of rational $G$-equivariant maps $H^D(A)\to H^d(B)$, i.e.\ of Hodge maps $H^D(A)\to H^d(B)(u)$. By Step~1 these are induced by correspondences, and by \eqref{lv:move} the target copy lies in the scalar extension of
\[
 N^{(D-l(\lambda))/2+u}H^d(B)=N^{(d-l(\lambda))/2}H^d(B).
\]

\emph{Step 5: conclusion.} By \eqref{lv:level}, $M^cH^d(B)$ is the sum of the orbit spaces with $(d-l(\lambda))/2\ge c$. Summing over types and descending the inclusion of rational spaces gives $M^c\subseteq N^c$ for all $c$; the reverse inclusion is the Hodge bound for classes with support. The converse implication follows by restriction to short products.
\end{proof}
\section{Lengths inside a family of K3 surfaces}\label{sec:graphs}

The use of auxiliary varieties in a proof of algebraicity can change the number of factors needed for generation. Here we measure length within the original list. We count repetitions. The permitted operations are linear combinations, exterior products, permutations, Poincar\'e contractions between copies of the same surface, cup products on one copy, and projection to the indicated cohomological summands. A coevaluation counts as an input on two copies. Arbitrary correspondences involving several factors must be supplied as inputs. All spaces are rational Betti or geometric $\ell$-adic cohomology, with the twist by $j$ in degree $2j$. The least positive integer $D$ for which the invariant spaces of length at most $D$ generate all invariant spaces will be called the generation degree. We always allow all powers of all members of the list.

\subsection{An exact lattice formula over finite fields}

Fix a nonempty finite list of K3 surfaces over $\mathbb F_q$. For fixed Tate classes take the eigenvalues of geometric Frobenius on all the $H^2(1)$ in the multiplicative group $\overline{\mathbb Q}^{\,*}$. For potential Tate classes take their images modulo roots of unity. In either group discard the identity and take one representative $\alpha_i$ from each pair of inverse elements of the resulting set, using a single representative for an element of order two. A repeated element across several surfaces is listed only once. Put
\[
 \Lambda=\left\{z\in\mathbb Z^s:\ \prod_{i=1}^s\alpha_i^{z_i}=1\right\},
 \qquad
 \lambda(\Lambda)=\min\left\{a\ge0:\ 
 \Lambda=\left\langle z\in\Lambda:\sum_i|z_i|\le a\right\rangle_{\mathbb Z}\right\}.
\]
The minimum for the zero lattice is zero.

\begin{proposition}\label{graph:lattice}
For the corresponding choice of fixed or potential invariants,
\[
          D=\begin{cases}
          1& s=0,\\
          \max\{2,\lambda(\Lambda)\}&s>0.
          \end{cases}
\]
Consequently it suffices to test algebraicity in all products of length at most this number. For lists satisfying the hypotheses and tree tests of Corollary~\ref{fin:small}, the formula computes the generation degree of the cycle images themselves.
\end{proposition}
\begin{proof}\label{proof:graphs1}
\emph{Step 1: characters.} Frobenius is semisimple on K3 cohomology; extend coefficients to split it. For potential classes pass to a power of Frobenius killing the finite torsion subgroup generated by the eigenvalues. Then each $H^2(1)$ is a sum of character spaces $E_\alpha$, and at each label the intersection form pairs $E_\alpha$ perfectly with $E_{\alpha^{-1}}$. All projections used respect these characters, and the other degrees are trivial characters.

\emph{Step 2: the count.} For an eigenline tuple $\tau$ let $n_\beta$ count the occurrences of $\beta$. Put $c_i=n_{\alpha_i}-n_{\alpha_i^{-1}}$ if $\alpha_i^2\ne1$ and $c_i=n_{\alpha_i}\bmod 2$ if $\alpha_i$ has order two. Choose any integer lift in the latter coordinates. The tuple is invariant precisely when $\prod_i\alpha_i^{c_i}=1$, or equivalently
\[
 c(\tau)\in\Lambda\quad\text{modulo }\langle2e_i:\ \alpha_i^2=1\rangle .
\]
Exterior products add counts. Contractions and cup products of middle classes remove only inverse pairs. Every $z\in\Lambda$ is represented modulo the displayed subgroup by a nonzero invariant word of length $\sum_i|z_i|$, built from its signed multiplicities. Thus if inputs of length at most $a\ge2$ generate all invariants, then
\[
 \Lambda=\bigl\langle z\in\Lambda:\ \textstyle\sum_i|z_i|\le a\bigr\rangle_\Z+\langle 2e_i:\alpha_i^2=1\rangle,
\]
and each indicated $2e_i$ is itself a relation of length two. Hence $a\ge\lambda(\Lambda)$. A nontrivial character needs length at least two, since invariants of length one have trivial characters. This gives $D\ge\max\{2,\lambda(\Lambda)\}$ for $s>0$; for $s=0$ all classes are Tate classes of length one.

\emph{Step 3: generation.} Conversely, take the full invariant spaces of the short generators and their negatives, as in the contraction argument of \cite[Theorem~3.2]{Li10}. Every inverse pair gives an input of length two, also across different surfaces. A position can be replaced by any vector of the same character on any label: adjoin an inverse pair and contract against a dual vector on the original label. An integral sum of relations is realized by tensoring their words and contracting the excess inverse pairs, which have nonzero pairing; for characters of order two remove excess copies two at a time; reinsert prescribed inverse pairs using their full two-position invariant spaces. This produces every pure tensor of total character $1$. Diagram images commute with extension of scalars, so spanning descends. For cycles use the algebraicity of the degree projections, the diagonal, products and integration; the eigenline choices only serve to check spanning after extending coefficients.
\end{proof}

\begin{corollary}\label{graph:short}
Suppose that cycles span the fixed spaces on all words of length at most two. Choose integral generators of $\Lambda$ for the fixed problem of lengths at most $\lambda(\Lambda)$. For each generator of length $d>2$ choose one word of length $d$ realizing its signed eigenvalues. Project to the simultaneous Galois orbit of this tuple in the tensor of the $H^2(1)$ positions. Surjectivity on every product over the given field is equivalent to the existence, for each such word, of a rational projected cycle $z$ over that field in codimension $d$ with $\deg(z^2)\ne0$.
\end{corollary}
\begin{proof}\label{proof:graphs2}
Use the interpolation argument of Theorem~\ref{fin:lattice} with the original base field and the normalized operator $q^{-1}F$ in degree two. Use a normal number field $L$ for intersection degrees and its completion at a place over $\ell$ for eigenspaces. For a generator $z$ of length $d>2$ with word tuple $\tau$, the orbit projector $e_O=\sum_{\tau'\in O}e_{\tau'}$ is rational, $\prod\tau'=1$ for every $\tau'\in O$, and complex conjugation maps $\tau$ to $\tau^{-1}\in O$. Hence the intersection pairing on $\operatorname{im}e_O$ is perfect, and surjectivity gives a projected $z$ with $\deg(z^2)\ne0$ by polarization. Conversely,
\[
 \deg(z^2)=\sum_{\tau'\in O}\deg\bigl(e_{\tau'}z\cdot e_{\tau'^{-1}}z\bigr),
\]
and the summands are Galois-conjugate algebraic numbers (intersection degrees of algebraic correspondences built by interpolation), so all are nonzero and $e_{\tau'}z\neq0$ for every $\tau'\in O$. The square hypotheses supply the whole Frobenius centralizer on each position, so these components generate the full tuple spaces, also for $-z$; the pair hypotheses supply changes of label. Proposition~\ref{graph:lattice} then gives generation. All correspondences and cycles used before extending coefficients are defined over the original field.
\end{proof}

\subsection{Kummer surfaces indexed by a graph}

Let $G$ be a finite simple graph with at least one edge. Attach an elliptic curve $A_v$ to each vertex and the K3 surface
\[
             Y_{uv}=\operatorname{Km}(A_u\times A_v)
\]
to each edge. Use one of the following realizations.
\begin{enumerate}
\item Rational Hodge classes, with pairwise nonisogenous elliptic curves over $\mathbb C$.
\item Potential Tate classes over a finitely generated field of characteristic zero, with pairwise geometrically nonisogenous elliptic curves.
\item Potential Tate classes over a finite field of odd characteristic, with ordinary elliptic curves having pairwise distinct quadratic Frobenius fields.
\end{enumerate}
Call a vertex toric in the CM case in characteristic zero, and at every vertex in the third realization. Write $b(G)$ for the least $b$ such that simple cycles of length at most $b$ span the binary cycle space. Put $b(G)=0$ for a forest. Let $L_v$ be the graph induced on the neighbors of $v$. Set $\delta(G)=4$ if either of the following occurs.
\begin{enumerate}
\item Some vertex of degree at least two has disconnected $L_v$.
\item A connected component consists of a single edge with neither endpoint toric.
\end{enumerate}
Otherwise set $\delta(G)=2$.

\begin{theorem}\label{graph:degree}
All the indicated classes are algebraic and the exact generation degree is
\[
                        D(G)=\max\{b(G),\delta(G)\}.
\]
For a cycle $C_d$ of length $d\ge3$ one has $D(C_d)=d$. In codimension $d$ on the product of its $d$ surfaces there is a $2^c$-dimensional space disjoint from the span generated from proper subfamilies, even using arbitrary powers within each subfamily. Here $c$ counts the toric vertices.
\end{theorem}

For the non-CM complex cycle the obstruction using distinct factors is \cite[Theorem~D]{R107}. See also \cite{R29} for low-rank products. We count repeated factors and allow toric vertices. On the complex side Corollary~\ref{betti:families} also gives generalized Hodge under its stated inputs. Over finite fields each of these surfaces has geometric Picard number eighteen, so full Tate also follows from Corollary~\ref{fin:small}. We give the elementary cycle calculation to identify the spaces whose lengths we measure.

\begin{proof}\label{proof:graphs3}
\emph{Step 1: the splitting.} Let $W_v=H^1(A_v)$. The blow-up of the sixteen points of order two and transfer through the quotient of degree two give, after splitting the two-torsion if necessary,
\[
 H^2(Y_e)(1)=\mathbf 1^{\oplus18}\oplus T_e,\qquad T_e=(W_u\otimes W_v)(1),\quad e=uv,
\]
since $H^2(A_u\times A_v)=\bigwedge^2W_u\oplus\bigwedge^2W_v\oplus W_u\otimes W_v$ (dimensions $1+1+4$) and the exceptional classes give $16$ more trivial lines. On $T_e$ the intersection pairing is a nonzero multiple of $\omega_u\otimes\omega_v$, the product of the alternating forms. The projections used are onto $T_e$, the divisor summands and the outer degrees.

\emph{Step 2: the vertex groups.} In characteristic zero the weight-zero groups at the vertices form an independent product of copies of $\SL_2$ (non-CM vertices) and norm-one tori (CM vertices). A shared simple ideal of two non-CM curves would identify their standard modules and give a rational Hodge isomorphism, excluded by nonisogeny. The norm-one characters are distinct quadratic characters for the Galois action on the rational character module, isogenous CM curves forming one class per imaginary quadratic field. Semisimplicity separates this product of tori from the other factors. For the arithmetic statement use elliptic Mumford--Tate comparison and \cite[Theorem~10.3]{Com}. In the finite case write $\pi_v,\bar\pi_v$ for the Frobenius roots and $\eta_v=\pi_v/\bar\pi_v$. Ordinarity makes $\eta_v$ nontorsion, and Galois acts on the classes $[\eta_v]$ through the distinct quadratic characters of the root fields, so applying the character idempotents to a rational relation isolates each term and the $[\eta_v]$ are independent. On a word whose sign at $v$ differs $m_v$ times between the two Frobenius roots,
\[
 (\text{normalized eigenvalue})^2=\prod_v\eta_v^{m_v},
\]
so potential invariance forces $m_v=0$ at every vertex, and then the eigenvalue is $1$.

\emph{Step 3: algebraicity.} After extending scalars the invariants are spanned by pairings at each vertex, by the symplectic first fundamental theorem \cite{LZ} at $\SL_2$-vertices and by pairing opposite signs at toric vertices. The alternating pairings come from the elliptic diagonals; at toric vertices the eigenline projections are polynomials in a CM endomorphism or in Frobenius over splitting coefficients. These constructions on the curves, followed by the Kummer correspondences, prove algebraicity by scalar descent. From now on we work on the surfaces.

\emph{Step 4: parity and the lower bound $b(G)$.} In a word with $n_e$ positions of type $T_e$, the element $-1$ at $v$ acts on $T_e$ by $-1$ for every $e\ni v$, so
\[
 \sum_{e\ni v}n_e\equiv0\pmod2\qquad\text{for every vertex }v,
\]
i.e.\ $(n_e\bmod2)_e$ lies in the binary cycle space. This parity is additive under the permitted operations, including cup products, which pair middle-degree classes only within the same summand. Each simple cycle carries a nonzero pairing tensor. An input of length at most $D$ has parity supported on at most $D$ edges, hence a sum of simple cycles of length at most $D$. Generation therefore needs simple cycles of length at most $D$ to span the cycle space: $D(G)\ge b(G)$. The nontrivial $T_e$ need degree at least two.

\emph{Step 5: the upper bound $\max\{4,b(G)\}$.} Choose spanning cycles of length at most $b(G)$. Their pairing tensors realize every parity by products and contraction of extra pairs of edge positions; at each endpoint a contraction splices two alternating pairings or closes a loop of value $\pm2$. So one obtains a nonzero pairing diagram for reduced multiplicities, and for arbitrary admissible ones by adding two-position coevaluations. The swap of the $W_v$-factors of two positions $T_e,T_f$ with $e,f\ni v$ is equivariant, hence a four-position invariant by duality, and these local permutations produce all pairing diagrams. At toric vertices the sign projections are invariant endomorphisms of $T_e$, available in degree two.

\emph{Step 6: the lower bound $\delta(G)=4$.} Suppose $b(G)\le3$. If $L_v$ is disconnected with at least two vertices, let an independent copy of the local group at $v$ act on the edges towards each component of $L_v$. Every invariant of degree at most three remains invariant: after trivial positions are removed only the empty word, a doubled edge and a triangle occur, each using at most one of the new copies, and the operations are equivariant. For edges $e,f$ towards different components, take two copies of each and pair across $e$ and $f$ twice at $v$, pairing internally at the other endpoints. This tensor has a nonzero term of weights $(2,-2)$ for the two separate maximal tori, so it is not invariant under the larger group and needs degree four. On an isolated edge with two $\SL_2$ endpoints, degree at most three only sees the symmetric pairing on $T_e$, which is fixed by $\mathrm O(T_e)$, while the volume tensor $\bigwedge^4T_e$ of degree four changes sign under a reflection. This proves both lower bounds in the definition of $\delta(G)$.

\emph{Step 7: generation in degree three when $\delta(G)=2$.} In a component with more than one edge, every edge $uv$ lies in a triangle: if $\deg v\ge2$, then $u\in L_v$, which is connected, so $u$ has a neighbour $w\in L_v$. Contracting two copies of a triangle tensor along the edge opposite $v$ gives, by duality, a nonzero multiple of the projector $P_\wedge$ onto $\bigwedge^2W_v$ on the two incident positions, tensored with the identity at the other endpoints. On $W_v\otimes W_v$,
\[
 \mathrm{swap}=P_{\rm Sym}-P_\wedge=1-2P_\wedge .
\]
A path $e_0,e_1,\ldots,e_\ell$ in $L_v$ gives the transposition of $e_0,e_\ell$ as $s_{01}s_{12}\cdots s_{\ell-1,\ell}\cdots s_{12}s_{01}$. A missing intermediate position is inserted by an edge coevaluation and closed after the transpositions, giving the scalar $\dim T_e=4$; the same device with a neighbouring edge gives a swap between two copies of one edge. So degree three supplies all local permutations of Step~5.

\emph{Step 8: isolated edges.} With both endpoints toric the weights $(\pm1,\pm1)$ balance in opposite pairs, and generation holds in degree two. With one toric endpoint, label positions by their signs there and use alternating pairings $[ij]$ at the other endpoint. Positive--positive pairs occur as often as negative--negative pairs, and for one of each the Pl\"ucker identity
\[
 [12][34]=[13][24]-[14][23]
\]
replaces them by opposite-sign pairs; induction gives generation in degree two. Components multiply independently, and if $b(G)=0$ and $\delta(G)=2$ only isolated edges and vertices occur. This proves $D(G)=\max\{b(G),\delta(G)\}$.

\emph{Step 9: cycles.} For $C_d$ the summand $\bigotimes_{e\in C_d}T_e$ regroups as $\bigotimes_v(W_v\otimes W_v)(1)$, and
\[
 \dim\bigl(W_v\otimes W_v(1)\bigr)^{\rm inv}=\begin{cases}1&\SL_2\ (\bigwedge^2W_v),\\2&\text{torus }(\chi\otimes\chi^{-1},\ \chi^{-1}\otimes\chi),\end{cases}
\]
so the invariant space has dimension $2^c$. Every proper subfamily is a forest, whose words have zero parity, while this summand has odd parity on every edge; so the space is disjoint from the span generated by proper subfamilies.
\end{proof}

Two triangles meeting only at a vertex have $D=4$. Two triangles sharing just one edge have $D=3$ when the graph consists of their union. Both have $b=3$. Over varying finite fields the cycle examples exist for all $d$. Take a prime $p>d^4$ and ordinary elliptic curves over $\mathbb F_p$ with traces $1,\ldots,d$, using \cite[Theorem~4.1]{Waterhouse}. For $i\ne j$ the integer
\[
   4(4p-i^2)(4p-j^2)=(8p-i^2-j^2)^2-(i^2-j^2)^2
\]
lies strictly between consecutive squares. Hence the quadratic root fields are distinct.

\subsection{Fixed classes on the Kummer products}

Keep the finite-field assumptions of Theorem~\ref{graph:degree}. Let $m$ be the order of Frobenius acting on the disjoint union of $A_v[2]$ over non-isolated vertices. Then $m\mid6$. For fixed classes only use projections defined over the ground field, in particular keeping the full exceptional permutation module together. Put $a(1)=1$, $a(2)=2$, $a(3)=a(6)=3$.

\begin{corollary}\label{graph:fixed}
The fixed generation degree is
\[
                  D_{\rm fix}(G,q)=\max\{D(G),a(m)\}.
\]
It exceeds the potential degree precisely when $D(G)=2$ and some incident vertex has odd Frobenius trace.
\end{corollary}
\begin{proof}\label{proof:graphs4}
\emph{Step 1: splitting off the exceptional characters.} The exceptional module on $Y_{uv}$ is the permutation module $\Q_\ell[A_u[2]\times A_v[2]]$. By Step~2 of the proof of Theorem~\ref{graph:degree}, every torsion product of normalized eigenvalues on the $T_e$ equals $1$. So the relation lattice of the $T_e$ is unchanged and splits off from the lattice of exceptional characters in Proposition~\ref{graph:lattice}.

\emph{Step 2: the order $m$.} Frobenius acts on $A_v[2]\setminus\{0\}$ (three points) through $\GL_2(\F_2)\cong S_3$, so its order there is $1$, $2$ or $3$, and $m\mid6$. If $m=1$ only trivial exceptional characters occur; if $m=2$, inverse pairs suffice. If $3\mid m$, a three-cycle occurs at some vertex $v$, hence on some edge $uv$ by fixing the origin of $A_u$; a character $\chi$ of order three has $\chi\neq\chi^{-1}$, and since inverse pairs preserve $\#\chi-\#\chi^{-1}$, a cube $\chi^3$ is needed. If no primitive character of order six occurs, the parts of order two and three balance separately. Otherwise a permutation orbit of length six supplies all characters; writing $u,v,w$ for the residues $1,2,3$ modulo $6$, the relations
\[
 2u-v=0,\qquad u+v-w=0,\qquad 2w=0
\]
present $\Z/6$, because eliminating $v=2u$ and $w=3u$ leaves $6u=0$. All have length at most three, so Proposition~\ref{graph:lattice} gives $D_{\rm fix}=\max\{D(G),a(m)\}$.

\emph{Step 3: odd traces.} A three-cycle on $A_v[2]\setminus\{0\}$ means that $A_v$ has no rational point of order two, i.e.\ $\#A_v(\F_q)=q+1-a_v$ is odd, i.e.\ $a_v$ is odd since $q$ is odd. As $a(m)\le3$, the fixed degree exceeds $D(G)$ exactly when $D(G)=2$ and $a(m)=3$.
\end{proof}

For example take a single edge over $\mathbb F_{17}$ with curves $y^2=x^3+x+3$ and $y^2=x^3+x$. They have $17$ and $16$ rational points, respectively, with Frobenius discriminants $-67$ and $-64$. The first cubic has no rational root and the second has roots $0,4,13$. The fixed degree drops from three to two over $\mathbb F_{17^3}$.

As a finite check, the computation in \texttt{verificar\_grafos.py} uses the integral relation lattice of the columns $e_u+e_v,e_u-e_v$ in the toric case. Among the $1\,094$ nonempty labelled simple graphs on two through five vertices the counts for degrees two through five are $38,193,851,12$, respectively. It also checks the point counts above and character relations for orders dividing six.

\end{document}